\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{xcolor,tabularx,longtable,enumitem,bm}
\definecolor{mar}{HTML}{125C60}
\definecolor{ocre}{HTML}{894722}
\newcommand{\M}{\mathcal M}
\newcommand{\CC}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\DD}{\mathcal D}
\newcommand{\R}{\mathcal R}
\newcommand{\CCT}{\operatorname{CT}}
\newcommand{\supp}{\operatorname{supp}}

\definecolor{link}{RGB}{168,24,36}
\definecolor{cite}{RGB}{0,62,168}
\definecolor{url}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=link,citecolor=cite,urlcolor=url,
 bookmarksnumbered=true,pdflang={en},pdfauthor={Santiago Pineda Montoya},pdftitle={Recovering Iwasawa data from arithmetic transfers}]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{framelemma}{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\newcommand{\OO}{\mathcal O}
\newcommand{\wt}{\omega_p}
\newcommand{\vp}{v_p}
\newcommand{\G}{\mathcal G}
\newcommand{\calS}{\mathcal S}
\newcommand{\calJ}{\mathcal J}
\newcommand{\tr}{\mathsf t}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\shift}{\mathsf E}
\title[Recovering Iwasawa data from arithmetic transfers]{Recovering Iwasawa data from arithmetic transfers\\in Apéry towers and hypergeometric blocks}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\begin{abstract}
A special value can occur in a transfer matrix without being directly
visible in a sequence of ordinary recurrence terms. We show how to
isolate an off-diagonal Taylor coefficient from consecutive heights
on one ray and determine the guaranteed precision in an analytic
model with two unit eigenvalues at the origin. Applied to the known
transfer and period identities of the triangular Apéry-like row, the
method gives a three-height divisibility test and a quadratically
improving reconstruction of its quartic period. We then ask what
observations determine a whole cyclotomic Iwasawa series. Using
character-weighted logarithms of hypergeometric blocks, we give
optimal uniform precision bounds for finite jets in the integral
power series model. An all-order formula for the two halves of a
quadratic orbit gives a third profile at conductor eight. For four quadratic rows we project logarithmic kernels with the Cartier operator and evaluate their residues at every depth by following an intersection under Frobenius. We give a matrix version under an invertibility hypothesis on the interior coefficients and identify the finite correction for even weights divisible by $p-1$. We compute
nine digits of the weight zeros at the two known exceptional quartic
primes and check them by direct power sums.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\raggedbottom

\section{Two inverse problems}\label{sec:intro}
A digital tower gives access to integers. The arithmetic quantity of
interest may instead be a coefficient of a matrix that acts on two
adjacent terms of the sequence. If that coefficient is a
$p$-adic $L$-value, how much of it can one recover by observing the
original sequence alone? There are two costs to account for. The
first is the number of heights one must visit. The second is the
precision needed at those heights after a larger, unwanted term
has been cancelled.

The distinction between the two inverse problems already occurs in the scalar theory. Congruences such as those of Ji and Sun \cite{JS} can detect a first correction. The analysis of reciprocal sums in \cite{Washington,Zhao} suggests how the weight might vary. We need a further link between these questions. We construct it for the four quadratic rows in the appendices, where the higher Hasse--Witt and Cartier methods of \cite{Vlas,BV} give the context for projection onto a single integral direction. There are two independent steps. A coefficient at the original vertex detects the projection. The residue of a pair of intersecting branches computes its arithmetic value. Moving the intersection by Frobenius at each stage makes this comparison possible at the actual depth of the observation. The matrix extension after Lemma~\ref{cart:projection} explains how to separate the invertibility needed to construct a projection from the rank needed to recover its coordinates by residues.

We start with a case in which the first surviving correction to a
holomorphic coefficient hides the one we want. It also illustrates
why the observations needed for one special value differ from
those needed for the function of the weight.

Let $A(0)=1$, $A(1)=3$ and
\begin{equation}\label{eq:tri}
 (n+1)^3A(n+1)=(2n+1)(9n(n+1)+3)A(n)+27n^3A(n-1).
\end{equation}
This is the triangular row $(\zeta)$, beginning $1,3,27,309,4059$.
Let $p\ge5$ be prime, write $\vp(p)=1$ and $\vp(0)=+\infty$, and let
$\wt$ denote the Teichmüller character. Put $\psi=\chi_{-3}$, the
nontrivial character modulo three, and $\chi=\psi(p)$. Write
$X_n=(A(n),A(n-1))^\tr$.
In the normalization $X_{pn}=T(n)X_n$, write $e_1^\tr T(y)=\sum R_i(py)^i$. The arithmetic inputs from \cite{II} are
\begin{equation}\label{eq:original}
 R_3=(a,0),\qquad R_4=(0,\delta_p),\qquad
 \delta_p=\frac{27\chi}{2}L_p(4,\psi\wt^{-3}).
\end{equation}
The coefficient $a$ is independent of the seed. Set $U_k=A(p^k)$.
To first order, the cubic part of the difference $U_{k+1}-U_k$
acquires a factor $p^3$ at the next height. This suggests subtracting
$p^3$ times one difference from the next. It removes the leading
cubic contribution without knowing $a$. The issue is whether the
change in the recurrence state during these two steps introduces an
error of the same size as the quartic term. Corollary~\ref{cor:zeta}
gives the following answer.
\begin{introtheorem}[A three-height test]
Assume the triangular transfer and \eqref{eq:original}. Then
\begin{equation}\label{eq:tri-test}
\begin{split}
 &\vp\big(L_p(4,\psi\wt^{-3})\big)\ge d\\
 &\quad\Longleftrightarrow\quad
 U_{k+2}-(1+p^3)U_{k+1}+p^3U_k\equiv0\pmod {p^{4k+7+d}},
\end{split}
\end{equation}
for $d\ge1$ and $k\ge d-1+\mathbf 1_{p=5}$. \end{introtheorem}
Thus three terms on one ray test divisibility. To recover the value,
including its unit, we also observe $A(p^j-1)$. These adjacent terms
measure the factor multiplying $\delta_p$ in the recurrence state.

For example, take $p=7$, $k=0$ and $d=1$. Iterating
\eqref{eq:tri} in the integers up to index $49$ gives
\[
 (U_0,U_1,U_2)\equiv(3,1962649,3139139)\pmod{7^8}.
\]
Hence $U_2-344U_1+343U_0\equiv3\cdot7^7\bmod 7^8$.
The cubic contribution has disappeared, and the remaining digit
shows that the quartic value is a unit. Even in this small example
the three heights require terms as far apart as $1$, $7$ and $49$.

The second question is what additional measurements recover an
entire Iwasawa series. For a primitive nontrivial Dirichlet character $\theta$ of conductor $f$ prime to an odd prime $p$, consider
\begin{equation}\label{eq:raw}
 H_\theta(n)=\sum_{1\le r\le fpn}^{*}\theta(r)\log_p r
      -n\sum_{1\le r\le fp}^{*}\theta(r)\log_p r .
\end{equation}
A star removes multiples of $p$. In Section~\ref{sec:block} we realize these observations as logarithms of explicit Frobenius quotients and identify
\begin{equation}\label{eq:head}
 M_j=\frac{j}{p^j}[X^j]H_\theta(X)=(-f)^j L_p(j,\theta\wt^{1-j})
 \quad(j\ge2,\ \theta(-1)=(-1)^{1-j}).
\end{equation}
We vary $j$ in a fixed class modulo $p-1$. We give both a consecutive-integer and a height-based method for obtaining these data. For $r$ coefficients modulo $p^h$ we determine a sharp precision threshold at the intermediate step of observing integral weights. \begin{introtheorem}[Precision at the first power]
For an arbitrary integral power series observed on $p\Zp$, the
optimal worst-case uniform precision for its first $r\ge1$
coefficients modulo $p$ is
\[
 B=r+\vp((r-1)!).
\]
The first $r$ consecutive nodes of Section~\ref{sec:weight}
suffice. Even all rational nodes cannot compensate for one
fewer digit in the worst case.
\end{introtheorem}
This is Theorem~\ref{thm:weight} at $h=1$. Indeed the coefficient
of degree $j$ in the monic Newton polynomial is one, so the
minimum valuation among degrees below $r$ is zero for each
$j<r$. The maximum in \eqref{eq:B} occurs at $j=r-1$.

\subsection{Dependence and scope}
The abstract height theorem, lower bounds and block calculations have independent proofs here. The named recurrence applications use the inputs listed in Section~\ref{sec:rows}. The appendices prove the quadratic scalar identities through the full precision $p^r$ after division by $p^{2r}$. An observation count measures the number of heights queried. The indices can be exponential in that count. The arithmetic cost of producing samples is a separate issue.

Our logarithm $\log_p$ vanishes on $p$ and roots of unity. Congruences of series are coefficientwise. All precisions use powers of $p$, including over a finite extension $E/\Qp$ with integer ring $\OO$.

\subsection{Earlier results and the two inverse questions}
The classical interpolation used below is due to Kubota and Leopoldt \cite{KL}. Washington \cite{Washington} studied reciprocal sums by means of $p$-adic $L$-values. Asakura and Hagihara \cite[Theorems 2.2 and 2.5 in v6]{AH} already supply the beta expansion and character transform giving \eqref{eq:head}. We give a finite-sum proof to track normalization, conductor and error. The interpolation argument uses the arithmetic of $P$-orderings \cite{Bhargava}. Algorithms for Iwasawa coefficients and tests of $\lambda$ appear for example in \cite{DC,Knospe}. Our inverse questions prescribe the observations and quantify which jets they force.

Joint work with D.~Vargas-Montoya on reciprocal sums and character orbits motivated the separation of a weight into two halves. We derive the block formulas here. The transfer construction in \cite[Section 12]{I} extrapolates a limit along a height class. The period calculation in \cite[Theorem 5.3]{II} uses four Taylor coefficients of a shifted observation at one seed. Here we observe ordinary recurrence pairs at consecutive heights and ask for a nonconstant coefficient. The measure calculation of \cite[Theorem 14.1]{II} allows arbitrary prime-to-$p$ conductors. Relating this measure to a particular recurrence is a separate calculation.

\section*{Proof strategy and dependencies}
There are two interpolation problems, with different nodes. Successive heights give geometrically spaced nodes approaching zero. The normalized weights occupy an arithmetic progression on a disc. In the first problem we separate the two signs of the constant matrix before extracting a coefficient. In the second we must account for every power of the uniformizer lost in polynomial interpolation. This difference explains why a bound on the number of heights cannot be read as a bound on the number of digits per weight.

The character projection supplies a way to pass from a logarithm to a weight series. The arithmetic identification of a particular recurrence coefficient is another input. In \cite{V} the denominator can itself be recovered from observations, and in \cite{IX} the Cooper determinant supplies a different source for the same weight data.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.86cm,
    box/.style={rounded corners=2.2pt,inner xsep=2pt,inner ysep=3pt,
     text width=4.18cm,minimum height=1.19cm,align=center,font=\footnotesize,
     line width=.6pt,draw=dpine,fill=dpine!6,text=dink},
    I/.style={box,draw=dsea,fill=dsea!5,dashed},
    R/.style={box,draw=dink,line width=1.1pt,fill=dpine!13},
    S/.style={box,draw=doak,fill=doak!9},
    arrow/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[I] (n1) at (0,0) {\textbf{Analytic pair}\\[-1pt]Section~\ref{sec:height}};
\node[I] (n2) at (1,0) {\textbf{Character blocks}\\[-1pt]Section~\ref{sec:block}};
\node[I] (n3) at (2,0) {\textbf{Integral series}\\[-1pt]Section~\ref{sec:weight}};
\node[box] (n4) at (0,1) {\textbf{Consecutive heights}\\[-1pt]Theorem~\ref{thm:height}};
\node[box] (n5) at (1,1) {\textbf{All weights}\\[-1pt]Theorem~\ref{thm:expansion}};
\node[R] (n6) at (2,1) {\textbf{Exact precision}\\[-1pt]Theorem~\ref{thm:weight}};
\node[R] (n7) at (0,2) {\textbf{Recurrence values}\\[-1pt]Section~\ref{sec:rows}};
\node[R] (n8) at (1,2) {\textbf{Branch recovery}\\[-1pt]Section~\ref{sec:return}};
\node[S] (n9) at (2,2) {\textbf{Weight zeros}\\[-1pt]Section~\ref{sec:checks}};
\draw[arrow] (n1) -- (n4);
\draw[arrow] (n2) -- (n5);
\draw[arrow] (n3) -- (n6);
\draw[arrow] (n4) -- (n7);
\draw[arrow] (n5) -- (n8);
\draw[arrow] (n6) -- (n8);
\draw[arrow] (n8) -- (n9);
\node[I] (n10) at (0,3) {\textbf{Two seeds}\\[-1pt]Cor.~\ref{cor:quadratic}};
\node[R] (n11) at (1,3) {\textbf{Scalar formula}\\[-1pt]Thms.~\ref{cart:main},~\ref{cart:arith}};
\node[box] (n12) at (2,3) {\textbf{Branch residues}\\[-1pt]Prop.~\ref{cart:res:many}};
\draw[arrow] (n12) -- (n11);
\draw[arrow] (n11) -- (n10);
\draw[arrow] (n10) -- (n7);
\end{tikzpicture}
\caption{The left column extracts a coefficient from one ray. The other columns join the character identity to a uniform precision theorem. The bottom row supplies the arithmetic input for the four quadratic cases.}\label{route:IV}\end{figure}

\section{Extracting a coefficient from one ray}\label{sec:height}
Fix an odd prime $p$ and a sign $\sigma\in\{1,-1\}$. Put
\[
 D=\diag(1,\sigma),\qquad \calS=\{1,\sigma\},\qquad b=\#\calS .
\]
The set has one element when $\sigma=1$. Let $0<c\le1$ and $g(i)=\ceil{ci}$. For a matrix the valuation is the minimum over its entries. Consider
\begin{equation}\label{eq:rec}
 T(y)=D+\sum_{i\ge1} T_i y^i,\qquad \vp(T_i)\ge g(i),
 \qquad X_{k+1}=T(p^k m)X_k
\end{equation}
with $m\in\Zp^\times$ and $X_0\in\Zp^2$. Here indices on $X_k$ denote heights. Write $X_k=(U_k,V_k)^\tr$.

\begin{lemma}\label{lem:gauge}
There is a unique $W(y)=I+\sum_{i\ge1}W_i y^i$ with
\begin{equation}\label{eq:gauge}
 W(py)D=T(y)W(y).
\end{equation}
Both $W$ and $W^{-1}$ have coefficients of valuation at least $g(i)$ in degree $i>0$. With $(u,v)^\tr=W(m)^{-1}X_0$,
\begin{equation}\label{eq:orbit}
 X_k=W(p^km)D^k(u,v)^\tr,\qquad v\equiv V_0\pmod p .
\end{equation}
\end{lemma}
\begin{proof}
In degree $i>0$ the equation is
\[
 p^i W_iD-DW_i=\sum_{j=1}^i T_j W_{i-j}.
\]
On entry $(a,d)$ the multiplier is $p^iD_{dd}-D_{aa}$, a unit. Since $g(j)+g(i-j)\ge g(i)$, induction proves existence, uniqueness and the bound. The formal inverse has the same estimate by the identity $W^{-1}W=I$. Both series converge on the unit disc and reduce there to the identity. Iterating \eqref{eq:gauge} proves \eqref{eq:orbit}.
\end{proof}

\begin{definition}\label{def:obs}
Choose an integer $t\ge2$ and a set $\calJ\subset\{1,\ldots,t-1\}$. We assume that the entries of the first row of $W$ satisfy
\begin{align}
 W_{11}(y)&=1+\sum_{j\in\calJ} f_j y^j+O(y^{t+1}),\notag\\
 W_{12}(y)&=g_t y^t+O(y^{t+1}),\qquad
 \Delta=(\sigma p^t-1)g_t/p^t\in\Zp.\label{eq:target}
\end{align}
The symbol $O(y^j)$ denotes divisibility in the ring of formal series. A subscript pair on $W$ denotes an entry. The target $\Delta$ equals $p^{-t}[y^t]T_{12}(y)$. Indeed the $(1,2)$ equation first gives $[y^i]T_{12}=0$ for $i<t$ and then gives the displayed coefficient since $W_{22}(0)=1$.
\end{definition}

\subsection{The filters}
Let $N>t$, $0\le e<b$ and let $S\subset\calS$ have size $e$. Set $d=N-t$ and $\rho=\sigma p^t$. Define monic polynomials
\begin{align}
 P(Z)&=(Z-1)\prod_{j\in\calJ}(Z-p^j)
  \prod_{j=t+1}^{N-1}\prod_{a\in\calS}(Z-ap^j)
  \prod_{a\in S}(Z-ap^N),\label{eq:P}\\
 Q(Z)&=\prod_{j=1}^{d-1}\prod_{a\in\calS}(Z-ap^j)
  \prod_{a\in S}(Z-ap^d).\label{eq:Q}
\end{align}
Empty products are one. Let $\shift$ be the forward shift $(\shift U)_k=U_{k+1}$ and put $B_k=\sigma^{-k}V_k$. Use the observations
\begin{equation}\label{eq:obs}
 C_k=\frac{(\rho-1)P(\shift)U_k}{p^t m^t\rho^k P(\rho)},\qquad
 D_k'=\frac{Q(\shift)B_k}{Q(1)}.
\end{equation}
The polynomial $P$ removes the constant and the permitted smaller degrees. The polynomial $Q$ estimates the unknown initial coordinate $v$. Define
\begin{equation}\label{eq:H}
 H=dk+g(N)-t+b\binom d2+ed,\qquad
 L=1+\deg P=2+\#\calJ+b(d-1)+e.
\end{equation}

\begin{theorem}[Consecutive heights]\label{thm:height}
Under \eqref{eq:rec} and Definition~\ref{def:obs}, suppose $V_0$ is a unit and $H\ge1$. The $L$ pairs at heights $k,\ldots,k+L-1$ determine
\[
 C_k\equiv\Delta v,\qquad D_k'\equiv v,\qquad
 {\ \Delta\equiv C_k/D_k'\pmod{p^H}\ } .
\]
The first two congruences have the same precision $p^H$. For $1\le h\le H$ the scalar observations alone satisfy
\begin{equation}\label{eq:scalar-test}
\begin{split}
 \vp(\Delta)\ge h&\quad\Longleftrightarrow\quad
 P(\shift)U_k\equiv0\pmod {p^{h+J_k}},\\
 J_k&=t(k+1)+\sum_{j\in\calJ}j+t\big(b(d-1)+e\big).
\end{split}
\end{equation}
It suffices to supply the $U$ entries modulo $p^{H+J_k}$ and the $V$ entries modulo $p^H$.
\end{theorem}
\begin{proof}
By \eqref{eq:orbit}, a term of degree $j$ in the first column of $W$ contributes a multiple of $(p^j)^k$ and the second column contributes a multiple of $(\sigma p^j)^k$. Their amplitudes contain $m^j$ and one of $u,v$, so have valuation at least $g(j)$. Applying $P(\shift)$ to $x^k$ multiplies it by $P(x)$. It annihilates every term below $N$ except $g_t m^t v\rho^k$. Its contribution to $C_k$ is exactly $\Delta v$.

For every remaining node $x=ap^i$, $i\ge N$, the factors of $P$ below degree $t$ contribute equally to $\vp(P(x))$ and $\vp(P(\rho))$. A factor at degree $j>t$ contributes at least $j-t$ to their difference for $j\le N$. This follows from $\vp(x-a'p^j)\ge j$ and $\vp(\rho-a'p^j)=t$. Summing gives
\[
 \vp(P(x)/P(\rho))\ge b\sum_{j=t+1}^{N-1}(j-t)+e(N-t)
                      =b\binom d2+ed.
\]
The quotient $x^k/\rho^k$ contributes at least $dk$. The initial amplitude and the factor $p^{-t}$ now give $H$. The convergent tail has this bound term by term.

For $B_k$ the constant term is $v$. At positive degree its possible nodes are again $ap^j$ with $a\in\calS$. Every residual node has degree at least $d$, and $Q(1)$ is a unit. The same computation gives the bound $dk+g(d)+b\binom d2+ed$. This dominates $H$ since $g(d+t)\le g(d)+t$. In particular $D'_k$ is a unit. Division proves the reconstruction. Finally $\vp(P(\rho))=\sum_{j\in\calJ}j+t(b(d-1)+e)$, so the only loss on the scalar data is $J_k$. This also proves \eqref{eq:scalar-test}.
\end{proof}

\begin{remark}
One may replace $Q$ by a filter with all signs in degrees $1,\ldots,s-1$ if $sk+g(s)+b\binom{s}{2}\ge H$. The proof gives the stated precision without any assumption on the first nonzero term of $W_{22}-1$. The shorter choice \eqref{eq:Q} suffices for the lower bound.
\end{remark}

\section{How much information is in an initial segment?}\label{sec:sharp}
An observation includes both coordinates, taken exactly. We ask for the largest precision guaranteed for every transfer satisfying the specifications. This question allows the other coefficients of the transfer to vary. It is meaningful even for a fixed initial column.

\begin{theorem}[Sharpness in the analytic model]\label{thm:sharp}
Fix $m=1$, $k=0$, $X_0=(u_0,1)^\tr$ with $u_0\in\Zp^\times$, and the parameters in \eqref{eq:H}. Assume $H\ge0$. Among all matrices satisfying \eqref{eq:rec} and \eqref{eq:target}, the exact prefix $X_0,\ldots,X_{L-1}$ guarantees exactly $H$ digits of $\Delta$ in the worst case. In particular, at fixed $t,c,\calJ,\sigma$ the optimal growth of the precision is $L^2/(2b)+O(L)$.
\end{theorem}
\begin{proof}
The upper guarantee follows from Theorem~\ref{thm:height}, or from integrality when $H=0$. Take $W=I$ for the first example. Its orbit is $(u_0,\sigma^k)^\tr$ and its target is zero. For the second example let $\mathcal X$ consist of the roots of $P$, the node $\rho$ and one more node $x_*=a_*p^N$ with $a_*\in\calS\setminus S$. These are $L+1$ distinct elements. Write
\[
 d_x=\vp\Big(\prod_{y\in\mathcal X,\ y\ne x}(x-y)\Big),\qquad
 w_x=\frac{p^{g(N)+d_{x_*}}}{\prod_{y\ne x}(x-y)}.
\]
The valuation of a difference of two nodes is the minimum of their degrees, including opposite signs of the same degree since $p$ is odd. Thus $d_{x_*}\ge d_x$ for all $x$. In comparing $x_*$ and $\rho$ the mutual factor cancels, as do all factors of degrees below $t$. Consequently
\[
 d_{x_*}-d_\rho=b\binom{N-t}{2}+e(N-t),\qquad
 \vp(w_\rho)=H+t.
\]
Lagrange interpolation of $Z^k$ at $\mathcal X$ and extraction of its leading coefficient in degree $L$ give
\begin{equation}\label{eq:cancel}
 \sum_{x\in\mathcal X}w_x x^k=0\qquad(0\le k<L).
\end{equation}

Put $u=u_0+w_1$, which remains a unit. Construct an upper triangular matrix $W$ with bottom row $(0,1)$ and top row $(1+f(y),g_*(y))$. Give $g_*$ the term $w_\rho y^t$. For nodes $p^j$ other than $1,\rho$ add $w_{p^j}y^j/u$ to $f$. For every remaining node $\sigma p^j$ add $w_{\sigma p^j}y^j$ to $g_*$. This rule also handles $\sigma=1$, assigning every higher duplicate to $f$ just once. All positive-degree coefficients have valuation at least $g(N)$ and the shape \eqref{eq:target} holds. Put $T(y)=W(py)DW(y)^{-1}$. Inversion and multiplication preserve the coefficient lower bound by the subadditivity used in Lemma~\ref{lem:gauge}. Its orbit from the constant vector $(u,1)^\tr$ in \eqref{eq:orbit} differs in its first coordinate by exactly \eqref{eq:cancel} and has identical second coordinate. This includes $k=0$, so the actual initial data agree. The new target has valuation exactly $H$. Substitution of $L=b(N-t)+O(1)$ gives the asymptotic claim.
\end{proof}

The competing matrices in this proof need only have the specified analytic bounds and Taylor pattern. Imposing a particular determinant, reflection identity or recurrence may give more information. In particular the optimality theorem concerns the whole analytic class. In applications to a single sequence we use its guaranteed precision.

\begin{remark}[More general valuation bounds]\label{rem:strong}
The same proofs use any nondecreasing, integer-valued subadditive $g$ with $g(0)=0$, $g(1)=1$ and $g(j)\to\infty$. For example take
\[
 B_p(i)=\min_{j\ge i}\big(j-\vp(j!)\big).
\]
Indeed $B_p(i+j)\le B_p(i)+B_p(j)$ follows by adding minimizing indices and using the integrality of binomial coefficients. The other properties follow from the definition and $\vp(j!)\le(j-1)/(p-1)$ for $j\ge1$. Thus $B_p(i)\ge\ceil{(p-2)i/(p-1)}$. Keeping $B_p$ can gain a digit.
\end{remark}

\section{The recurrence applications}\label{sec:rows}

We now specify which observations of the recurrence supply the coefficients used by the inversion. The quartic term provides the first arithmetic specialization.

\subsection{The quartic value}
\cite[Theorem~2.1]{II} gives \eqref{eq:rec} for \eqref{eq:tri} with $\sigma=\chi$ and $g=B_p$. Its Theorems A, 9.5 and 13.2 give the vanishing of the first two degrees of the first row and \eqref{eq:original}. These are the external arithmetic inputs for this subsection.

\begin{corollary}\label{cor:zeta}
In the triangular row use
\[
 U_k=A(p^km),\qquad V_k=A(p^km-1),\qquad p\nmid m A(m-1).
\]
Then \eqref{eq:obs} and Theorem~\ref{thm:height} with $t=4$, $\calJ=\{3\}$ recover $\delta_p$. Multiplication by $2\chi/27$ recovers the special value in \eqref{eq:original}. In particular \eqref{eq:tri-test} holds.
\end{corollary}
\begin{proof}
The first row of $W_1,W_2$ vanishes by the coefficient equation. The first row of $W_3$ is $(p^3a/(p^3-1),0)$. In degree four the term from $T_3W_1$ vanishes in the first row since it uses only the first row of $W_1$. We obtain
\[
 e_1^\tr W_4=(0,p^4\delta_p/(\chi p^4-1)).
\]
Thus \eqref{eq:target} holds. Set $m=1$, $N=5$, $e=0$. We have $V_0=1$, $P(Z)=(Z-1)(Z-p^3)$, $Q=1$, and $J_k=4k+7$. Here $B_p(5)=5-\mathbf1_{p=5}$ by the factorial estimate and inspection of $j=5$. Hence $H=k+1-\mathbf1_{p=5}$. The scalar criterion \eqref{eq:scalar-test} proves \eqref{eq:tri-test} because $27\chi/2$ is a unit.
\end{proof}

A direct formula useful with short input is
\begin{equation}\label{eq:short}
 \delta_p\equiv
 \frac{U_{k+2}-(1+p^3)U_{k+1}+p^3 U_k}
 {p^{4k+7}m^4(\chi p-1)V_k}
 \pmod {p^{k+1-\mathbf1_{p=5}}}.
\end{equation}
Indeed $\rho-p^3=p^3(\chi p-1)$ and $\rho^k\chi^{-k}=p^{4k}$. This gives a recurrence criterion for the two exceptional primes found in \cite{II}. For any $p\ge7$,
\[
 \delta_p\in p\Zp
 \quad\Longleftrightarrow\quad
 A(p^2)-(1+p^3)A(p)+3p^3\equiv0\pmod {p^8}.
\]
The possibility of valuation at least two is tested with $k=1$ and modulus $p^{13}$. These criteria use anchor values of the weight function. Simplicity of a weight zero also needs derivative data.

\begin{example}[Seven initial heights]
Take $p=5$, $m=1$, $N=7$, $e=0$ and the ceiling bound $g(i)=\ceil{3i/4}$. Then $P$ has roots $1,5^3,\pm5^5,\pm5^6$, and $Q$ has roots $\pm5,\pm5^2$. Formula \eqref{eq:H} gives $H=8$, and $J_0=23$. Exact evaluation of \eqref{eq:tri} up to $5^6$ yields
\[
 \delta_5\equiv324066\pmod{390625}.
\]
The independent harmonic evaluation in Section~\ref{sec:checks} gives the same residue. Although $p=5$ is unramified in the character of conductor three, it affects the precision of the fourth reciprocal sum since $4=p-1$.
\end{example}

\subsection{Quadratic constants in four Zagier rows}
For each row use $A(0)=1$, $A(1)=b_0$ and
\[
 (n+1)^2 A(n+1)=(a n(n+1)+b_0)A(n)-c_0n^2 A(n-1).
\]
Let $\theta_f=\chi_{-f}$ for $f=3,4$ and $\sigma=\theta_f(p)$. The integer $u_A$ records the multiplicity in the residue calculation of Theorem~\ref{cart:arith}.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Row&$a$&$b_0$&$c_0$&$f$&$u_A$& second seed $m'$\\\midrule
$\mathrm B$&9&3&27&3&3&3\\
$\mathrm C$&10&3&9&3&1&2\\
$\mathrm E$&12&4&32&4&2&2\\
$\mathrm F$&17&6&72&3&10&2\\\bottomrule
\end{tabular}
\end{center}
The leading defect modulo $p$ in \cite[Theorem 1.5]{PM} motivates a stronger question. We need the residue modulo $p^r$ of the normalized defect, even when the leading digit vanishes. Theorem~\ref{cart:main} at $T=0$, Theorem~\ref{cart:arith} and Proposition~\ref{cart:ar:transform} in the appendices give, for $r\ge1$ and fixed $m\ge1$,
\begin{align}
 \frac{A(p^rm)-A(p^{r-1}m)}{p^{2r}}
 &\equiv\alpha_A m^2 A(p^{r-1}m-1)\pmod {p^r},\label{eq:alpha-old}\\
 \alpha_A&=u_A\,\frac{\sigma f^2}{2}L_p(2,\theta_f\wt^{-1}).\label{eq:alpha}
\end{align}
We use these identities to determine an entire coefficient row.

\begin{corollary}\label{cor:quadratic}
For $p\ge5$ in the four quadratic rows the target in \eqref{eq:target} is $\Delta=\alpha_A$ with $t=2$, $\calJ=\varnothing$. Theorem~\ref{thm:height} applies with $g=B_p$. Recovering $L_p$ costs one extra digit for row $\mathrm F$ at $p=5$ and zero extra digits in the other cases.
\end{corollary}
\begin{proof}
Theorems 4.1 and 6.1 of \cite{I} give $T(0)=\diag(1,\sigma)$, first row $(1,0)+O(y^2)$ and the bound for the first row. For B and F the reflection identity there expresses the second row through the first row at $-y$ multiplied by $\sigma\exp(y\log(c_0^{p-1}))$ and unit constants. Its coefficient in degree $i$ satisfies the same bound, by subadditivity of $B_p$ and the factorial estimate. In these rows $p\nmid c_0$.

Write $p^{-2}e_1^\tr T_2=(x_1,x_2)$. Substitute $y=p^{r-1}m$ into the transfer and divide by $p^{2r}m^2$ for the two seeds $m=1,m'$. Terms of degree at least three tend to zero since $T$ is restricted. By \eqref{eq:alpha-old}, $(x_1,x_2-\alpha_A)$ times the matrix formed by the two input columns tends to zero. That matrix is invertible over $\Zp$ uniformly in $r$ since modulo $p$ the two original columns are multiplied on the left by $D^{r-1}$, and the original determinants in table order are $6,-6,-4,-6$. In B, $A(2)=9$, $A(3)=21$, explaining the choice of $m'=3$. It follows that $(x_1,x_2)=(0,\alpha_A)$. The first two coefficient equations for $W$ give the desired shape. The valuation of the scalar in \eqref{eq:alpha} proves the last assertion.
\end{proof}

\subsection{The conductor-five cubic}
For $(\eta)$ replace $9,3,+27$ in \eqref{eq:tri} by $11,5,-125$ and start at $A(1)=5$. Let $\xi(a)=(a/5)$ and $\sigma=\xi(p)$, $p\ge7$. The input from \cite[Theorems 7.1, 13.1 and 14.1]{I} is
\begin{align}
 K_p&=\frac{125\sigma}{2}L_p(3,\xi\wt^{-2}),&
 e_1^\tr T(y)&=(1,0)+(py)^3(0,K_p)+O(y^4),\label{eq:eta}\\
 T(0)&=D,&\vp(T_i)&\ge i/3-50\qquad(i>0).\notag
\end{align}
In particular the coefficient estimate is weaker here. For a short calculation on seed one the scalar part of Theorem 13.1 already gives
\[
 K_p\equiv\frac{A(p^{k+1})-A(p^k)}{p^{3(k+1)}A(p^k-1)}\pmod{p^{k+1}}.
\]
For arbitrary target precisions there is also a quadratic growth law in the number of observed heights.

\begin{corollary}\label{cor:eta}
Start the observations at height $s=13$, with $X_0=(A(p^s),A(p^s-1))^\tr$ and $m=1$. Take $t=3$, $\calJ=\varnothing$, $g(i)=i$ in Theorem~\ref{thm:height}. When $H>3s$, the quotient $p^{-3s} C_k/D_k'$ recovers $K_p$ modulo $p^{H-3s}$.
\end{corollary}
\begin{proof}
Use $T(p^s y)$. Applying the coarse estimate uniformly would allow $s=51$. To reduce the shift, use the reflection identity of \cite[Theorem 7.1]{I}. For $c_0=125$ the second row is
\[
 \sigma\exp(y\log_p(c_0^{p-1}))
       \big(T_{12}(-y)/c_0,\ T_{11}(-y)\big).
\]
Here the subscripts denote entries. In degrees $1,2,3$ the first row has valuation at least the degree by \eqref{eq:eta}. The exponential has this property in these degrees since $p\ge7$, and $c_0$ is a unit. Thus both rows satisfy it through degree three. For $i\ge4$ the rescaled coefficient has valuation at least
\[
 13i+\ceil{i/3-50}\ge i ,
\]
since equality holds at $i=4$ and the left side grows by at least $13$ per step. Equation \eqref{eq:eta} gives $\Delta=p^{3s}K_p$. The edge congruence of \cite[Theorem 13.1]{I} at shift zero gives $A(p^s-1)\equiv\sigma^s\bmod p$. Apply the height theorem and divide.
\end{proof}
The shift is a sufficient analytic bound, with no optimality claim. The short calculation is preferable at modest precision.

\subsection{Recovering more than one coefficient}
For completeness consider matrices of any size $a$ over $\OO$ with $T(0)=D\in\mathrm{GL}_a(\OO)$ of finite order $q$. Assume the bound in \eqref{eq:rec}. The matrix equation in Lemma~\ref{lem:gauge} remains invertible integrally, since reduction of its left hand side sends $Y$ to $-DY$. For $a$ unit seeds $m_i$, let $w_i=W(m_i)^{-1}X_0^{(i)}$. Assume their initial columns are invertible as a matrix modulo the maximal ideal, so that $U=(w_i)_i$ is invertible as well.

\begin{proposition}\label{prop:matrix}
The samples $X_{qj}^{(i)}$ for $0\le j<L$ determine all $T_\ell$, $0\le\ell\le R<L$, modulo $p^{g(L)+q\binom{L-R}{2}}$. The inputs here are exact. Uniform working precision with $q\binom{L-1}{2}$ additional digits suffices.
\end{proposition}
\begin{proof}
Interpolate the column function $W(m_i Z)w_i$ at $Z_j=p^{qj}$. Put $P_L=\prod_{j<L}(Z-Z_j)$. In degree $l<L$ its coefficients have valuation at least $q\binom{L-l}{2}$ by the elementary symmetric functions. For every monomial $Z^n$, $n\ge L$, division by the monic $P_L$ has integral quotient. Thus in degrees through $R$ the error in replacing the monomial by its remainder has valuation at least $q\binom{L-R}{2}$. Summation gives the stated bound including $g(L)$. The valuation of each Lagrange denominator is $q\sum_{h\ne j}\min(h,j)\le q\binom{L-1}{2}$. This proves the working precision claim. Constant columns recover $U$. Dividing the degree-$l$ columns by $m_i^l$ and multiplying the resulting matrix by $U^{-1}$ gives $W_l$. Finally $T(y)=W(py)D W(y)^{-1}$ requires only integral operations.
\end{proof}

For $(\zeta)$ the seed pair $1,2$ has determinant $-18$. For $(\eta)$ that determinant is $-10$ and remains a unit after the shift above, by the two scalar and edge congruences. The other four choices were given in Corollary~\ref{cor:quadratic}. For these six rows the entire matrix can therefore be recovered from two rays. This reconstructs the Taylor coefficients as numbers. A character formula for a given coefficient is additional arithmetic information.

\section{One hypergeometric logarithm and all its weights}\label{sec:block}
Increasing the height in \eqref{eq:tri-test} improves our knowledge
of the value at four. The exponent stays fixed. To sample other
weights we now introduce a second observable, the product over a
complete block of residues with a prescribed character. Taking its
logarithm turns multiplication into addition. This logarithm acts
on a product of units. The logarithmic correction to the recurrence
is obtained instead by differentiating with respect to its shift. The Taylor degree can
then vary while the character projection is held fixed. The matches
in \eqref{eq:dictionary} specify exactly where these two kinds of
observations meet.

Let $p$ be odd. Fix a primitive nontrivial character $\theta$ of conductor $f$ prime to $p$, with values in $\OO$. We allow $p\mid\varphi(f)$. Each character is extended by zero off the units. For $1\le a<f$, $(a,f)=1$, let $s_a$ be the unique number in $[0,p-1]$ with $p\mid a+fs_a$, and put $a'=(a+fs_a)/p$. With the rising factorial $(x)_n=\prod_{j=0}^{n-1}(x+j)$ define
\[
 R_a(n)=\frac{(a/f)_{pn}}{(pn)!}\frac{n!}{(a'/f)_n},
 \qquad Q_a(n)=R_a(n)R_a(1)^{-n}.
\]
All quotients are formed in $\Qp$ before reduction. The factor $a'/f$ belongs to the interval $(0,1)$ and $a'\equiv p^{-1}a\bmod f$. Removing one $p$-multiple from each numerator and denominator block gives exactly
\[
 R_a(n)=\prod_{q=0}^{n-1}
 \frac{\prod_{0\le j<p,\ j\ne s_a}(a/f+j+pq)}
      {\prod_{1\le j<p}(j+pq)}.
\]
Therefore $R_a(n)$ is a unit and $Q_a(n)\in1+p\Zp$. Taking logarithms, the common denominator and all occurrences of $\log_p f$ disappear after summation against $\theta(a)$. The numerators $a+fj$ cover the required reduced residue classes exactly once. This proves
\begin{equation}\label{eq:ch-log}
 H_\theta(n)=\sum_{a\in(\Z/f\Z)^\times}\theta(a)\log_p Q_a(n).
\end{equation}
This linear formula works also for characters of order exceeding two.

\subsection{A bounded measure and the choice of variable}
For $q=p^h$, $h\ge1$, and continuous $\phi:\Zp^\times\to\OO$ set
\begin{align}
 S_{h,a}(\phi)&=\sum_{1\le j<aq/f}^{*}\phi(j)-\frac af\sum_{1\le j<q}^{*}\phi(j),\notag\\
 I_h^\theta(\phi)&=\theta(p)^h\sum_{a=1}^{f-1}\theta(a)S_{h,a}(\phi).
 \label{eq:measure}
\end{align}
The following is the construction of \cite[Theorem 14.1]{II}. We give the argument for the full odd-prime range used here.

\begin{lemma}\label{lem:measure}
The functionals converge to a functional $I^\theta$ of norm at most one. If $\phi\bmod p^a$ factors through units modulo $p^h$, level $h$ is exact modulo $p^a$. For $b\ge2$, $\theta(-1)=(-1)^{1-b}$, let
\begin{align}
 u(j)&=\frac{\log_p(j^{p-1})}{\log_p(1+p)},&
 \G_b(T)&=\sum_{i\ge0}I^\theta\left(j^{-b}\binom{u(j)}i\right)T^i.
 \label{eq:amice}
\end{align}
Then $\G_b\in\OO[[T]]$, and for all $z\in\Zp$,
\begin{equation}\label{eq:KL}
 \G_b((1+p)^z-1)=
 -\theta(-1)f^b(f^{p-1})^{-z}
 L_p(b-(p-1)z,\theta\wt^{1-b}).
\end{equation}
For the other parity $I^\theta(j^{-b})=0$.
\end{lemma}
\begin{proof}
For a function constant modulo $q$ write $pa=lf+a'$ with $1\le a'<f$. At level $h+1$ the interval contains $l$ complete blocks and the interval for $a'$ at level $h$. The subtraction of its mean length cancels exactly $l$ complete sums. Since $a\mapsto a'$ is a permutation and $\theta(a)=\theta(p)^{-1}\theta(a')$, the functional stabilizes. The same reasoning holds modulo $p^a$ when the reduction factors through this finite quotient. Every coefficient is integral. Uniform approximation by locally constant functions proves the limit and the norm bound. The involution $j\mapsto q-j$ exchanges the two complementary intervals. It gives $I^\theta(\phi(-j))=-\theta(-1)I^\theta(\phi(j))$, first on locally constant functions and then in general.

Use the Bernoulli polynomials with $B_1(x)=x-1/2$, and put
\[
 B_{k,\theta}=f^{k-1}\sum_{a=1}^{f-1}\theta(a)B_k(a/f).
\]
For nonnegative integers $z$ with $k=1-b+(p-1)z>1$, the integrand in the binomial evaluation of \eqref{eq:amice} is $j^{k-1}$. First allow multiples of $p$. Write $r_a$ for the representative in $[1,f-1]$ of $aq\bmod f$. The partial sum before centering is
\[
 \frac{B_k(1+aq/f-r_a/f)-B_k(1)}{k}.
\]
The second term cancels on summation, and the complete power sum tends to zero since $B_k(1)=B_k(0)$ for $k>1$. With $k$ fixed we may drop $aq/f$ in the limit. Reflection gives $B_k(1-r_a/f)=(-1)^k B_k(r_a/f)$, and $\theta(p)^h\theta(a)=\theta(r_a)$. Restoring the star subtracts $\theta(p)p^{k-1}$ times the previous level. The result is
\[
 \theta(-1) f^{1-k}(1-\theta(p)p^{k-1}) B_{k,\theta}/k.
\]
By convention $L_p(1-k,\theta\wt^{1-b})=-(1-\theta(p)p^{k-1})B_{k,\theta}/k$ in this class. The indicated $z$ are dense in $\Zp$, and continuity extends the equality. The binomial evaluation is justified by uniform convergence on $T\in p\Zp$. The nontrivial tame part excludes a pole.
\end{proof}

Put $v=\log_p(f^{p-1})/\log_p(1+p)\in\Zp$. The factor $(f^{p-1})^{-z}$ in \eqref{eq:KL} is the unit series $(1+T)^{-v}$ in $T=(1+p)^z-1$. In the usual variable $(1+p)^s-1$ the substitution $s=b-(p-1)z$ is given by $(1+p)^b(1+T)^{-(p-1)}-1$. Its constant term belongs to $p\Zp$ and its linear coefficient is a unit. The inverse is given by the inverse affine map on exponents. Reduction modulo the maximal ideal gives an invertible substitution fixing the origin, so these changes preserve the order of a nonzero reduction.

\subsection{The exact profile at every order}

Expanding the logarithmic difference separates its dependence on the argument from the inverse moments. Each Taylor degree then identifies one of these moments.

\begin{theorem}\label{thm:expansion}
The function \eqref{eq:raw} on nonnegative integers extends uniquely to a restricted analytic function on $\Zp$. With $M_j=I^\theta(x^{-j})$, its expansion is
\begin{align}
 H_\theta(X)&=\sum_{j\ge2}\frac{p^j}{j}M_j(X^j-X)\label{eq:all}\\
 &=I^\theta\left(X\log_p(1-p/x)-\log_p(1-pX/x)\right).\notag
\end{align}
It converges for $|X|_p<p$. For every compatible $j$, \eqref{eq:head} holds. The tail from degree $J\ge2$, including the linear compensators, is divisible by $p^{J-\floor{\log_p J}}$ on the closed unit disc.
\end{theorem}
\begin{proof}
Let $N=(p-1)p^l$, $l\to\infty$. For each unit $r$, $(r^N-1)/N\to\log_p r$ by the exponential on $1+p\Zp$. In the difference in \eqref{eq:raw} the terms $1$ cancel. For any positive integer $m$, generalized Faulhaber summation gives
\[
 \sum_{r=1}^{fm}\theta(r)r^N
 =\sum_{j=1}^{N+1}\frac1j\binom{N}{j-1} B_{N+1-j,\theta}(fm)^j .
\]
Indeed sum $(a+fl)^N$ over $0\le l<m$, expand $B_{N+1}(a/f+m)-B_{N+1}(a/f)$, and use the definition above. Subtract $\theta(p)p^N$ times the expression at $m=n$ from its value at $m=pn$. The factor for index $j$ becomes $1-\theta(p)p^{N-j}$. The term $j=N+1$ vanishes since $B_{0,\theta}=0$, and normalization by $n$ times the value at $1$ cancels $j=1$.

For $2\le j\le N$ put $s=N+1-j$. Dividing by $N$, the coefficient of $n^j-n$ becomes
\begin{equation}\label{eq:finiteco}
 \frac{(fp)^j}{j}\binom{N-1}{j-1}
            (1-\theta(p)p^{s-1})\frac{B_{s,\theta}}s.
\end{equation}
This uses $(N-j+1)\binom{N}{j-1}/N=\binom{N-1}{j-1}$. Terms of the wrong parity vanish by reflection, including $s=1$.

For uniformity even if $p$ divides the order of the character, consider
\[
 \frac{\sum_{a=1}^f\theta(a)(1+T)^a}{(1+T)^f-1}\in\OO[[T]].
\]
The numerator has zero constant term and after removal of $T$ the denominator is a unit. Substituting $T=\exp Z-1$ gives coefficients of $Z^{s-1}/(s-1)!$ equal to $B_{s,\theta}/s$ by the defining generating series. Powers of $\exp Z-1$ have integral coefficients in this divided-power basis, by the integer Stirling numbers. Thus $B_{s,\theta}/s$ is integral. The valuation of \eqref{eq:finiteco} is at least $j-\vp(j)$, bounded below by the nondecreasing function $j-\floor{\log_p j}$.

For fixed compatible $j$, $\binom{N-1}{j-1}\to(-1)^{j-1}$ and $1-s=j-N\to j$ in $\Zp$. For all sufficiently large $l$ interpolation makes the last two factors in \eqref{eq:finiteco} equal to $-L_p(j-N,\theta\wt^{1-j})$. Lemma~\ref{lem:measure} at $b=j,z=0$ now gives the limit $p^j M_j/j$. The uniform bound permits passage to the sum and proves the error estimate. Expansion of the two logarithms gives the integral identity, since the linear terms cancel. The radius follows from the same bound. Density gives uniqueness.
\end{proof}

\begin{remark}[Comparison with the beta function]
With $B_p(x,y)=\Gamma_p(x)\Gamma_p(y)/\Gamma_p(x+y)$ in the notation of \cite{AH}, the logarithm of $R_a(n)$ is $-\log_p B_p(a/f,pn)$ by Morita's functional equation. The denominator uses $(pn)!$ with multiples of $p$ removed, whereas $\Gamma_p(pn)$ omits the endpoint $pn$, which is already removed. The two signs from the gamma quotients cancel. The minus sign here and the minus sign of the character transform in \cite[Theorem 2.5]{AH} explain the sign $(-1)^j$ in \eqref{eq:head}. The proof above supplies a second route to this classical expansion.
\end{remark}

\subsection{Six explicit matches with the recurrence constants}
To indicate the conductor, write $M_j(\theta)$ for the moments of Theorem~\ref{thm:expansion}. Combining the preceding calculation with \eqref{eq:original}, \eqref{eq:alpha} and \eqref{eq:eta} gives
\begin{equation}\label{eq:dictionary}
\begin{aligned}
 \alpha_A&=\frac{u_A\theta_f(p)}2 M_2(\theta_f) &&(A=\mathrm B,\mathrm C,\mathrm E,\mathrm F),\\
 K_p&=-\frac{\xi(p)}2 M_3(\xi) &&((\eta),\ p\ge7),\\
 \delta_p&=\frac{\psi(p)}6 M_4(\psi) &&((\zeta),\ p\ge5).
\end{aligned}
\end{equation}
The quartic coefficient of the hypergeometric logarithm therefore satisfies
\[
 {\quad [X^4]H_\psi(X)=\tfrac32\psi(p)p^4\delta_p.\quad}
\]
In particular the same conductor-three logarithm measures the quadratic rows B, C, F and the quartic row $(\zeta)$ in different degrees. These degrees lie on distinct Teichmüller branches for $p\ge5$. The match concerns the specified coefficients. Inferring the higher coefficients of $T$ from the higher terms of $H_\psi$ would require a further identity.

\section{Recovering the two halves of a quadratic orbit}\label{sec:split}
Assume here that $\theta$ is quadratic, still primitive and nontrivial. Put
\[
 Q_\pm(n)=\prod_{\substack{1\le a<f\\\theta(a)=\pm1}}Q_a(n),\quad
 S_f(n)=\sum_{\substack{1\le a<f\\(a,f)=1}}\log_p Q_a(n),\quad
 J_j(f)=\sum_{d\mid f}\mu(d)(f/d)^j .
\]
Here $\mu$ is the Möbius function. We treat both parities and retain the symmetric factor, which affects nonlinear precision.

\begin{theorem}\label{thm:halves}
Write $Z_j=L_p(j,\wt^{1-j})$ for odd $j\ge3$. The two products extend from nonnegative integers to $\Zp$ by the identities
\begin{align}
 S_f(X)&=\sum_{\substack{j\ge3\\j\ {\rm odd}}}
 \frac{(-p)^j}{j}\big(J_j(f)-\varphi(f)\big)Z_j(X^j-X),\label{eq:symmetric}\\
 Q_\pm(X)&=\exp\big((S_f(X)\pm H_\theta(X))/2\big).
 \label{eq:halves}
\end{align}
The tail of \eqref{eq:symmetric} starting at $J\ge3$ has valuation at least $J-1-\floor{\log_p J}$.
\end{theorem}
\begin{proof}
Put $V(n)=\sum_{1\le r\le pn}^{*}\log_p r$ and $H_1(n)=V(n)-nV(1)$. In the numerator of the product over reduced classes remove the condition $(r,f)=1$ by Möbius inversion. Multiples of $d\mid f$ contribute $V(fn/d)$ and a term linear in $n$ from $\log_p d$. Normalization removes that linear term and the one from $\log_p f$. Each denominator contributes $H_1(n)$. Hence
\[
 S_f(n)=\sum_{d\mid f}\mu(d)\big(V(fn/d)-nV(f/d)\big)-\varphi(f)H_1(n).
\]
To compute $H_1$, repeat the power-sum argument of Theorem~\ref{thm:expansion} for $N=(p-1)p^l$. One can sum over $0\le r<pn$, since $pn$ and $0$ are omitted by the star. For $2\le j\le N$ the coefficients are \eqref{eq:finiteco} with $f=1$, $\theta(p)=1$ and ordinary Bernoulli numbers. The extra coefficient at $N+1$ is $p^{N+1}(1-p^{-1})/(N(N+1))$, which tends to zero. Even $j$ disappear since $s=N+1-j$ is odd and the factor $1-p^{s-1}$ kills $s=1$.

For odd $j\ge3$ the von Staudt--Clausen bound gives $\vp(B_s)\ge-1$. For $2\le j\le N$ we have
\[
 \vp(j)+\vp(N+1-j)\le\floor{\log_p j}.
\]
Indeed if $j-1<p^l$ then the second valuation is $\vp(j-1)$ and only one can be positive. If $j-1\ge p^l$, both integers are below $p^{l+1}$ and their sum is $N+1$, a unit for $l\ge1$. We may take $l\ge1$ throughout. Thus the coefficient has valuation at least $j-1-\floor{\log_p j}$. For fixed odd $j$ we may interpolate and take the limit as before, since $j$ differs from the possible pole at $1$. The answer for $H_1$ is $\sum_{j\ge3,\ j\ {\rm odd}}(-p)^j Z_j(X^j-X)/j$. In the normalized difference with argument scaled by $f/d$, every term gains exactly $(f/d)^j$. This gives \eqref{eq:symmetric}. By \eqref{eq:ch-log}, $H_\theta$ is the difference of the two logarithms and $S_f$ is their sum. Both functions take values in $p\Zp$ by continuity from nonnegative integers. Inversion of the logarithm gives \eqref{eq:halves}.
\end{proof}

\begin{corollary}\label{cor:seven}
For an even quadratic character and $p\ge11$, write $\Psi_j(X)=(X^j-X)/j$. On $\Zp$ we have
\begin{align*}
 \log_p(Q_+/Q_-)&\equiv
     p^3M_3\Psi_3+p^5M_5\Psi_5+p^7M_7\Psi_7\pmod {p^8},\\
 Q_+-Q_-&\equiv H_\theta+\tfrac12 S_fH_\theta \pmod {p^8}.
\end{align*}
\end{corollary}
\begin{proof}
The tail of the odd series starts at $9$. Theorem~\ref{thm:expansion} gives the first line. In \eqref{eq:symmetric} the cubic term has valuation at least three for $p\ge11$, since for $s=N-2$ one has $p-1\nmid s$ and $p\nmid s$. Higher terms satisfy the required bound directly. Hence both logarithms are divisible by $p^3$. In the exponential all terms of degree $m\ge3$ have valuation at least $3m-\vp(m!)\ge8$. Subtracting the two quadratic expansions gives the second line.
\end{proof}

\begin{example}[A necessary seventh weight]\label{ex:8}
Take $f=8$, $\theta=\chi_8$ with positive classes $1,7$ and negative classes $3,5$, and $p=13$. The level-one measure gives
\[
 (M_3,M_5,M_7)\equiv(10,10,11)\pmod {13}.
\]
To check this, the complete sums vanish in these weights, $\theta(13)=-1$, and complementary intervals agree modulo $13$ by reflection in odd weight. Thus $M_j\equiv2(2^{-j}+3^{-j}+4^{-j})\bmod13$. At $n_i=2,3,4$ the determinant of the three profile columns equals
\[
 \frac{\prod_i n_i(n_i^2-1)\prod_{i<k}(n_k^2-n_i^2)}{3\cdot5\cdot7}.
\]
This follows by removing $n_i(n_i^2-1)$ from each row and using monic polynomials in $n_i^2$ of degrees $0,1,2$. It is a unit at $13$. Thus even arbitrary changes of the cubic and quintic amplitudes cannot absorb the seventh term modulo $13^8$. This concerns the logarithmic ratio. The symmetric correction is additionally required for the difference of the products.
\end{example}

\subsection{The exact cost of separating polynomial profiles}
The factorials below quantify the dependence of the preceding example on the size of $p$. The statements concern raw profiles, with the factors $p^j/j$ incorporated in their amplitudes.

\begin{proposition}\label{prop:smith}
For $r\ge1$ the integer evaluation matrix of $X^{2j+1}-X$, $1\le j\le r$, at $2,\ldots,r+1$ has Smith factors $(2j+1)!$. For $X^{2j}-X$ at the signed points $\pm1,\ldots,\pm r$, the Smith factors over $\Zp$ are $(2j)!$ up to units. The maximum losses in recovering arbitrary integral amplitudes are $\vp((2r+1)!)$ and $\vp((2r)!)$, respectively. Neither loss can be decreased by including all integer inputs.
\end{proposition}
\begin{proof}
For odd profiles the monic polynomials
\[
 P_j(X)=X\prod_{i=1}^j(X^2-i^2)=(2j+1)!\binom{X+j}{2j+1}
\]
are an integral triangular change of basis with unit diagonal. Indeed they are odd and vanish at $1$, which fixes the linear term. After division of the $j$th column by its factorial the evaluation matrix is lower triangular with diagonal $1$. The successive factorials divide one another. Also $P_r$ takes values divisible by $(2r+1)!$ on every integer and has leading coefficient $1$, which proves necessity.

For the even profiles form half sums and half differences at $\pm n$. The half sums are evaluations of $X^{2j}$, and the differences are $-n$ times the row at $1$ of the half sums. They can be removed by integral row operations. Use the monic even polynomials
\[
 E_j(X)=X^2\prod_{i=1}^{j-1}(X^2-i^2)
 =\frac{(2j)!}{2}\left(\binom{X+j}{2j}+\binom{X+j-1}{2j}\right).
\]
The equality follows by factoring the common $2j-1$ terms in the two falling products. The resulting binomial matrix at $1,\ldots,r$ is lower triangular with diagonal $1$, and $2$ is invertible. Finally $E_r(X)-E_r(1)X$ is a combination of the original profiles with last coefficient $1$. It takes values in $(2r)!\Zp$ on every integer. Multiplying these two last-column witnesses by $p^{h-1}$ shows necessity for recovering amplitudes modulo $p^h$.
\end{proof}

\section{Sharp precision for a finite Iwasawa jet}\label{sec:weight}
Even exact identities between special values do not determine the
cost of interpolation. The weight nodes all reduce to zero modulo
$p$, so division by their differences loses digits. To decide which
Taylor coefficients are forced by noisy data we need both an
interpolation bound and examples of distinct series that the
observations fail to separate.

Fix $b\ge2$ with $\theta(-1)=(-1)^{1-b}$. To return to a single weight disc put
\[
 k_i=b+(p-1)i,\qquad t_i=(1+p)^{-i}-1\qquad (i\ge0).
\]
Lemma~\ref{lem:measure} gives the exact identity
\begin{equation}\label{eq:family}
 \G_b(t_i)=M_{k_i}.
\end{equation}
In particular the conductor factor in \eqref{eq:head} must be retained when interpolating the $M_{k_i}$. We study an arbitrary $G(T)=\sum_{\nu\ge0}c_\nu T^\nu\in\OO[[T]]$. A jet of length $r$ at precision $h$ is the class of $G$ modulo $(T^r,p^h)$. Uniform observation precision $B$ means that each observed value is known modulo $p^B$. The domain of observation below is the rational disc $p\Zp$, even when the coefficients lie in $\OO$.

\begin{theorem}[Exact uniform weight precision]\label{thm:weight}
For integers $r,h\ge1$ set $m=r+h-1$ and define
\begin{align*}
 P_0(T)&=1,& P_j(T)&=\prod_{0\le i<j}(T-t_i),\\
 a_j&=\min_{0\le \nu<r}\vp([T^\nu]P_j),&
 d_j&=j+\vp(j!).
\end{align*}
Use the convention $a_j=+\infty$ when every indicated coefficient is zero. The jet of length $r$ at precision $h$ is determined by the $m$ values $G(t_0),\ldots,G(t_{m-1})$ at uniform precision
\begin{equation}\label{eq:B}
 {\qquad B=\max_{\substack{0\le j<m\\ a_j<h}}\{h-a_j+d_j\}.\qquad}
\end{equation}
For arbitrary integral series, precision $B-1$ is insufficient even with observations at every point of $p\Zp$.
\end{theorem}
\begin{proof}
For $t\in p\Zp$ one has $G(T)=G(t)+(T-t)G_1(T)$ with $G_1\in\OO[[T]]$. Explicitly its coefficient in degree $i$ is $\sum_{n>i}c_nt^{n-1-i}$, an integral convergent sum. Applying this operation successively gives
\[
 G(T)=\sum_{0\le j<m}\beta_jP_j(T)+P_m(T)G_m(T)
\]
with every $\beta_j$ and every coefficient of $G_m$ integral. In $[T^\nu]P_j$ each product contains $j-\nu$ factors in $p\Zp$ if $\nu\le j$. Consequently $a_j\ge\max(0,j-r+1)$ and $a_m\ge h$. The remainder and the terms with $a_j\ge h$ may be discarded.

For a retained $j$, evaluating through node $t_j$ gives a triangular interpolation system. Its unique solution for the leading coefficient of the degree-$j$ interpolant is
\[
 \beta_j=\sum_{i=0}^j \frac{G(t_i)}{\prod_{0\le l\le j,\ l\ne i}(t_i-t_l)} .
\]
For distinct $x,y\in\Zp$, the power series of $\log_p$ and $\exp$ for odd $p$ give
\[
 \vp((1+p)^x-(1+p)^y)=1+\vp(x-y).
\]
The $i$th denominator thus has valuation $j+\vp(i!)+\vp((j-i)!)\le d_j$. The observation error in $\beta_j$ has valuation at least $B-d_j$, which is at least $h-a_j$. Multiplication by $P_j$ proves the desired precision through degree $r-1$.

For the converse, every $T\in p\Zp$ has the form $(1+p)^z-1$ with $z\in\Zp$. Then
\[
 \vp(P_j(T))=j+\vp\left(\prod_{i=0}^{j-1}(z+i)\right)\ge d_j .
\]
This follows by continuity of $\binom{z+j-1}j$ from nonnegative integers and also holds at a root with infinite valuation. Equality holds at $T=t_j$. Choose an index attaining \eqref{eq:B}. The two integral series
\[
 0,\qquad p^{h-a_j-1}P_j(T)
\]
agree at every allowed point modulo $p^{B-1}$, yet the second has a coefficient of valuation $h-1$ below degree $r$. This proves necessity.
\end{proof}

\begin{corollary}\label{cor:lambda}
For $h=1$ the exact precision is $B=r+\vp((r-1)!)$. For $r=1$ it is $h$. If $G$ has a unit coefficient, its Iwasawa $\lambda$ is the smallest index with a unit coefficient. The length-$r$ reconstruction detects its value if $\lambda<r$ and otherwise certifies $\lambda\ge r$ under this hypothesis.
\end{corollary}
\begin{proof}
For $j<r$ the leading term is present, hence $a_j=0$. For $h=1$ these are all the retained indices, and $d_j$ increases with $j$. For $r=1$, $P_j(0)=0$ as soon as $j\ge1$. For the last assertion reduce the recovered coefficients modulo the maximal ideal of $\OO$. The order of this reduction is the degree of the distinguished part by Weierstrass preparation. The changes described after Lemma~\ref{lem:measure} preserve this order.
\end{proof}

The assertion about $\lambda$ requires a nonzero reduction. A vanishing finite jet alone cannot exclude positive $\mu$. Also the sharpness assertion concerns the class $\OO[[T]]$. The indistinguishable examples need not be series attached to Dirichlet characters. The sample count $m$ is sufficient and is not asserted to be minimal.

\begin{corollary}[Simple zero in the rational disc]\label{cor:zero}
Suppose $\G_b$ has coefficients in $\Zp$. If $p\mid M_b$ and
\begin{equation}\label{eq:deriv}
 \frac{M_{b+p-1}-M_b}{p}\not\equiv0\pmod p,
\end{equation}
then $\lambda=1$. There is exactly one zero in $p\Zp$ and it is simple. For $h\ge2$ the length-$h$ jet at precision $h$ determines its $T$-coordinate modulo $p^h$ and its weight $s$ modulo $p^{h-1}$.
\end{corollary}
\begin{proof}
Here $t_1=-p/(1+p)$ so that the left side of \eqref{eq:deriv} is $-c_1\bmod p$. The constant is $M_b$. Hensel lifting gives existence and simplicity, and the divided difference at any two points in $p\Zp$ is a unit since it reduces to $c_1$. This gives uniqueness and stability of the root modulo $p^h$. Terms of degree at least $h$ vanish there at this precision. Passing to $s=b-(p-1)\log_p(1+T)/\log_p(1+p)$ loses one digit.
\end{proof}

For the original branch, $\G_4(0)=6\chi\delta_p$. The first new weight is $p+3$. In particular high precision at weight four does not by itself implement \eqref{eq:deriv}. The two series $C+T$ and $C+T^2$, with $C\in p\Zp$, have identical anchor and different orders of reduction. This illustrates the missing datum in an abstract inference from the anchor.

\section{From block observations to a full branch}\label{sec:return}
The intermediate values required in Theorem~\ref{thm:weight} can be produced in two ways. The following bounds are sufficient. We make no claim that either full procedure minimizes the cost of computing the input logarithms.

\begin{proposition}[Consecutive arguments]\label{thm:consecutive}
Take $m,B$ from Theorem~\ref{thm:weight}, $K=b+(p-1)(m-1)$, and choose $D\ge K$ satisfying
\[
 D+1-\floor{\log_p(D+1)}\ge B+K .
\]
The values $H_\theta(n)$ at $0,\ldots,D$ modulo $p^{B+K+\vp(D!)}$ determine the length-$r$ jet of $\G_b$ modulo $p^h$.
\end{proposition}
\begin{proof}
Let $F$ be the polynomial of degree at most $D$ interpolating the exact values. In the Lagrange formula the denominator at $n$ is $(-1)^{D-n}n!(D-n)!$ and its valuation is at most $\vp(D!)$. Thus the supplied precisions determine every coefficient of $F$ modulo $p^{B+K}$.

There is no second factorial loss for the analytic tail. In fact, interpolation of each monomial $X^j$ gives its remainder modulo $\prod_{n=0}^D(X-n)$, whose coefficients are integral because the divisor is monic. The remainders may be summed with the coefficients of the restricted series, as those coefficients tend to zero. By Theorem~\ref{thm:expansion} the terms above $D$ alter no coefficient of degrees $2,\ldots,D$ modulo $p^{B+K}$. The linear compensators do not affect these degrees. For $j=k_i$, $0\le i<m$, form $j[X^j]F/p^j$. Since $j\le K$, this determines $M_j\bmod p^B$. Apply \eqref{eq:family} and Theorem~\ref{thm:weight}.
\end{proof}

\subsection{Sparse arguments along a single ray}
Let $\mathcal A$ be the set of integers $j\ge2$ with $\theta(-1)=(-1)^{1-j}$. It starts at $2$ or $3$ and has step two. Define
\[
 Y_k=\frac{H_\theta(p^{k+1})-pH_\theta(p^k)}{p},\qquad k\ge0.
\]
The linear term disappears, giving
\begin{equation}\label{eq:Y}
 Y_k=\sum_{j\in\mathcal A}(p^{j-1}-1)\frac{p^j}{j}M_j(p^j)^k .
\end{equation}

\begin{proposition}[One ray of logarithms]\label{thm:sparse}
Take $j,N\in\mathcal A$ with $N>j$, put $a=(N-j)/2$ and set
\[
 F_{j,N}(Z)=\prod_{\substack{\ell\in\mathcal A,\ \ell<N\\\ell\ne j}}(Z-p^\ell),
 \qquad
 H_{j,N,k}=(N-j)k+N-\floor{\log_p N}-j+\vp(j)+a(a-1).
\]
For every positive $h'\le H_{j,N,k}$ one has
\begin{equation}\label{eq:sparse}
 M_j\equiv
 \frac{j F_{j,N}(\shift)Y_k}
 {(p^{j-1}-1)p^{j(k+1)} F_{j,N}(p^j)}\pmod{p^{h'}} .
\end{equation}
It suffices to supply $H_\theta(p^i)$ for $k\le i\le k+1+\deg F_{j,N}$ at the uniform precision
\[
 h'+1+j(k+1)-\vp(j)+
    \sum_{\substack{\ell\in\mathcal A,\ \ell<N\\\ell\ne j}}\min(\ell,j).
\]
\end{proposition}
\begin{proof}
The filter kills every term below $N$ except the desired term in \eqref{eq:Y}. A term of degree $i\ge N$ has initial valuation at least $i-\vp(i)$. Normalizing the amplitude and the height costs $j-\vp(j)$ and gains $(i-j)k$. For the polynomial ratio, factors with $\ell<j$ have equal valuation in numerator and denominator. Those with $j<\ell<N$ gain $\ell-j$. Their sum is $2(1+\cdots+(a-1))=a(a-1)$. Use $i-\vp(i)\ge N-\floor{\log_p N}$ and sum the convergent tail. The input precision follows from the one division by $p$ in $Y_k$ and the exact valuation of the denominator after including the numerator factor $j$.
\end{proof}

\begin{corollary}\label{cor:all}
The single sequence $(H_\theta(p^i))_{i\ge0}$ determines every compatible series $\G_b$. A finite jet is obtained by taking $N>K$ in $\mathcal A$ sufficiently large for $H_{k_i,N,0}\ge B$ simultaneously for $0\le i<m$ and using the maximum of the indicated input precisions.
\end{corollary}
\begin{proof}
The lower bounds tend to infinity with $N$ for each of these finitely many indices. Equations \eqref{eq:sparse} and \eqref{eq:family} give all required values, and the finite jets separate integral series.
\end{proof}

\subsection{A mixed test in conductor three}
Here is a way of using the two data sources together. Take $b=4$, $p\ge5$, and let $C$ be the right side of \eqref{eq:short} at $m=1$, $k=1+\mathbf1_{p=5}$, computed modulo $p^2$. Set $j=p+3$ and take $D=p+5$ in the interpolation of $H_\psi$. Then $D+1-\floor{\log_p(D+1)}=p+5$ for all these primes. From the interpolant $F$ formed at working precision $p+5+\vp((p+5)!)$ put
\[
 W=\frac{p+3}{p^{p+3}}[X^{p+3}]F \pmod{p^2}.
\]
By the two reconstruction arguments,
\begin{equation}\label{eq:mixed}
 c_0\equiv6\chi C\pmod{p^2},\qquad
 c_1\equiv\frac{6\chi C-W}{p}\pmod p
 \qquad\big(\G_4(T)=\textstyle\sum c_iT^i\big).
\end{equation}
Indeed $W\equiv M_{p+3}\bmod p^2$ and $t_1\equiv-p\bmod p^2$. Thus the test for a simple zero is $C=0\bmod p$ and $W\ne6\chi C\bmod p^2$. This is an interpretation of the standard two-weight test using two different arithmetic observations. At very large $p$ the direct moment formula of Lemma~\ref{lem:measure} can be much less expensive than either of these sample constructions.

\section{Weights at large primes and certified zeros}\label{sec:checks}

At large primes the number of required observations matters as much as their precision. We first determine how many values suffice on the entire disc.

\subsection{When one wants values on the disc}
Determining all values modulo $p^h$ can be easier than determining a coefficient jet to the same precision. The distinction permits a short computation with the two exceptional primes in \cite{II}.

\begin{proposition}\label{prop:minimal}
The least number of exact observations on $p\Zp$ guaranteeing the values of an arbitrary $G\in\OO[[T]]$ everywhere on $p\Zp$ modulo $p^h$ is
\[
 m_*=\min\{m\ge1:m+\vp(m!)\ge h\}.
\]
The first $m_*$ nodes $t_i$ suffice even when the inputs are known only modulo $p^h$.
\end{proposition}
\begin{proof}
In the Newton expansion of Theorem~\ref{thm:weight}, the error in each divided difference at precision $h$ has valuation at least $h-d_j$. At any allowed point the factor $P_j$ restores at least $d_j$. The last term $P_{m_*}G_{m_*}$ vanishes modulo $p^h$ throughout the disc.

For the lower bound, run any proposed deterministic procedure on the zero series, including adaptive choices of $m<m_*$ points $y_i$. The monic polynomial $R(T)=\prod_{i=1}^m(T-y_i)$ returns exactly the same observations. If it vanished modulo $p^h$ at $t_0,\ldots,t_m$, its leading coefficient would be divisible by $p^{h-d_m}$ by Lagrange interpolation. This contradicts monicity. The argument includes $m=0$.
\end{proof}

For an explicit computation let $A_i=G(t_i)$ and $\Delta^j A_0=\sum_{i=0}^j(-1)^{j-i}\binom ji A_i$. With $h$ observations, even when $m_*<h$, we have
\begin{equation}\label{eq:mahler}
 G((1+p)^z-1)\equiv
 \sum_{j=0}^{h-1}\binom{-z}{j}\Delta^j A_0\pmod {p^h},\qquad z\in\Zp .
\end{equation}
Indeed for the $n$th monomial at $t_i$, expansion as a sum of exponentials in $i$ shows its $j$th difference at zero is a sum of integer multiples of $((1+p)^{-l}-1)^j$ for $0\le l\le n$. Thus $\Delta^j A_0$ is divisible by $p^j$ for polynomials, and by passage to the limit for $G$. Binomial inversion at nonnegative integers $-z$ and continuity prove \eqref{eq:mahler}. For $p\ge h$ this uses the minimum number of observations.

\subsection{Grouping the endpoint sums for arbitrary conductor}
Here is a direct alternative to Section~\ref{sec:return} for computing $A_i=M_{k_i}$. It also supplies independent values for verification. Write $q=p^h$, let $1\le u<p$, and let $n_{a,u}$ count the integers $t\ge0$ with $u+pt<aq/f$, for $1\le a\le f$. Define $S_r(n)=\sum_{t=0}^{n-1}t^r$ with $S_0(n)=n$. Then
\begin{equation}\label{eq:group}
\begin{split}
 \sum_{1\le x<aq/f}^{*} x^{-k}
 &\equiv \sum_{u=1}^{p-1}\sum_{r=0}^{h-1}
 (-p)^r\binom{k+r-1}r u^{-k-r} S_r(n_{a,u})
 \pmod {p^h}.
\end{split}
\end{equation}
This follows by expanding $(1+pt/u)^{-k}$ through degree $h-1$ with integral coefficients. For $a=f$ it is the complete sum needed for centering. For each $a$ the lengths have at most two values, since the eligible integers form an initial interval. The recurrence
\[
 (r+1)S_r(n)=n^{r+1}-\sum_{l=0}^{r-1}\binom{r+1}l S_l(n)
\]
follows by telescoping $(t+1)^{r+1}-t^{r+1}$. It uses exact integer division even for $p\mid r+1$. One may precompute all lengths and moments. For $m$ successive weights one multiplication by $u^{1-p}$ moves $u^{-k_i}$ to $u^{-k_{i+1}}$. Once modular powers, inverses and scalar coefficients are available, the double sums cost $O(fpmh)$ modular additions and multiplications, without iterating to $p^h$. This count excludes the bit cost of forming the coefficients.

For $f=3$, $\theta=\psi$ and even $k$, reflection at level $h$ gives
\begin{equation}\label{eq:check}
 M_k\equiv2\chi^h
 \left(\sum_{1\le x<q/3}^{*} x^{-k}-\tfrac13\sum_{1\le x<q}^{*}x^{-k}\right)\pmod {p^h}.
\end{equation}
In particular $\G_4=2\chi\mathcal F_4$ in the notation of \cite[Section 13]{II}. If $p-1\nmid k$, multiplication by a unit with $k$th power different from one modulo $p$ kills the complete sum. For $p=5,k=4$ the full sum has valuation at least $h-1$. To see this, lift each unit class at level $h-1$ through its $p$ representatives. The constant terms give $p$ times the previous sum and the linear terms sum to zero modulo $p^h$. Higher terms vanish at that precision for $h\ge2$. This proves the claim by induction. Hence $1/3$ may be replaced by $27$ in \eqref{eq:check} for $k=4$, since $27-1/3=80/3$. Omitting the correction is unsafe. At $p=5,h=3$ the raw and centered values of the character moment are $54$ and $104$ modulo $125$.

\subsection{Two quartic exceptional primes revisited}
The following computation takes the two primes from \cite[Theorem 13.3]{II} as inputs. It checks them separately, without repeating the search over primes. Set $b=4$, $h=10$. At both primes $\chi=1$. For $u\le(p-1)/3$ the length in the partial sum is $(p^9-1)/3+1$, and otherwise it is $(p^9-1)/3$. Formula \eqref{eq:group} gives all ten values in \eqref{eq:mahler}. Write $g(z)=\G_4((1+p)^z-1)$ and $d=g'(0)/p\bmod p$. Then $d\equiv(A_0-A_1)/p\bmod p$. As $A_0\equiv0\bmod p$ and $d$ is a unit, Corollary~\ref{cor:zero} applies. Starting with $z_0=0$, lift by
\[
 a_i\equiv-\frac{g(z_i)}{p^{i+1}}d^{-1}\pmod p,\qquad
 z_{i+1}=z_i+a_ip^i,\quad 0\le a_i<p.
\]
Indeed $g(z+p^i a)-g(z)\equiv p^{i+1}ad\bmod p^{i+2}$, by expanding $(1+p)^{p^ia}$ and using the linear term of $\G_4$ modulo $p$. This proves the recursion including $i=0$. The table gives the zero $z_p=\sum_{i=0}^8a_ip^i\bmod p^9$. Its weight is $s_p=4-(p-1)z_p$.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
 & $p=185641$ & $p=1646149$\\\midrule
$d$ for $\G_4$ &62578&1499830\\
$a_0$ &164528&519549\\
$a_1$ &55322&208911\\
$a_2$ &97182&1437596\\
$a_3$ &14263&683261\\
$a_4$ &12169&1380006\\\midrule
$a_5$ &719&1125131\\
$a_6$ &102591&113072\\
$a_7$ &153963&394849\\
$a_8$ &73325&961837\\\bottomrule
\end{tabular}
\end{center}
The first five digits agree with the computation in \cite{II}. The derivatives there are $31289$ and $749915$ because of the factor $2\chi$. The last four digits extend that calculation. The valuation law is $\vp(g(z))=1+\vp(z-z_p)$ by the unit divided difference and the exponential valuation formula.

An additional check avoids weight interpolation. For each displayed integer lift $z_9$ put $e=(p-1)z_9-4>0$. The same value $g(z_9)$ is congruent modulo $p^{10}$ to
\[
 2\cdot3^{-e}\sum_{\substack{1\le x<p^{10}\\3\mid x}}^{*}x^e .
\]
This follows by $x=3j$ in the partial sum. The full sum vanishes since $p-1\nmid e$. For each $1\le u<p$, start at $b_u=u+p((-u)\bmod3)$ and take steps of $3p$. The count is $(p^9-1)/3+\mathbf1_{3\mid u}$. Expand $(b_u+3pt)^e$ through degree nine. Both unscaled sums vanish modulo $p^{10}$, giving a second check on the lifts.

\subsection{Two zeros in the same conductor on another branch}
At $p=13$ take $\theta=\psi$ and $b=12$. The branch character is $\psi\wt$, since $1-12\equiv1\bmod12$. The occurrence of a trivial zero with $\lambda>1$ for this character at $13$ is already recorded in \cite[p.~17]{Knospe}. We use it to test the inverse procedure away from weight four.

From the values of $H_\psi$ on $0,\ldots,65$ at precision $70$, interpolation as in Proposition~\ref{thm:consecutive} gives, modulo $13^5$,
\[
 (M_{12},M_{24},M_{36},M_{48},M_{60})
   \equiv(215137,676,292539,113061,283920).
\]
Here $D=65$, $K=60$ and $\vp(65!)=5$. We need the values at precision five only, so we use the interpolation step with $B=5$. Direct evaluation of \eqref{eq:check} agrees. Modulo $13^3$ the first three are $(2028,676,338)$. With $G=\G_{12}$ we get $c_0\equiv0\bmod13^2$ and $c_1\equiv0\bmod13$ from the first two observations. Consequently $G((1+13)^z-1)/13^2$ is a restricted integral series in $z$ whose reduction is quadratic at most. Indeed $((1+13)^z-1)/13$ reduces to $z$ as a restricted series. At $0,-1,-2$ its values are $12,4,2$ modulo $13$. Therefore
\[
 \frac{G((1+13)^z-1)}{13^2}\equiv12+11z+3z^2
          \equiv3(z-1)(z-4)\pmod{13}.
\]
This yields $\lambda=2$ and two simple zeros on the rational weight disc. Hensel lifting with \eqref{eq:mahler} gives
\[
 (z,s)\equiv(1,0),\ (446,1251)\pmod{13^3},\qquad s=12-12z.
\]
The first zero is exactly $s=0$ by the factor $1-\psi(13)$ in the interpolation at $k=1$. This example says nothing about a multiple zero or a second zero of the quartic branch.

\subsection{Reproducibility and limits}
The accompanying programs use exact integers, rational numbers and modular arithmetic. The application of the prior transfer identities remains a mathematical dependency. Finite tests are useful for detecting normalization mistakes.
\begin{center}\small
\begin{tabular}{@{}lp{.64\linewidth}@{}}\toprule
Program & Check\\\midrule
\texttt{check\_height.py}& Eleven comparisons of \eqref{eq:tri} against harmonic sums. Its independent second cutoff is named $L$ in the program.\\
\texttt{check\_blocks.py}& Ninety-eight comparisons at weights $2$ through $8$, including characters of orders $2,3,4,6$ and the prime $3$.\\
\texttt{check\_inverse.py}& Six finite jets, three partial filters and forty-two witnesses for Theorem~\ref{thm:sharp}.\\
\texttt{check\_applications.py}& Five further recurrence rows in 114 tests, sparse arguments, the mixed criterion, the two-zero example and polynomial evaluations.\\
\texttt{check\_exceptional.py}& Twenty-seven small direct checks, then ten moments and nine zero digits at each large prime.\\
\texttt{verify\_roots.py}& Positive-power cross-check of the two large-prime zeros.\\\bottomrule
\end{tabular}
\end{center}
For example, with $f=3,p=5,b=4,r=6,h=2$ one has $m=7$, $B=8$, $D=37$. At precision $44$ on the logarithms the recovered jet modulo $25$ is $(4,21,10,18,18,22)$. The independent moment calculation uses level $h+1+\floor{\log_p(\max(1,r-1))}$. To justify it, if $j$ varies modulo $p^l$ then $u(j)$ is fixed modulo $p^{l-1}$. For $x-y\in p^{l-1}\Zp$ use Vandermonde's identity and $\binom{x-y}{d}=(x-y)\binom{x-y-1}{d-1}/d$. The loss for $\binom{x}{i}$ is at most $\floor{\log_p i}$ for $i\ge1$. The stated level and Lemma~\ref{lem:measure} suffice.

\section{Scope of the inverse problem}
A tower read at successive heights determines a period through a
coefficient identity such as \eqref{eq:original}. The block
logarithm supplies a family of identities as the weight varies.
Equation~\eqref{eq:dictionary} identifies their common values.
Agreement at these degrees alone leaves the higher Taylor
coefficients of the two observables unconstrained by that comparison.

This distinction leads to a question about the source of the data.
Can the logarithmic block itself be constructed from the sporadic
transfer? \cite{V} recovers a rational step and uses its denominator.
\cite{VII} recovers the transfer from an entire tail in one class of
a single entry. Both procedures change the observations before
interpolating. The three-height test here requires neither operation.

The sharp lower bounds allow arbitrary analytic matrices or integral series, respectively. Imposing the exact recurrence or restricting the possible characters can change those bounds. In the prime variable we do not establish infinitude, a density, or a bound on the multiplicities of exceptional primes. The computations above extend the precision at fixed primes. No assertion of priority rests on the classical interpolation, on the known special primes, or on the mere presence of two weight zeros.

\clearpage
\appendix
\section{The two deformations of a quadratic row}\label{cart:opening}
The following appendices supply the arithmetic input to
Corollary~\ref{cor:quadratic}. The variables in these appendices are
local. In particular $b,c$ denote $b_0,c_0$ in the recurrence,
$T$ is a scalar indeterminate, and $\alpha$ denotes $\alpha_A$.
The constant term at a vertex gives a polynomial deformation.
Its constant and linear terms suffice to recover the holomorphic
and logarithmic columns. Keeping the whole polynomial during the
projection makes it possible to control the error before specializing.
\[
\begin{gathered}
\text{Euler certificate and logarithmic expansion}
   \longrightarrow \text{grid estimate and face reduction}\\
\downarrow\\[-2pt]
\text{Cartier projection (Theorem~\ref{cart:main})}
   \longrightarrow \text{residues (Theorem~\ref{cart:arith})}\\
\downarrow\\[-2pt]
\text{character transform (Proposition~\ref{cart:ar:transform})}
   \longrightarrow \text{Corollary~\ref{cor:quadratic}.}
\end{gathered}
\]
\subsection{Two ways to deform a coefficient}
Consider a solution $U_{-1}(z)=0$, $U_0(z)=1$ of
\begin{equation}\label{cart:rec}
(n+z)^2U_n(z)=
 \big[a(n-1+z)(n+z)+b\big]U_{n-1}(z)
 -c(n-1+z)^2U_{n-2}(z),\qquad n\ge1.
\end{equation}
The equation determines a rational function of $z$ regular at zero, by induction on $n$. Let $A(n)=U_n(0)$ and $D(n)=U_n'(0)$. If $A(z)$ is used informally for the holomorphic solution, the index in $A(n)$ always denotes a coefficient. Explicitly, putting $P_0(x)=ax(x+1)+b$, differentiation at zero gives
\begin{align}
 n^2 A(n)&=P_0(n-1)A(n-1)-c(n-1)^2A(n-2),\label{cart:recA}\\
 n^2 D(n)&=P_0(n-1)D(n-1)-c(n-1)^2D(n-2)\nonumber\\
 &\quad +a(2n-1)A(n-1)-2c(n-1)A(n-2)-2nA(n).\label{cart:recD}
\end{align}
Both negative initial entries are zero and $D(0)=0$. With $\theta_z=z\,d/dz$, the operator
\[
 \theta_z^2-z(a\theta_z(\theta_z+1)+b)+cz^2(\theta_z+1)^2
\]
annihilates $\sum A(n)z^n$ and $\log z\,\sum A(n)z^n+\sum D(n)z^n$. Indeed on $\sum U_n(w)z^{n+w}$ it leaves just $w^2z^w$ by \eqref{cart:rec}. Evaluating and differentiating at $w=0$ gives the two claims, including the sign in the analytic part of the logarithmic solution.

The second deformation uses a polynomial of constant term one. We follow the models of \cite[Sections 7 and 8]{PM}.
\begin{center}
\begin{tabular}{@{}ccrc@{}}
\toprule
Row & $(a,b,c)$ & $\epsilon$ & $\Theta(x,y)$ \\\midrule
B & $(9,3,27)$ & $-1$ & $1+x^3+y^3-3xy$\\
C & $(10,3,9)$ & $1$ & $(1+x+xy)(1+y+xy)$\\
E & $(12,4,32)$ & $-1$ & $(1-xy)^2-(x+y)^2$\\
F & $(17,6,72)$ & $-1$ & $(1+x+y)((1+x+y)^2-4(x+y+xy))$\\
\bottomrule
\end{tabular}
\end{center}
Let $\CCT$ mean the coefficient of $x^0y^0$ and set
\begin{equation}\label{cart:defM}
 \Lambda=\epsilon\Theta/(xy),\qquad W=1/\Lambda,\qquad
 \M_n(z)=\CCT(\Lambda^n\Theta^z)=\epsilon^n[x^ny^n]\Theta^{n+z}.
\end{equation}
Here $\Xi=\log\Theta$ and $\Theta^z=\exp(z\Xi)$ are formal series in $x,y$. Each nonzero monomial of $\Xi$ has positive total degree. Hence
\[
 \M_n(z)=\sum_{j=0}^{2n}\frac{z^j}{j!}\CCT(\Lambda^n\Xi^j)
\]
is a polynomial. The next section will establish $\M_n(0)=A(n)$ and $\M_n'(0)=D(n)$ and will calculate the correction needed in higher degrees.

\subsection{What is being computed}
Throughout these appendices, $p\ge5$ is prime, $m,r\ge1$ are integers, and
\[
 q=p^r,\quad P=p^{r-1},\quad
 \ell=\lfloor\log_p m\rfloor,\quad t=p^\ell T,\quad Z=m+t.
\]
The quadratic character $\chi$ is $\chi_{-3}(p)$ in B, C, F and $\chi_{-4}(p)$ in E. These are the nonprincipal real characters of conductors three and four. They equal $+1$ at the class $1$ and $-1$ at the class $-1$ of the relevant modulus. Put
\begin{align}
 V_s&=\Lambda^{p^s m}\Theta^{p^s t},&
 G_s(K)&=\CCT(V_sK),&
 \U_s(T)&=G_s(W)=\M_{p^sm-1}(p^s t),\label{cart:vsgs}\\
 \R_r(T)&=\M_{qm}(qt)-\M_{Pm}(Pt),&
 \DD_r(T)&=q^{-2}\R_r(T).\label{cart:calD}
\end{align}
We call $\U_s$ the edge polynomial because it uses the index immediately preceding $p^s m$.
\begin{theorem}[Factorization of the normalized defect]\label{cart:main}
For each of the four rows there is a unique $\alpha=\alpha_{A,p}\in\Zp$ independent of $m,r,T$ such that $\DD_r\in\Zp[T]$ and
\begin{equation}\label{cart:mainformula}
 {\quad \DD_r(T)\equiv\alpha Z^2\U_{r-1}(T)\pmod{p^r}.\quad}
\end{equation}
One has $\U_s\equiv\chi\U_{s-1}\bmod p^s$ for $s\ge1$, hence
$\DD_{r+1}\equiv\chi\DD_r\bmod p^r$.
In particular $A(P-1)$ is a unit and
\begin{equation}\label{cart:calib}
 \alpha\equiv\frac{A(q)-A(P)}{q^2 A(P-1)}\pmod{p^r}.
\end{equation}
\end{theorem}

Define $X_r(m)=(A(qm)-A(Pm))/q^2$ and $Y_r(m)=(qD(qm)-PD(Pm))/q^2$. Equating the coefficients of $1$ and $T$ gives
\begin{equation}\label{cart:eq:col}
 {\begin{aligned}
 X_r(m)&\equiv\alpha m^2 A(Pm-1),\\
 p^\ell Y_r(m)&\equiv\alpha p^\ell
 [2m A(Pm-1)+m^2 P D(Pm-1)]
 \end{aligned}}\qquad\bmod p^r .
\end{equation}
We use $\vp(p)=1$ and $\vp(0)=+\infty$. Before normalization the two error terms have valuations at least $3r$ and $3r-\ell$ respectively. At $m=1$ and $r>\vp(\alpha)$ the two original differences have
the same exact valuation $2r+\vp(\alpha)$. Indeed, $A(P-1)$ is a
unit and $PD(P-1)\in p\Zp$. For the latter assertion, if $P=1$
use $D(0)=0$. Otherwise the constant-term formula for $D$ in
Corollary~\ref{cart:id:columns} and the factorization in the proof of
Lemma~\ref{cart:box} imply $v_p(D(P-1))\ge-(r-2)$. In the logarithm of
each factor only powers of index at most $P-1$ can enter the
extraction box, so the denominator of each contributing term
loses at most $r-2$ digits. Thus $2A(P-1)+PD(P-1)$ is also a unit.
The inequalities on the two error terms now give the assertion.

\subsection{Relationship with earlier congruences}
The starting point is the vertical law and the leading polynomial defect of \cite{PM}. In the notation here its reduction modulo $p$ has the form
\[
 \DD_r(T)\equiv u_p\chi^{r-1} Z^2\M_{m-1}(t),\qquad
 u_p=\frac{A(p)-A(1)}{p^2}\pmod p.
\]
Theorem~\ref{cart:main} identifies a different edge index $Pm-1$ at increasing precision. Reducing the edge repeatedly modulo $p$ and using \eqref{cart:calib} at $r=1$ recovers the displayed law. When $u_p=0$, that law alone cannot distinguish valuation $2r+1$ from a larger one.

For E, Ji and Sun \cite[Equations (1.13) and (1.14)]{JS} already obtained the first scalar correction and an all-height scalar congruence at the edge. For C and E the scalar stabilization in \cite[Theorem D]{BG7} is an important antecedent, with parity restrictions when the sign occurs. Theorems~\ref{cart:main} and~\ref{cart:arith} address the full coefficientwise formula and the common arithmetic factor. The use of Cartier, higher Hasse--Witt matrices and unit-root limits has a broader background in \cite{Vlas,BV}. We make no priority claim for the general principle of unit-root projection.

\section{The recurrence and the vertex deformation}\label{cart:id:section}

The identification of the two leading coefficients is known for all four models \cite[Sections 7 and 8]{PM}. We give a common proof by two Laurent polynomial vector fields. Keeping the variable of the deformation throughout the proof gives an exact formula for the discrepancy in every higher degree.

\subsection{A criterion using two vector fields}

Write $\theta_x=x\partial_x$, $\theta_y=y\partial_y$, $\boldsymbol\theta=(\theta_x,\theta_y)$ and $\operatorname{div}Q=\theta_x Q_x+\theta_y Q_y$. For any vector field $Q$ put $Q_\Sigma=Q_x+Q_y$. The subscript on a component indicates a coordinate, not a derivative. All the rational functions below have expansions in the ring $\Q[[x,y]][x^{-1},y^{-1}]$ at our chosen vertex. Indeed, the only additional denominator that will occur is $\Lambda$, whose reciprocal is $\epsilon xy/\Theta$. Coefficients of the auxiliary variable $z$ are taken formally at $z=0$.

\begin{lemma}[Euler certificate]\label{cart:id:lemma}
Suppose that $\Lambda=\epsilon\Theta/(xy)$ and that two Laurent polynomial vector fields $Q,R$ satisfy
\begin{align}
 \operatorname{div}Q &= \Lambda-b, \label{cart:id:div}\\
 \operatorname{div}R+Q\cdot\boldsymbol\theta\Lambda
   &=3\Lambda^2-2a\Lambda+c, \label{cart:id:mid}\\
 R\cdot\boldsymbol\theta\Lambda
   &=\Lambda(\Lambda^2-a\Lambda+c).\label{cart:id:top}
\end{align}
Suppose also that for every $h\ge0$,
\begin{equation}\label{cart:id:av}
 \CCT(\Lambda^h Q_\Sigma)=\CCT(\Lambda^h R_\Sigma)=0.
\end{equation}
Then $\M_n(z)\equiv U_n(z)\pmod{z^2}$ for all $n\ge0$. More precisely, put
\[
 \mathcal B_n(z)=\CCT\left(\Lambda^{n-1}\Theta^z
          \left(Q_\Sigma+(n-1+z)\frac{R_\Sigma}{\Lambda}\right)\right)
 \quad(n\ge1).
\]
Then $\mathcal B_n(0)=0$ and
\begin{align}
 &(n+z)^2\M_n(z)-\big(a(n-1+z)(n+z)+b\big)\M_{n-1}(z)
 \nonumber\\
 &\hspace{28mm}+c(n-1+z)^2\M_{n-2}(z)=-z\mathcal B_n(z).
 \label{cart:id:inhom}
\end{align}
Here $\M_{-1}$ is set to zero.
\end{lemma}

\begin{proof}
Take an indeterminate $v$ and form $V(v)=Q+vR/\Lambda$. The product rule gives
\begin{align*}
 \Lambda\operatorname{div}V(v)+vV(v)\cdot\boldsymbol\theta\Lambda
 &=\Lambda\operatorname{div}Q
   +v(\operatorname{div}R+Q\cdot\boldsymbol\theta\Lambda)
   +(v^2-v)\frac{R\cdot\boldsymbol\theta\Lambda}{\Lambda}\\
 &=(v+1)^2\Lambda^2-\big(a v(v+1)+b\big)\Lambda+c v^2 .
\end{align*}
The three scalar coefficients in the last step are
$1+3v+v^2-v$, $-b-2av-a(v^2-v)$ and $cv+c(v^2-v)$.
Now let $v=n-1+z$ and $S=\Lambda^{n-1}\Theta^z$. Since
$\theta_i\Theta/\Theta=1+\theta_i\Lambda/\Lambda$ in each coordinate,
\[
 \theta_i S=S\left(v\,\theta_i\Lambda/\Lambda+z\right).
\]
Consequently
\[
 \operatorname{div}(S V(v))=
 S\left((v+1)^2\Lambda-\big(a v(v+1)+b\big)+cv^2/\Lambda\right)
       +z S V_\Sigma(v).
\]
An Euler derivative multiplies each coefficient by its exponent in the relevant coordinate, so its constant term vanishes. This proves \eqref{cart:id:inhom}. At $n=1$ the expression $\Lambda^{-1}\Theta^z=\epsilon xy\Theta^{z-1}$ has zero constant term, justifying the convention at index $-1$ even before truncation in $z$.

For $n\ge2$ equation \eqref{cart:id:av} at $h=n-1,n-2$ shows that $\mathcal B_n(0)=0$. For $n=1$ the factor of $R_\Sigma$ vanishes at $z=0$ and \eqref{cart:id:av} at $h=0$ suffices. The right side of \eqref{cart:id:inhom} thus belongs to $z^2\Q[[z]]$. The initial values $\M_{-1}=0$, $\M_0=1$ agree with the recurrence. Each $(n+z)^2$ is invertible in $\Q[[z]]$ for $n\ge1$, so induction proves the assertion.
\end{proof}

\subsection{The square model E}
Set $u=x-x^{-1}$, $v=y-y^{-1}$, $h=x+x^{-1}$, $k=y+y^{-1}$. Here the letter $v$ is local to this calculation. We have $\Lambda=4-uv$, $h^2=u^2+4$, $k^2=v^2+4$. Choose
\[
 Q=-\tfrac12(hv,ku),\qquad
 R=\tfrac12\big(uh(v^2-4),vk(u^2-4)\big).
\]
Simultaneous inversion of $x,y$ fixes $\Lambda$ and negates both fields. It preserves the constant term of Laurent polynomials, proving \eqref{cart:id:av}.
Since $\theta_x u=h$, $\theta_x h=u$, $\theta_y v=k$ and $\theta_y k=v$,
\[
 \boldsymbol\theta\Lambda=(-hv,-ku),\qquad
 \operatorname{div}Q=-uv=\Lambda-4 .
\]
For the second identity the two contributions are
\begin{align*}
 \operatorname{div}R
 &=(u^2+2)(v^2-4)+(v^2+2)(u^2-4)
  =2u^2v^2-2(u^2+v^2)-16,\\
 Q\cdot\boldsymbol\theta\Lambda
 &=\tfrac12\big((u^2+4)v^2+(v^2+4)u^2\big)
  =u^2v^2+2(u^2+v^2).
\end{align*}
Their sum is $3u^2v^2-16=3\Lambda^2-24\Lambda+32$. Finally
\begin{align*}
 R\cdot\boldsymbol\theta\Lambda
 &=-\tfrac12 uv\big((u^2+4)(v^2-4)+(v^2+4)(u^2-4)\big)\\
 &=uv(16-u^2v^2)
 =\Lambda(\Lambda-4)(\Lambda-8).
\end{align*}
This verifies all three identities at $(a,b,c)=(12,4,32)$.

\subsection{Three homogeneous models B, C and F}
We give the complete coefficients of the remaining certificates. This also proves the symmetry needed for \eqref{cart:id:av} in the chart used for C.

Work first with Laurent monomials $X^e=X_1^{e_1}X_2^{e_2}X_3^{e_3}$ of degree zero, so $e_1+e_2+e_3=0$. Let $m_e$ be the sum over the distinct permutations of $e$. Put $\tau=1$ in B and F and $\tau=-1$ in C. The map
\[
 \pi(X_1,X_2,X_3)=(x,y^\tau,1)
\]
will denote evaluation at those values. On exponent triples it induces $e\mapsto(e_1,\tau e_2)$, an isomorphism from the degree-zero lattice onto $\Z^2$. In particular constant terms are preserved. In order B, C, F the lifts $\widetilde\Lambda$ are
\begin{equation}\label{cart:id:hom}
 3-m_{(2,-1,-1)},\qquad
 3+m_{(1,0,-1)},\qquad
 6-m_{(2,-1,-1)}+m_{(1,0,-1)}.
\end{equation}
Indeed the first orbit gives the three terms $x^2/y$, $y^2/x$, $1/(xy)$ in the positive chart. The second gives $x,x^{-1},y,y^{-1},x/y,y/x$ in that chart, with the last two replaced by $xy,1/(xy)$ when $\tau=-1$. The inversion for C is performed on Laurent polynomials only. The power series $\Theta^z$ is always formed after returning to the prescribed vertex.

For a homogeneous vector $\widetilde V$ with three entries let
\[
 V=\big(\pi(\widetilde V_1-\widetilde V_3),
         \tau\pi(\widetilde V_2-\widetilde V_3)\big).
\]
Writing $\widetilde\theta_i=X_i\partial_{X_i}$, the degree-zero relation gives $\widetilde\theta_3=-\widetilde\theta_1-\widetilde\theta_2$. Moreover $\theta_x\pi=\pi\widetilde\theta_1$ and $\theta_y\pi=\tau\pi\widetilde\theta_2$. It follows by substitution that
\[
 \operatorname{div}V=\pi\!\left(\sum_i\widetilde\theta_i\widetilde V_i\right),
 \qquad
 V\cdot\boldsymbol\theta\Lambda=
 \pi\!\left(\sum_i\widetilde V_i\widetilde\theta_i\widetilde\Lambda\right).
\]

Each triple in the next table gives the vector coefficient of the indicated monomial in $6\widetilde Q$ or $6\widetilde R$. Permute the exponent and coefficient triples together, keeping each distinct exponent once. Repeated components in an exponent have equal entries in the coefficient. A dash means the zero triple. All other coefficients are zero.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Field & Exponent & B & C & F\\\midrule
$6\widetilde Q$ & $(1,0,-1)$ & -- & $(3,0,-3)$ & $(3,0,-3)$\\
 & $(2,-1,-1)$ & $(-2,1,1)$ & -- & $(-2,1,1)$\\\midrule
$6\widetilde R$ & $(1,0,-1)$ & -- & $(15,0,-15)$ & $(8,-10,2)$\\
 & $(1,1,-2)$ & $(7,7,-14)$ & $(5,5,-10)$ & $(12,12,-24)$\\
 & $(2,-1,-1)$ & -- & $(10,-5,-5)$ & $(6,-3,-3)$\\
 & $(2,0,-2)$ & -- & $(3,0,-3)$ & $(-3,-6,9)$\\
 & $(3,-1,-2)$ & -- & -- & $(-5,1,4)$\\
 & $(4,-2,-2)$ & $(2,-1,-1)$ & -- & $(2,-1,-1)$\\
\bottomrule
\end{tabular}
\end{center}
Permutation invariance of \eqref{cart:id:hom} and equivariance of $\widetilde Q,\widetilde R$ imply that the three numbers $\CCT(\widetilde\Lambda^h\widetilde V_i)$ coincide for each of these two fields. The coefficients in $V_\Sigma$ are $1,\tau,-1-\tau$, which sum to zero. This proves \eqref{cart:id:av} for all three rows.

Here are details of the finite polynomial check. Write $l_e,q_e,r_e$ for the coefficients of $\widetilde\Lambda,6\widetilde Q,6\widetilde R$. The dot products $e\cdot q_e$ on the two nonzero orbits are $6$ and $-6$, proving \eqref{cart:id:div}. For the next two identities define $s_e=\sum_f l_f l_{e-f}$ and $t_e=\sum_f l_f s_{e-f}$. The left and right sides in \eqref{cart:id:mid} and \eqref{cart:id:top} have respective coefficients
\begin{align*}
 M_e&=\tfrac16\left(e\cdot r_e+\sum_f l_f(f\cdot q_{e-f})\right),
 &M'_e&=3s_e-2a l_e+c\,\mathbf1_{e=0},\\
 N_e&=\tfrac16\sum_f l_f(f\cdot r_{e-f}),
 &N'_e&=t_e-a s_e+c l_e .
\end{align*}
In all four sums $f$ ranges only over the at most ten terms of \eqref{cart:id:hom}. For instance at $e=0$ in F, $s_0=36+6=42$, and $M'_0=126-204+72=-6$. Only the six permutations of $(1,0,-1)$ contribute to $M_0$. For each, $f\cdot q_{-f}=-6$, giving $M_0=-6$. For $N_0$ the same six terms give $-6$ each, and the three permutations of $(2,-1,-1)$ give $72$ each after multiplication by $l_f=-1$, hence $N_0=(-36+216)/6=30$.

The table gives $(M_e,N_e)=(M'_e,N'_e)$ using the displayed sums. Every exponent has all coordinates at least $-3$, has sum zero, and can be sorted in decreasing order. This lists all possibilities, including the zero pair on the orbit of $(4,-1,-3)$.
\begin{center}\small
\begin{tabular}{@{}cccc@{}}
\toprule
$e$ & B & C & F\\\midrule
$(0,0,0)$ & $(0,21)$ & $(-6,-30)$ & $(-6,30)$\\
$(1,0,-1)$ & $(0,0)$ & $(4,-11)$ & $(2,-12)$\\
$(2,-1,-1)$ & $(0,0)$ & $(6,4)$ & $(4,14)$\\
$(1,1,-2)$ & $(6,0)$ & $(6,4)$ & $(12,-2)$\\
$(2,0,-2)$ & $(0,0)$ & $(3,5)$ & $(-3,5)$\\
$(3,-1,-2)$ & $(0,0)$ & $(0,3)$ & $(-6,-2)$\\
$(4,-2,-2)$ & $(3,0)$ & $(0,0)$ & $(3,-5)$\\
$(2,1,-3)$ & $(0,0)$ & $(0,3)$ & $(0,6)$\\
$(3,0,-3)$ & $(0,-3)$ & $(0,1)$ & $(0,-8)$\\
$(4,-1,-3)$ & $(0,0)$ & $(0,0)$ & $(0,0)$\\
$(5,-2,-3)$ & $(0,0)$ & $(0,0)$ & $(0,3)$\\
$(6,-3,-3)$ & $(0,-1)$ & $(0,0)$ & $(0,-1)$\\
\bottomrule
\end{tabular}
\end{center}
This finishes the polynomial check. The supplementary program \texttt{id\_euler.py} also checks the equalities with integer arithmetic on every exponent before sorting.

\begin{corollary}\label{cart:id:columns}
For each of B, C, E and F and every $n\ge0$,
\[
 \M_n(0)=A(n),\qquad
 \M_n'(0)=D(n)=\CCT(\Lambda^n\log\Theta).
\]
\end{corollary}
\begin{proof}
The fields just constructed verify Lemma~\ref{cart:id:lemma}. Equating the terms of degrees zero and one proves both identities, since the expansion of $\Theta^z$ starts with $1+z\log\Theta$.
\end{proof}

\subsection{The exact correction in all higher degrees}
For $j\ge1$ put
\[
 T_j(z)=
 \begin{pmatrix}
 \dfrac{a(j-1+z)(j+z)+b}{(j+z)^2}
 &-\dfrac{c(j-1+z)^2}{(j+z)^2}\\[4pt]
 1 & 0
 \end{pmatrix},
 \qquad \mathbf e=\binom10 .
\]
Here $T_j(z)$ acts on two successive values of the scalar recurrence. Define $J_0(z)=0$ and
\begin{equation}\label{cart:id:green}
 J_n(z)=\sum_{j=1}^n
 \frac{\mathcal B_j(z)/z}{(j+z)^2}\,
 \mathbf e^{\mathsf t} T_n(z)\cdots T_{j+1}(z)\mathbf e ,
\end{equation}
using the identity matrix when $j=n$. The quotients $\mathcal B_j(z)/z$ are regular at zero by Lemma~\ref{cart:id:lemma}. The sum uses only the given vector fields, powers at the vertex, and the transfer matrices.

\begin{proposition}[Higher coefficients]\label{cart:id:higher}
For all $n\ge0$ one has the exact identity
\begin{equation}\label{cart:id:all}
 U_n(z)=\M_n(z)+z^2 J_n(z).
\end{equation}
In particular, with the tower parameters $q=p^r$, $P=q/p$,
\begin{align}
 \frac{U_{qm}(qt)-U_{Pm}(Pt)}{q^2}
 &=\frac{\M_{qm}(qt)-\M_{Pm}(Pt)}{q^2}
     +t^2\left(J_{qm}(qt)-p^{-2}J_{Pm}(Pt)\right).
 \label{cart:id:jet}
\end{align}
This equality holds formally in $t$ over $\Q$. Any coefficientwise congruence for the first term on the right applies to the left side after the displayed correction is subtracted.
\end{proposition}
\begin{proof}
Let $d_n=U_n(z)-\M_n(z)$. Subtracting \eqref{cart:id:inhom} from the recurrence gives
\[
 \binom{d_n}{d_{n-1}}=
 T_n(z)\binom{d_{n-1}}{d_{n-2}}
 +\frac{z\mathcal B_n(z)}{(n+z)^2}\mathbf e .
\]
The initial vector is zero. Iterating this equality, projecting onto the first coordinate and removing $z^2$ yields \eqref{cart:id:green}. The equality \eqref{cart:id:jet} follows by evaluating \eqref{cart:id:all} twice, using $(P/q)^2=p^{-2}$.
\end{proof}

The first discrepancies have a short direct check. The following entries are coefficients of $z^2$, hence one half of the respective second derivatives at the origin.
\begin{center}
\begin{tabular}{@{}ccrrr@{}}
\toprule
Row & First $n$ & $[z^2]\M_n$ & $[z^2]U_n$ & $[z^2](\M_n-U_n)$\\\midrule
B & 3 & 26 & 28 & $-2$\\
C & 1 & 1 & $-1$ & 2\\
E & 2 & 9 & 7 & 2\\
F & 1 & $-1$ & 1 & $-2$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, $U_1(z)=az/(1+z)+b/(1+z)^2$, so $[z^2]U_1=3b-a$. At the vertex the terms contributing to $xy$ come from $xy$ itself or from the two linear terms. This gives
\[
 \M_1(z)=\epsilon(1+z)\left([xy]\Theta+z[x]\Theta\,[y]\Theta\right),
\]
where the product means the product of two scalar coefficients. In the four rows the quadratic coefficient is $a-3b$. This proves the entries for C and F and gives zero discrepancy at $n=1$ for B and E. Expanding the next terms gives
\begin{align*}
 \M_{2,\mathrm E}(z)&=2+z+18\binom{2+z}{2},
 &U_{2,\mathrm E}(z)&=20+28z+7z^2+O(z^3),\\
 \M_{2,\mathrm B}(z)&=9\binom{2+z}{2},
 &U_{2,\mathrm B}(z)&=9+\tfrac{27}{2}z+\tfrac92 z^2+O(z^3),\\
 \M_{3,\mathrm B}(z)&=27\binom{3+z}{3}-2\binom{3+z}{2},
 &U_{3,\mathrm B}(z)&=21+\tfrac{89}{2}z+28z^2+O(z^3).
\end{align*}
The factor $18$ in E is $(-4)^2+2(-1)^2$ from the two ways of reaching the bidegree $(2,2)$ with two terms of $\Theta-1$. In B the bidegree $(3,3)$ comes either from three copies of $-3xy$ or from the ordered pairs of $x^3,y^3$. On the recurrence side, if $V_n=[z^2]U_n$, multiplication by $(n+z)^2$ gives
\begin{align*}
 n^2 V_n={}&\big(a(n-1)n+b\big)V_{n-1}-c(n-1)^2 V_{n-2}\\
 &+a(2n-1)D(n-1)-2c(n-1)D(n-2)-2n D(n)\\
 &+aA(n-1)-cA(n-2)-A(n).
\end{align*}
Substituting the degree-zero and degree-one coefficients already identified yields the stated entries. Thus higher vertex moments and the higher derivatives of the scalar recurrence are distinct for each model.

\section{An expansion valid before projecting}\label{cart:sec:transfer}
We separate the formal calculation from the geometric assertions about the kernels. In this section $\sigma$ is the substitution $(x,y)\mapsto(x^p,y^p)$ over $\Zp$. Let
\[
 \CC\!\left(\sum_{i,j}c_{ij}x^iy^j\right)=
 \sum_{i,j} c_{pi,pj}x^iy^j,\quad
 L=\Xi-p^{-1}\Xi^\sigma
 =\frac1p\log\frac{\Theta^p}{\Theta^\sigma}.
\]
For series with exponents bounded below in both coordinates, convolution at a given exponent is finite. Comparing the coefficient at $(pi,pj)$ proves
\[
 \CC(F^\sigma K)=F\CC K,\qquad
 \CCT(F^\sigma K)=\CCT(F\CC K).
\]
Fermat's congruence for coefficients and the binomial theorem show that $\Theta^p/\Theta^\sigma=1+pg$ with $g$ integral and of zero constant term. Thus $\sum_{a\ge1}(-1)^{a-1}p^{a-1}g^a/a$ converges $p$-adically and equals $L$. Its coefficients are integral. If $x_i$ are variables in a longer list, the same argument with $\CC$ selecting multiples of $p$ in every coordinate is unchanged.

\begin{lemma}[The extraction box]\label{cart:box}
Every coefficient of $V_s$ whose two exponents are nonpositive belongs to $\Zp[T]$. If $K\in p^d\Zp[[x,y]]$ and $s\ge1$, then
\begin{equation}\label{cart:boxpass}
 G_s(K)-G_{s-1}(\CC K)\in p^{s+d}\Zp[T].
\end{equation}
These statements hold for polynomial-valued $K$ as well.
\end{lemma}
\begin{proof}
Every series in $1+(x,y)\Zp[[x,y]]$ factors as a formal product of $1+c_{ij}x^iy^j$ with $i+j>0$ and integral $c_{ij}$. To construct it, order the monomials by increasing total degree, breaking ties lexicographically. At the monomial in question, take the coefficient in the quotient of the desired series by the partial product. Dividing by the corresponding factor preserves all earlier coefficients and kills this one. Only finitely many factors contribute to any fixed box.

The negative monomial in $V_s$ is $(xy)^{-p^sm}$, so we need only the coefficients of $\Theta^{p^st}$ in the square of side $p^sm<p^{s+\ell+1}$. For a nonconstant monomial its $k$th power can enter only when $k<p^{s+\ell+1}$. For $k>0$,
\[
 \binom{p^{s+\ell}T}{k}
 =(-1)^{k-1}\frac{p^{s+\ell}T}{k}
 \prod_{j=1}^{k-1}\left(1-\frac{p^{s+\ell}T}{j}\right).
\]
All the quotients of powers of $p$ by integers here are integral at $p$. The product representation proves the assertion for $\Theta^{p^st}$, hence for $V_s$ by multiplying by the integral polynomial and the monomial. No estimate on the total degree of the exponent of $x^iy^j$ is needed.

Since $\epsilon^p=\epsilon$, direct subtraction of the exponents of $\Theta$ and $\Theta^\sigma$ gives
\begin{equation}\label{cart:deform}
 V_s=V_{s-1}^\sigma\exp(p^s Z L).
\end{equation}
The constant term of the exponential as a series in $L$ gives $G_{s-1}(\CC K)$. For each $k\ge1$, $sk-\vp(k!)\ge s$ by $\vp(k!)\le (k-1)/(p-1)$. Multiplication by $K$ costs no negative exponents, so in the extraction only the proved integral box of $V_{s-1}$ occurs. This gives \eqref{cart:boxpass}.
\end{proof}

\begin{proposition}[Reduction to quadratic kernels]\label{cart:univ}
Assume $\CC^iL\in p^{2i}\Zp[[x,y]]$ for each $i\ge1$. Set
\[
 H_i=p^{-2i}\CC^iL\quad (i\ge1),\qquad K_0=\tfrac12\CC(L^2),
 \qquad K_i=\CC(LH_i)\quad(i\ge1).
\]
Then
\begin{equation}\label{cart:unred}
 \R_r(T)\equiv p^{2r}Z^2\sum_{i=0}^{r-1}p^i G_{r-1-i}(K_i)
 \pmod{p^{3r}}.
\end{equation}
In particular the quotient $\DD_r$ is integral.
\end{proposition}
\begin{proof}
Apply \eqref{cart:deform} at $s=r$ and subtract $\CCT V_{r-1}$. In degrees $k\ge3$ the factor has order $kr-\vp(k!)\ge 3r$. For $k=3$ use $p\ge5$. For $k\ge4$ use $(k-1)/4\le k-3$. The two surviving terms after moving a section are
\[
 p^r ZG_{r-1}(\CC L)+p^{2r}Z^2G_{r-1}(K_0).
\]
For $1\le i<r$, apply \eqref{cart:deform} at $s=r-i$ to the first kind of term. Powers $k\ge2$ have valuation at least $2i+2(r-i)=2r$, since $k(r-i)-\vp(k!)\ge 2(r-i)$ and $\CC^i L$ contributes $2i$. The constant and linear terms give
\begin{align*}
 G_{r-i}(\CC^iL)
 &\equiv G_{r-i-1}(\CC^{i+1}L)+p^{r-i}Z G_{r-i-1}(\CC(L\CC^iL))\\
 &=G_{r-i-1}(\CC^{i+1}L)+p^{r+i} ZG_{r-i-1}(K_i)
 \pmod {p^{2r}} .
\end{align*}
The last unexpanded term is $G_0(\CC^r L)\in p^{2r}\Zp[T]$. This also handles $r=1$ with no intermediate step. Multiplying the sum by $p^rZ$ proves \eqref{cart:unred}.
\end{proof}

We have used no spectral hypothesis. The effect of $i$ steps in the linear part is a new quadratic kernel weighted by $p^i$. In particular replacing the entire computation by the first quadratic kernel alone is justified only for the first digit unless further cancellations are proved.

\section{Rational approximations, faces, and the Cartier operator}
\label{cart:sec:geomfractions}

We need to control the effect of dividing a Cartier image by a large power of $p$.
An upper bound for the denominator before division will suffice, provided it
is available at the higher precision required by the division. We first set
up this bookkeeping in a form that applies to each individual factor of
$\Theta$. Throughout this section $p\ge5$.

\subsection{Fractions with prescribed support}

Let $\OO$ be the ring of integers of a finite unramified extension of
$\Q_p$, and let $\varphi$ denote the automorphism inducing the $p$th power
map on the residue field. For a polynomial $f\in\OO[x,y]$ write
\[
 f^\varphi(x,y)=\sum_{a,b}\varphi(f_{ab})x^ay^b,
 \qquad f^\sigma(x,y)=f^\varphi(x^p,y^p).
\]
Our Cartier operator $\CC$ acts on exponents alone. In particular, for any
series for which the products are defined,
\[
 \CC\big(B(x^p,y^p)H(x,y)\big)=B(x,y)\CC H(x,y).
\]
For $B=f^\varphi$ the factor outside $\CC$ on the right is $f^\varphi$.
This convention will matter when a pair of factors is interchanged by
Frobenius.

Assume $f(0,0)=1$ and let $\Delta_f$ be the convex hull of its support.
We assume that the coefficients of the vertices are units. The polynomials
used below have full-dimensional polygons. For the four complete models
the polygons can be read off from their extreme terms as follows.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
Row & Vertices of $\Delta_\Theta$\\
\midrule
$\mathrm B,\mathrm F$ & $(0,0),(3,0),(0,3)$\\
$\mathrm C$ & $(0,0),(1,0),(2,1),(2,2),(1,2),(0,1)$\\
$\mathrm E$ & $(0,0),(2,0),(2,2),(0,2)$\\
\bottomrule
\end{tabular}
\end{center}
In the triangle an interior lattice point $(a,b)$ has $a,b\ge1$ and
$a+b<3$. In the other two polygons an interior point is in the open
square $(0,2)^2$, and the center of the square belongs to the interior of
both polygons. Thus $(1,1)$ is the only interior lattice point in all four
cases.

A fraction of \emph{height at most $d$} relative to $f$ is a fraction
$N/f^d$ with $\supp N\subseteq d\Delta_f$. For $d\ge1$ we call it
\emph{interior} if $\supp N\subseteq\operatorname{int}(d\Delta_f)$.
Multiplication of numerator and denominator by $f^e$ preserves the height
bound with $d$ replaced by $d+e$, as follows from addition of supports.
It preserves interiority because a strict inequality for one summand and
a weak inequality for the other give a strict inequality for their sum.
The same conclusions hold with the coefficients reduced modulo any
power of $p$. In fact
\begin{equation}\label{cart:geom:faithful}
  N/f^d\in p^k\OO[[x,y]]
  \quad\Longleftrightarrow\quad N\in p^k\OO[x,y].
\end{equation}
The reverse implication uses the invertibility of $f$ at the origin.
The forward implication follows by multiplying the series by $f^d$.

For a nonzero integral linear form $\nu$ write $h=\max_{\Delta_f}\nu$,
let $f_\nu$ be the sum of the monomials of $f$ of weight $h$, and write
$[N]_{\nu,dh}$ for the monomials of $N$ of weight exactly $dh$. The
\emph{face restriction} of $N/f^d$ is
\[
  \operatorname{res}_\nu(N/f^d)=
     [N]_{\nu,dh}/f_\nu^d .
\]
Here $\operatorname{res}_\nu$ means restriction to a face of a polygon.
The residues of rational differentials used later are separate operations.
A weight strictly below the maximum in either factor of a product cannot
contribute to the sum of the two maximum weights. Consequently
$[Nf^e]_{\nu,(d+e)h}=[N]_{\nu,dh}f_\nu^e$.
This proves independence of the denominator used to define the
restriction. It also gives the product rule for different polygons, whose
support bounds add by Minkowski sum.

To interpret the restriction, choose a vertex $v$ of the face and write
$\mathbf x^v=x^{v_1}y^{v_2}$. Remove $\mathbf x^v$ from $f_\nu$ and
$\mathbf x^{dv}$ from the numerator. For an edge, let $e$ be the primitive
integer vector pointing along the edge from $v$. The remaining polynomials
are univariate in $z=\mathbf x^e$ and the denominator has unit constant
coefficient. The same construction on a vertex yields a scalar.
In particular the restriction vanishes modulo $p^k$ precisely when all
the specified numerator coefficients vanish modulo $p^k$. It follows
that a fraction admits an interior representative modulo $p^k$ if and
only if all its proper face restrictions vanish modulo $p^k$.
It suffices to test edges in dimension two.

\subsection{A denominator estimate and its compatibility with faces}

Put $Q_f=(f^p-f^\sigma)/p$. The numerator is divisible by $p$ by the
multinomial theorem and the definition of $\varphi$, and
$\supp Q_f\subseteq p\Delta_f$. Set $a=\lceil d/p\rceil$. Multiplying
by $f^{pa-d}$ and expanding the inverse of
$(f^\sigma+pQ_f)^a$ gives
\begin{equation}\label{cart:Cart}
 \CC\left(\frac{N}{f^d}\right)=
 \sum_{j\ge0}p^j\binom{-a}{j}
 \frac{\CC(N f^{pa-d}Q_f^j)}{(f^\varphi)^{a+j}}.
\end{equation}
Indeed the denominator before applying $\CC$ in the term of index $j$
is $(f^\sigma)^{a+j}$. It can be removed using the section identity
above. All binomial coefficients displayed here are integral, so at any
fixed precision this is a finite calculation. Before the section the
numerator is supported in
\[
  d\Delta_f+(pa-d)\Delta_f+pj\Delta_f=p(a+j)\Delta_f.
\]
The section divides each surviving exponent by $p$. The resulting height
is at most $a+j$. If $N$ is interior, all inequalities defining the support
are strict before and after the section.

For clarity, the compatibility of \eqref{cart:Cart} with face restriction
can be checked on a single term. Write
$f_\nu=\mathbf x^v F(z)$ and
$[N]_{\nu,dh}=\mathbf x^{dv}N_0(z)$ at the chosen edge.
The part of $Q_f$ of weight $ph$ is
$\mathbf x^{pv}(F(z)^p-F^\varphi(z^p))/p$. Hence the relevant part of
the numerator in \eqref{cart:Cart}, before section, is
\[
 \mathbf x^{p(a+j)v}N_0(z)F(z)^{pa-d}
 \left(\frac{F(z)^p-F^\varphi(z^p)}p\right)^j .
\]
Since $e$ is primitive, $ke\in p\Z^2$ if and only if $p\mid k$.
The section on this expression therefore removes the common shift,
applies the univariate section in $z$, and restores
$\mathbf x^{(a+j)v}$. The last monomial cancels the shift in the
denominator. This proves that the restriction of the section equals
the section of the restriction in edge coordinates. Exactly the same
calculation with the variable $z$ omitted applies at a vertex.

We record two further changes of variables used below. If a monomial
substitution has exponent matrix $M$ with $p\nmid\det M$, then
$M\mathbf n\in p^i\Z^2$ is equivalent to $\mathbf n\in p^i\Z^2$.
Consequently $\CC^i$ commutes with that substitution on polynomials.
If the substitution also multiplies the monomial of index $\mathbf n$
by $\gamma^{\mathbf n}=\gamma_1^{n_1}\gamma_2^{n_2}$, where the
$\gamma_j$ are Teichm\"uller units, the factor on the output index
$\mathbf n$ becomes $\gamma^{p^i\mathbf n}$.
In particular changes of signs commute with the section for $p$ odd.
For a substitution involving negative exponents these arguments are
made on the Laurent polynomial numerators of \eqref{cart:Cart} at each
finite precision. An identity after clearing monomial factors is
therefore a rational identity. No infinite series in the original
variables has to be substituted into an opposite expansion chart.

\subsection{Allowing the height to grow with the precision}

For an integer $D\ge1$, let $\A_D(f)$ consist of series $R$ with the
following property. For every $b\ge0$ the reduction of $R$ modulo
$p^{b+1}$ can be represented by a fraction of height at most $D+2b$
relative to $f$. Face restrictions are defined on each of these
representatives. They agree under reduction because taking a common
denominator and using \eqref{cart:geom:faithful} preserves congruences of
the face coefficients. We call $R$ interior if the restrictions are zero
at every precision.

Equivalently, one can write
\begin{equation}\label{cart:geom:digits}
 R=\sum_{k\ge0}p^k R_k,\qquad
 R_k=N_k/f^{D+2k},\qquad
 \supp N_k\subseteq (D+2k)\Delta_f.
\end{equation}
For the construction, assume the terms with index less than $k$ have
already been chosen to give $R$ modulo $p^k$. Subtract this partial sum
from an approximant to $R$ modulo $p^{k+1}$ using the common denominator
$f^{D+2k}$. The numerator is divisible by $p^k$ by
\eqref{cart:geom:faithful}. Divide it by $p^k$ to obtain $N_k$. If $R$ is
interior, choose the approximant with vanishing boundary coefficients
and perform the induction with interior $N_k$. Conversely, truncating
\eqref{cart:geom:digits} after $k=b$ and using the largest denominator gives
the required approximation.

For $R\in\A_D(f)$, the terms that may contribute to $\CC R$ modulo
$p^{b+1}$ are indexed by $k+j\le b$ in \eqref{cart:geom:digits}
and \eqref{cart:Cart}. Their maximum height relative to $f^\varphi$ is
bounded by
\begin{equation}\label{cart:bound}
 \max_{0\le j\le b}
 \left(j+\left\lceil\frac{D+2(b-j)}p\right\rceil\right)
 \ \le\ b+\lceil D/p\rceil .
\end{equation}
Indeed $2(b-j)\le p(b-j)$. When $\CC R$ is divisible by $p^h$ and
we seek a bound for $(\CC R)/p^h$ modulo $p^{b+1}$, we first use
\eqref{cart:bound} with $b+h$ in place of $b$. Bringing the retained terms
to a common denominator and using \eqref{cart:geom:faithful} then justifies
division by $p^h$. Individual summands may have smaller valuation than
the sum.

\begin{lemma}[Heights of the logarithmic kernels]\label{cart:height}
Write $L_f=p^{-1}\log(f^p/f^\sigma)$. Suppose that
$\CC^i L_f\in p^{2i}\OO[[x,y]]$ for every $i\ge1$. Then
\[
 H_{i,f}=p^{-2i}\CC^iL_f\in\A_3(f^{\varphi^i})\qquad(i\ge1).
\]
If $\CC L_f$ has zero proper face restrictions, then all the $H_{i,f}$
are interior. For $f=\Theta$ with rational integral coefficients the
kernels $K_i$ of Proposition~\ref{cart:univ} belong to $\A_2(\Theta)$ for
every $i\ge0$. Under the same vanishing of the faces, $K_i$ is interior
for $i\ge1$.
\end{lemma}

\begin{proof}
Let $g_f=Q_f/f^\sigma$. The convergent logarithm expansion and the
section identity give
\begin{equation}\label{cart:geom:logpower}
 L_f=\sum_{a\ge1}\frac{(-1)^{a-1}p^{a-1}}{a}g_f^a,\qquad
 \CC(g_f^a)=\frac{\CC(Q_f^a)}{(f^\varphi)^a}.
\end{equation}
The fraction on the right has height at most $a$. Put
$l(a)=a-1-\vp(a)$, the valuation of the displayed scalar coefficient.
For $\CC L_f$ modulo $p^{b+3}$ we can discard every $a$ for which
$l(a)>b+2$. The remaining indices satisfy $a\le 2b+3$.
If $p\nmid a$, this follows from $a\le b+3$. Otherwise put $v=\vp(a)$.
Then $a\ge5^v\ge2v+3$ for $v\ge1$, the second inequality following by
induction from equality at $v=1$. Thus
\[
 a-1-v\le b+2,\qquad v\le(a-3)/2
 \quad\Longrightarrow\quad a\le2b+3.
\]
In particular the possible denominator $a=5$ at $p=5$ has cost $3$,
so it enters only when $b\ge1$. Combining the retained terms and
dividing by $p^2$ gives the assertion for $i=1$.

If the assertion holds for $i$, then
$H_{i+1,f}=p^{-2}\CC H_{i,f}$. The assumed valuation justifies the
division. At precision $p^{b+3}$ the bound \eqref{cart:bound} gives
$b+2+\lceil3/p\rceil=b+3\le 3+2b$. Division now gives the claimed
bound modulo $p^{b+1}$. The face assertion follows by the same induction,
using the compatibility of restriction with section before each
division.

The inequality $l(a)\ge(a-1)/2$ follows from the same bound on $v$ when
$v>0$ and directly for $v=0$. In the square of the first series in
\eqref{cart:geom:logpower}, a pair $a,a'$ contributing modulo $p^{b+1}$
has $l(a)+l(a')\le b$, hence $a+a'\le2+2b$. After section the
denominator has exponent $a+a'$. Since $2$ is a unit this proves the
assertion for $K_0$.

For $i\ge1$, take a term $p^k N/\Theta^d$ in
\eqref{cart:geom:digits} for $H_i$ with $d=3+2k$. In its product with $g_\Theta^a$
put $c=\lceil d/p\rceil$ and use \eqref{cart:Cart} on the factor
$\Theta^{-d}$. After section, the rational part of the term of index
$j$ is
\[
 \frac{\CC(Q_\Theta^a N\Theta^{pc-d}Q_\Theta^j)}
      {\Theta^{a+c+j}} .
\]
Its numerator before section is supported in
$p(a+c+j)\Delta_\Theta$. The support is strictly interior when $N$
is interior. Since $c\le1+k$ for $p\ge5$, the height of this term is
at most
\[
 a+c+j\le 2+2l(a)+k+j\le 2+2b
 \qquad\text{if }l(a)+k+j\le b.
\]
All remaining terms are zero modulo $p^{b+1}$. This proves both
assertions for $K_i$.
\end{proof}

\section{Grid divisibility and reduction of the kernels for the four rows}
\label{cart:sec:geomgrid}

The height estimate controls the denominators of a single kernel. Projection requires a stronger statement about its coefficients on successively finer grids. We establish that statement before identifying the surviving direction.

\subsection{A factor-by-factor estimate}

The division by $p^{2i}$ must be justified on each factor separately
because the reduction of the kernels will use products of individual
factors. In row $\mathrm B$ fix a primitive cube root $\omega$ in an
unramified extension of $\Q_p$. In row $\mathrm F$ first pull back by
$x=X^2$, $y=Y^2$. The factors, each with constant coefficient one,
are as follows.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
Row & Factors of the complete polynomial in the indicated variables\\
\midrule
$\mathrm B$ & $1+\omega^jx+\omega^{-j}y$ for $j=0,1,2$\\
$\mathrm C$ & $1+x+xy$, $1+y+xy$\\
$\mathrm E$ & $1+x+y-xy$, $1-x-y-xy$\\
$\mathrm F$ & $1+X^2+Y^2$ and $1+\eta X+\tau Y$ for $\eta,\tau\in\{1,-1\}$\\
\bottomrule
\end{tabular}
\end{center}
For $\mathrm B$ the product follows by multiplying the three linear
factors and using $1+\omega+\omega^2=0$. In $\mathrm E$ take the
difference of squares $(1-xy)^2-(x+y)^2$. In $\mathrm F$ the product
of the four linear factors is
\[
 \big((1+X)^2-Y^2\big)\big((1-X)^2-Y^2\big)
   =(1+X^2+Y^2)^2-4(X^2+Y^2+X^2Y^2).
\]
The complete factorization is preserved as a set by $\varphi$,
which acts by $j\mapsto pj\bmod 3$ in row $\mathrm B$. The equality
$L=\sum_f L_f$ follows by multiplying the quotients $f^p/f^\sigma$
and using additivity of the logarithm on $1+p\OO[[x,y]]$.
The pullback in row $\mathrm F$ commutes with every $\CC^i$ because
$2$ is prime to $p$. It also detects coefficientwise divisibility
since it sends distinct monomials to distinct monomials.

\begin{lemma}[Grid divisibility]\label{cart:grid}
For every factor in the table and for every complete model one has
$\CC^i L_f\in p^{2i}\OO[[x,y]]$ for all $i\ge1$, in the relevant
variables. Moreover, the proper face restrictions of $\CC L_f$
and of $\CC L$ are zero in every precision.
\end{lemma}
\begin{proof}
\emph{Reduction to two factors.}
All trinomials in the table are obtained from $1+x+y$ by a monomial
substitution of determinant prime to $p$ and multiplication of the two
nonconstant monomials by Teichm\"uller units. For example, the columns
of the exponent matrix for $1+x+xy$ are $(1,0)$ and $(1,1)$.
For $1+X^2+Y^2$ the matrix is $2I_2$. As $\varphi(\gamma)=\gamma^p$
for a Teichm\"uller unit $\gamma$, the quotient defining $L_f$ commutes
with each of these substitutions. The section on the image lattice
then differs from the original section only by the transformed
monomials and unit phases described after \eqref{cart:Cart}. The second
factor of $\mathrm E$ is obtained from its first by the two sign changes.
Thus it suffices for divisibility to consider
\[
 f=(1+x)(1+yw(x)),\qquad
 w(x)=(1+x)^{-1}\quad\text{or}\quad w(x)=(1-x)/(1+x).
\]

\emph{A one-variable coefficient estimate.}
Write
\[
 \vartheta(x)=\log w(x)-p^{-1}\log w(x^p).
\]
For the first choice of $w$ the coefficient of $x^n$ for $n\ge1$
is $(-1)^n/n$ when $p\nmid n$, and zero when $p\mid n$.
For the second choice it is $-2/n$ for $n$ odd and $p\nmid n$,
and zero otherwise. These formulas follow by expanding the two
logarithms, using that $p$ is odd in the cancellation of the multiples
of $p$. In particular $\vartheta$ is integral and has zero constant
term. We claim that
\begin{equation}\label{cart:sq}
 \vp\big([x^{pc}]\vartheta^2\big)\ge 1+\vp(c)
 \qquad(c\ge1).
\end{equation}
Put $n=pc$ and $d=1+\vp(c)$. In the convolution only the indices
$j$ with $1\le j<n$ and $p\nmid j$ occur. For these indices
\[
 \frac1{j(n-j)}\equiv -\frac1{j^2}\pmod{p^d}.
\]
In the first case the two signs multiply to $(-1)^n$. In each interval
of length $p^d$ the admissible $j$ give the unit classes once.
In the second case the convolution is empty for $n$ odd. For $n$ even
the admissible indices must be odd and the numerator is $4$.
Now $2p^d\mid n$ and the $p^d$ consecutive odd indices in any full
interval of length $2p^d$ run once through the residue classes
modulo $p^d$ since $2$ is invertible. Removing the nonunits gives
a complete set of unit classes again. In either case the relevant
sum vanishes, since
\[
 \sum_{u\in(\Z/p^d\Z)^\times}u^{-2}
  =\sum_{u\in(\Z/p^d\Z)^\times}(2u)^{-2}
  =\tfrac14\sum_{u\in(\Z/p^d\Z)^\times}u^{-2}
 \quad\text{in }\Z/p^d\Z
\]
and $3/4$ is a unit. This proves \eqref{cart:sq}.

\emph{The two-variable coefficient.}
On either coordinate axis $f$ restricts to $1+z$, and the logarithmic
difference has no terms with exponent divisible by $p$. Its constant
term is also zero. For $a,b>0$ set $s=\vp(b)$ and
$t_0=\min(\vp(a),s)$. Directly from the expansion of $\log(1+yw)$,
\begin{align*}
 [y^{pb}]L_f
  &=\frac{(-1)^{b-1}}{pb}\left(w(x)^{pb}-w(x^p)^b\right)\\
  &=\frac{(-1)^{b-1}}{pb}w(x^p)^b
         \left(\exp(pb\vartheta(x))-1\right).
\end{align*}
In the term linear in $\vartheta$ the factor $w(x^p)^b$ has only
exponents divisible by $p$ and $\vartheta$ has none, so the coefficient
of $x^{pa}$ is zero. The quadratic contribution, up to sign, is
\[
 \frac{pb}{2}\sum_{c=1}^a [x^{pc}]\vartheta^2\,[x^{a-c}]w(x)^b .
\]
If $\vp(c)\ge t_0$, the first coefficient has valuation at least
$1+t_0$ by \eqref{cart:sq}. This includes $c=a$. Otherwise $c<a$ and
$\vp(a-c)=\vp(c)$. Euler differentiation yields
\[
 (a-c)[x^{a-c}]w^b
   =b[x^{a-c}]\big(w^b xw'/w\big)\in p^s\Zp,
\]
since $w$ is a unit power series with integral inverse. Hence in this
case the sum of the two valuations is at least
$1+\vp(c)+s-\vp(c)=1+s$. The prefactor $pb/2$ adds $1+s$, giving a
total of at least $2+s+t_0\ge 2+2t_0$ in both cases.

In degree $k\ge3$ the scalar multiplying the integral power series
has valuation $(k-1)(1+s)-\vp(k!)$. At $k=3$ this equals $2+2s$.
For $k\ge4$ the inequality $\vp(k!)\le(k-1)/(p-1)$ gives the lower
bound $(k-1)(3/4+s)\ge 2+2s$, including $p=5$.
Thus $\vp([x^{pa}y^{pb}]L_f)\ge2+2t_0$. Taking $a=p^{i-1}a'$,
$b=p^{i-1}b'$ gives the required valuation $2i$ on the $p^i$ grid.
The changes of variables at the start of the proof and additivity
give the assertion for each complete model.

\emph{Face restrictions.}
On every edge of an individual factor its restriction, after removing
an initial monomial with its coefficient, is $1-\gamma z^h$ with
$\varphi(\gamma)=\gamma^p$ and $h$ prime to $p$. Indeed the edge
lengths in the primitive coordinate are one for the linear factors,
the factors of $\mathrm C$ and those of $\mathrm E$, and two for
$1+X^2+Y^2$. All vertex coefficients in this list are Teichm\"uller
units, so the removed term cancels in $f^p/f^\sigma$. In the edge
coordinate the restricted logarithmic difference is
\begin{equation}\label{cart:geom:edgelog}
 -\sum_{\substack{n\ge1\\p\nmid n}}\frac{\gamma^n z^{hn}}n .
\end{equation}
In particular the first section is zero.
To justify restriction before section even though $L_f$ is defined
by a logarithm, truncate \eqref{cart:geom:logpower} at any precision.
The term with exponent $a$ has denominator $(f^\sigma)^a$ and
numerator supported in $pa\Delta_f$. On the face its initial shift is
$pa\,v$, a multiple of $p$. The calculation preceding
\eqref{cart:geom:digits} therefore applies to this term, and linearity gives
the assertion in the limit. At a point face the quotient of the
vertex monomials is one, so its logarithm is zero. For a product
the face polynomial in a fixed direction is the product of the
individual face polynomials in that direction. This follows by
maximizing the weight of a product term by term. Hence the same face
vanishing holds for the complete product. Equivalently one can use
the explicit complete edge polynomials below.
\end{proof}

\subsection{Why the reductions lie on one line}

The grid estimate limits the possible support after reduction. We now use the faces of each polygon to identify the same direction for every kernel in the expansion.

\begin{lemma}\label{cart:collapse}
For each $i\ge0$ the reduction of $K_i$ modulo $p$ is a scalar multiple
of $W$. For every $s\ge0$, the proper face restrictions of
$\CC^s K_i$ vanish modulo $p^{s+1}$.
\end{lemma}
\begin{proof}
We give the factor argument also for $K_0$, whose reduction is the case
of the square of the strict logarithm in \cite[Section~8]{PM}.

\emph{Boundary estimates.}
For $i\ge1$ the face restrictions vanish at every precision by
Lemmas~\ref{cart:height} and~\ref{cart:grid} and the compatibility of
\eqref{cart:Cart} with faces. For $i=0$ we examine $\CC^{s+1}(L^2)/2$
on each edge. Up to an initial signed monomial and the choice of the
end of the edge, the complete edge polynomials are
\[
\begin{array}{c|cccc}
 &\mathrm B&\mathrm C&\mathrm E&\mathrm F\\ \hline
 &1+z^3&1+z&1-z^2&(1-z)^2(1+z).
\end{array}
\]
For instance in $\mathrm F$ the restrictions to the axes are
$(1+z)(1-z)^2$, and the top homogeneous part is
$(x+y)(x-y)^2$. In $\mathrm E$ the horizontal and vertical edge terms
are obtained from $\Theta=1-x^2-y^2-4xy+x^2y^2$.
For the first three rows, \eqref{cart:geom:edgelog} shows that a coefficient
of the squared logarithm of index $hn$ is a sum of
$\gamma^n/(j(n-j))$ over $1\le j<n$, $p\nmid j$, when $p\mid n$.
If $p^{s+1}\mid hn$, then $p^{s+1}\mid n$ and the calculation of
\eqref{cart:sq} gives zero modulo $p^{s+1}$. Indices outside the support
and the origin have zero coefficient.

In $\mathrm F$ the coefficient of index $j$ in the edge logarithm is
$((-1)^{j-1}-2)/j$ for $p\nmid j$ and zero otherwise. For a positive
total index $n$ divisible by $p^{s+1}$, the two numerators in the
convolution have product $3$ if $n$ is odd. If $n$ is even, their
product is $1$ on odd $j$ and $9$ on even $j$. In the even case
$2p^{s+1}\mid n$ and each parity class separately runs through full
blocks modulo $p^{s+1}$ before the nonunits are removed. The inverse
square sum again vanishes. This proves the boundary estimates.

\emph{A common denominator modulo $p$.}
The boundary estimate leaves the possibility of an interior numerator
over $\Theta^2$. We now reduce the denominator to $\Theta$.
Write $L=\sum_g L_g$ using the table. For $i\ge1$ we have
$H_i=\sum_f H_{i,f}$, and by Lemma~\ref{cart:height} each summand modulo
$p$ has the form $N/h^3$ with $h=f^{\varphi^i}$ and
$\supp N\subseteq\operatorname{int}(3\Delta_h)$.
By \eqref{cart:geom:logpower} we have $L_g\equiv Q_g/g^\sigma\bmod p$.
Multiplying numerator and denominator by $h^{p-3}$ and using
$h^p\equiv h^\sigma\bmod p$ gives
\begin{equation}\label{cart:mixed}
 \CC\big(L_g\,N/h^3\big)
 \equiv \frac{\CC(Q_g N h^{p-3})}{g^\varphi h^\varphi}\pmod p.
\end{equation}
Before section the support lies strictly inside
$p\Delta_g+3\Delta_h+(p-3)\Delta_h=p(\Delta_g+\Delta_h)$.
It follows that the numerator after section is interior in
$\Delta_g+\Delta_h$. For $K_0$ the corresponding term, apart from
the scalar $1/2$ and the multiplicity of the ordered pair, is
\[
 \CC(L_gL_h)\equiv\frac{\CC(Q_gQ_h)}{g^\varphi h^\varphi}\pmod p .
\]
Here the numerator is supported in $\Delta_g+\Delta_h$ and there is
no assertion yet of strict interiority of the mixed terms.
If $g\ne h$, the denominator in either formula divides the complete
product since Frobenius permutes the factors. Multiplication by
the remaining factors then puts the numerator in the complete polygon.

\emph{Terms with coincident factors.}
When $g=h$ the denominator would contain the same factor twice.
In \eqref{cart:mixed} its numerator is interior in $2\Delta_g$.
For the term coming from $K_0$, apply the inverse-square computation
above to the square of \eqref{cart:geom:edgelog} on each edge of $g$.
The numerator $\gamma^n$ is constant over the sum at a fixed index.
Thus $\CC(L_g^2)$ has zero faces modulo $p$ and its numerator over
$(g^\varphi)^2$ is interior in $2\Delta_g$ as well.

The double of a unimodular triangle has no interior lattice point.
Indeed, after a lattice change of coordinates one would need two
strictly positive integers with sum less than two. This eliminates
these terms for the linear and unimodular trinomial factors.
For $1+X^2+Y^2$ both numerator constructions use only even exponents in
both coordinates. This property is preserved by the section, since
$p$ is odd. In this case $N$ can be chosen with even exponents by
multiplying the series for $H_{i,f}$ by $h^3$ modulo $p$.
In the even sublattice we have precisely the preceding triangle after
dividing the coordinates by two.

For $\mathrm E$ write $g_+=1+x+y-xy$ and
$g_-=1-x-y-xy$. Twice the square now has the single interior point
$(1,1)$. The involution $\tau(x,y)=(1/x,-y)$ satisfies
\[
 g_+\circ\tau=x^{-1}g_+,\qquad g_-\circ\tau=-x^{-1}g_- .
\]
For $g=g_\pm$ let $\eta=\pm1$ be the sign in this expression. Since
$p$ is odd,
\[
 Q_g\circ\tau=\eta x^{-p}Q_g,\qquad
 g^\sigma\circ\tau=\eta x^{-p}g^\sigma .
\]
Thus every rational term in the expansion of $L_g$ is invariant under
$\tau$. To see the invariance of its sections explicitly, the numerator
$Q_g^a$ acquires the factor $\eta^a x^{-pa}$, which sections to
$\eta^a x^{-a}$ and cancels the change of the denominator.
For a fraction $N/g^d$ invariant under $\tau$, the numerator satisfies
$N\circ\tau=\eta^d x^{-d}N$. Hence the numerator in the term $j$ of
\eqref{cart:Cart} acquires $\eta^{p(a+j)}x^{-p(a+j)}$, and after section
the factor cancels again. This reasoning works with rational
representatives modulo each precision. If an invariant series is
divisible by $p^k$, invariance after division follows by working
$k$ digits further before dividing. Consequently $H_{i,g}$, and the
two sectioned products with coincident factors, are invariant. The only
possible fraction, a multiple of $xy/g^2$, changes sign under $\tau$.
As $2$ is a unit, that multiple vanishes modulo $p$.

\emph{Descent and the last dimension count.}
We have put the surviving terms over the complete polynomial, with no
repeated denominator. The sum has zero faces modulo $p$ by the first
part of the proof. In row $\mathrm F$ its numerator in $X,Y$ is
invariant under each of the sign changes, since both the complete
denominator and the original $K_i(X^2,Y^2)$ are invariant. It descends
to a polynomial in $x,y$, and division of the exponents by two takes
the interior of the enlarged polygon to the interior of the original
one. In row $\mathrm B$ the sum descends under coefficient Frobenius
because the complete series has coefficients over $\Zp$.
In every row the resulting numerator is a scalar multiple of $xy$ by
the list of interior lattice points. Since $W=\epsilon xy/\Theta$,
this proves the first assertion.
\end{proof}

\section{The Cartier eigenvector and the accuracy of projection}
\label{cart:sec:geomeigen}

The preceding calculation determines a line modulo $p$. To use it for the normalized defect at height $r$, we need the action on that line through precision $p^r$ and an estimate for all discarded directions.

\subsection{Determination of the eigenvalue at every precision}

The edge term gives a normalization that can be compared at successive heights. This determines which lift of the residual sign occurs in the projection.

\begin{lemma}\label{cart:eigen}
For $s\ge1$ one has
$\CC^sW\equiv\chi\,\CC^{s-1}W\pmod{p^s}$.
Consequently we have the coefficientwise relations
\[
 \Phi=\lim_{s\to\infty}\chi^{-s}\CC^s W,\qquad
 \CC\Phi=\chi\Phi,\qquad
 \CC^sW\equiv\chi^s\Phi\pmod {p^{s+1}}\quad(s\ge0).
\]
In particular $\Phi\equiv W\bmod p$, and $\Phi$ is an interior
element of $\A_1(\Theta)$.
\end{lemma}

\begin{proof}
\emph{Partial fractions in the second variable.}
We work over a field of rational functions in $x$, enlarging the
coefficient field as in the factor table and, in $\mathrm F$, making
only the substitution $x=X^2$. The roots $y_j$ of $\Theta(x,y)$ in
$y$ are simple over that field. Since $W$ is proper in $y$,
\begin{equation}\label{cart:geom:branches}
 W=\sum_j\frac{\beta_j}{1-a_j y},\qquad
 [y^b]W=\sum_j\beta_j a_j^b,\qquad
 a_j=y_j^{-1},\qquad
 \beta_j=-\frac{\epsilon x}{\Theta_y(x,y_j)} .
\end{equation}
Here $\Theta_y$ denotes the partial derivative.
Indeed multiplying by $1-y/y_j$ and evaluating at $y_j$ leaves
$-\epsilon x y_j/(y_j\Theta_y(x,y_j))$.
We verify that all the $\beta_j$ and $a_j$ occurring in this formula
are integral power series at the origin of the first variable.

In $\mathrm C$ the roots are $y_1=-(1+x)/x$ and
$y_2=-1/(1+x)$. At $y_1$ the derivative of the product of the
two linear factors is $x-(1+x)^2=-(1+x+x^2)$.
In $\mathrm E$ the roots are $y_1=-(1+x)/(1-x)$ and
$y_2=(1-x)/(1+x)$. At $y_1$ the derivative is
$(1-x)^2+(1+x)^2=2(1+x^2)$.
The derivative of a quadratic has opposite values at its two roots.
Thus in both cases $\beta_2=-\beta_1$ and the other data are
\[
\begin{array}{c|ccc}
 &a_1&a_2&\beta_1\\\hline
 \mathrm C&-x/(1+x)&-(1+x)&x/(1+x+x^2)\\
 \mathrm E&-(1-x)/(1+x)&(1+x)/(1-x)&x/(2(1+x^2)).
\end{array}
\]

In $\mathrm B$ the roots are $y_j=-\omega^j-\omega^{-j}x$
for $j\in\Z/3\Z$. From
$\Theta_y(x,y_j)=3(y_j^2-x)=3(\omega^{-j}+x+\omega^jx^2)$ we get
\begin{align*}
 \beta_j
 &=\frac{\omega^j x}{3(1+\omega^j x+\omega^{-j}x^2)}\\
 &=\frac{(1-\omega^{j+1}x)^{-1}-(1-\omega^{j+2}x)^{-1}}
         {3(\omega-\omega^2)} .
\end{align*}
Here $(\omega-\omega^2)^2=-3$, so the scalar denominator is a unit.

For $\mathrm F$ we have
\[
 \Theta(X^2,y)=(y+1+X^2)\big(y-(1+X)^2\big)\big(y-(1-X)^2\big).
\]
The three roots are $y_0=-(1+X^2)$ and $y_\pm=(1\pm X)^2$.
The derivative at $y_+$ equals
$(y_+-y_-)(y_+-y_0)=8X(1+X+X^2)$. The numerator $X^2$ in
\eqref{cart:geom:branches} cancels the factor $X$. We obtain
\[
 \beta_+=\frac{X}{8(1+X+X^2)},\qquad
 \beta_-=\beta_+(-X),\qquad
 \beta_0=-\beta_+-\beta_- .
\]
The last equality follows by evaluating $W$ at $y=0$.
All these fractions give integral series in the stated first variable.
In particular, the apparent coincidence of the roots $y_+$ and $y_-$
at $X=0$ introduces no pole in the partial fraction coefficients.

\emph{Exact section of the coefficients.}
Let $\pi(j)=pj\bmod3$ in $\mathrm B$ and $\pi(j)=j$ in the other
three rows. Temporarily let $\CC_x$ denote the one-variable section
in $X$ as well when we are in the chart of $\mathrm F$. We claim
\begin{equation}\label{cart:geom:beta}
  \CC_x\beta_j=\chi\beta_{\pi(j)} .
\end{equation}
In rows $\mathrm C$ and $\mathrm E$ this follows from
\[
 \frac{x}{1+x+x^2}=\frac{x(1-x)}{1-x^3}
       =\sum_{n\ge1}\chi_{-3}(n)x^n,\qquad
 \frac{x}{1+x^2}=\sum_{n\ge1}\chi_{-4}(n)x^n
\]
and multiplicativity of the characters. This also covers $\beta_+$ in
$\mathrm F$. The change $X\mapsto-X$ commutes with $\CC_X$, and the
last two identities in that row give the result for $\beta_-$ and
$\beta_0$. In row $\mathrm B$ the two geometric fractions in $\beta_j$
have their phases raised to the $p$th power by $\CC_x$.
If $p\equiv1\bmod3$ their order agrees with that in $\beta_{\pi(j)}$.
If $p\equiv-1\bmod3$ it is reversed. The scalar denominator is unchanged
by the section. This proves \eqref{cart:geom:beta}, including its sign.

\emph{Passage from one section to a tower.}
The displayed $a_j$ satisfy
$a_j(x)^p\equiv a_{\pi(j)}(x^p)\pmod p$ by reduction of the rational
coefficients and phases. For integral $U,V$ with $U-V\in p^d\OO[[x]]$,
$d\ge1$, one has $U^p-V^p\in p^{d+1}\OO[[x]]$. Indeed in
$(V+(U-V))^p-V^p$ every intermediate binomial coefficient is divisible
by $p$, and the last term has valuation at least $pd\ge d+1$.
Repeat this $s-1$ times, then raise both sides to the nonnegative
integer power $b$, to obtain
\[
 a_j(x)^{p^s b}\equiv a_{\pi(j)}(x^p)^{p^{s-1}b}\pmod{p^s}.
\]
The identity holds for $b=0$ as well. Using \eqref{cart:geom:beta} and the
section rule,
\begin{align*}
 \CC_x\big([y^{p^s b}]W\big)
 &\equiv\sum_j(\CC_x\beta_j)a_{\pi(j)}^{p^{s-1}b}\\
 &=\chi\sum_j\beta_{\pi(j)}a_{\pi(j)}^{p^{s-1}b}
   =\chi [y^{p^{s-1}b}]W\pmod{p^s}.
\end{align*}
After $\CC_x^{s-1}$ this is precisely the asserted congruence on the
coefficient of $y^b$. For $\mathrm F$ the result descends because
the substitution $x=X^2$ commutes with the section and preserves all
coefficientwise congruences in both directions.

Finally, consecutive terms of $\chi^{-s}\CC^s W$ differ by a series
in $p^s\Zp[[x,y]]$. The tail after the term of index $s$ therefore
lies in $p^{s+1}\Zp[[x,y]]$. Section is continuous for this topology,
and shifting the index gives $\CC\Phi=\chi\Phi$. The initial fraction
$W=\epsilon xy/\Theta$ is interior of height one. Formula
\eqref{cart:bound} with $D=1$ and the face calculation show that
$\CC$ preserves the interior part of $\A_1(\Theta)$, since
$b+1\le 1+2b$. At each precision $\Phi$ is the reduction of an
iterate multiplied by a unit and has the same property.
\end{proof}

\subsection{Projection onto a single integral direction}
For $K$ in the following lemma the assertion about faces means vanishing of the face fractions of its rational approximations at the stated precision.

\begin{lemma}\label{cart:projection}
Suppose $K\in\A_2(\Theta)$, $K\equiv a_0W\bmod p$ with $a_0\in\Zp$, and all face restrictions of $\CC^s K$ vanish modulo $p^{s+1}$ for each $s\ge0$. Then there is a unique $a(K)\in\Zp$ satisfying
\begin{equation}\label{cart:P}
 \CC^sK\equiv\chi^s a(K)\Phi\pmod {p^{s+1}}\qquad(s\ge0),
\end{equation}
where $\Phi$ is the limit of Lemma~\ref{cart:eigen}.
\end{lemma}
\begin{proof}
We construct one digit at a time, retaining an explicit bound on the denominator of the error. By Lemma~\ref{cart:eigen}, $\Phi\in\A_1$ is interior and reduces to $W$. Thus $R_0=(K-a_0\Phi)/p\in\A_4$. Indeed for precision $p^{b+1}$ we use the numerator at precision $p^{b+2}$, with height at most $2+2(b+1)$. Suppose we have chosen a lift $a_s$ with
\[
 R_s=(\CC^sK-\chi^s a_s\Phi)/p^{s+1}\in\A_4.
\]
By \eqref{cart:bound} the reduction of $\CC R_s$ modulo $p$ has height at most $\lceil4/p\rceil=1$. Here one must verify vanishing on the faces \emph{after} division by $p^{s+1}$. At precision $p^{s+2}$ write
\[
 p^{s+1}\CC R_s=\CC^{s+1}K-\chi^{s+1}a_s\Phi
\]
over a common power of $\Theta$, increasing it if necessary to include a lift of the height-one reduction of $\CC R_s$. Clearing denominators is faithful because $\Theta(0,0)=1$. Taking a face commutes with this increase of height, as the face of a product at the sum of the two bounds is the product of the corresponding faces. The right side has zero face numerators at this precision by the hypothesis and interiority. Hence the face numerator of the lifted reduction, multiplied by $p^{s+1}$, vanishes modulo $p^{s+2}$. Reducing after division shows that its face numerator is zero modulo $p$. Any extra factors from the common denominator cancel on that face over the residue field since every face polynomial of $\Theta$ is nonzero there. A height-one numerator supported in the strict interior is a multiple of $xy$. This follows from the explicit four polygons. Hence $\CC R_s\equiv b_s W\pmod p$ for a scalar $b_s$. Choose any integral lift, put
\[
 a_{s+1}=a_s+p^{s+1}\chi^{-s-1}b_s,\qquad
 R_{s+1}=(\CC R_s-b_s\Phi)/p.
\]
The eigenvector equation $\CC\Phi=\chi\Phi$ gives the required formula for $R_{s+1}$. To compute $R_{s+1}\bmod p^{b+1}$, the heights of the two terms in its numerator at precision $p^{b+2}$ are bounded by $(b+1)+\lceil4/p\rceil=b+2$ and $1+2(b+1)=3+2b$. The common numerator is divisible by $p$ and division does not enlarge its support. Therefore $R_{s+1}\in\A_4$, closing the induction.

The lifts form a Cauchy sequence. Changing $a_s$ to its limit changes the right side at level $s$ by a multiple of $p^{s+1}$. Since $[xy]\Phi\equiv\epsilon\bmod p$ and $\chi$ is a unit, two putative limits agree to all precisions. There is also a direct finite prescription
\[
 a(K)\equiv\frac{[xy]\CC^sK}{[xy]\CC^sW}\pmod{p^{s+1}}.
\]
Indeed, the numerator is congruent to $\chi^sa(K)[xy]\Phi$ by the construction, and Lemma~\ref{cart:eigen} gives $\chi^s[xy]\Phi$ for the denominator at the same precision. In particular the denominator is a unit. This prescription uses coefficients at the original vertex and needs no choice of lifts.
\end{proof}

The use of a single interior monomial is convenient but not essential.
We give the precise matrix statement to distinguish the construction
of the invariant space from the later computation of its coordinates.
The interior matrix is the usual first Cartier matrix in monomial
coordinates, in the setting of \cite{Vlas,BV}.

\begin{framelemma}[Projection with several interior monomials]
Let $p\ge5$ and let $f\in\Zp[x,y]$ satisfy the polygon and vertex assumptions of
Section~\ref{cart:sec:geomfractions}, and let $v_1,\ldots,v_t$ be
all interior lattice points, with $t\ge1$. Write $\mathbf x=(x,y)$,
$\mathbf W=(\mathbf x^{v_j}/f)_{1\le j\le t}$ as a row and define
$\ell H=([\mathbf x^{v_i}]fH)_{1\le i\le t}$ as a column, acting
column by column on a row of functions. Assume $D_0=\ell(\CC\mathbf W)$
is invertible modulo $p$. There exists a unique interior row
$\mathbf P$ in $\A_1(f)$ with $\ell\mathbf P=I_t$ and
$\CC\mathbf P=\mathbf P D$ for an invertible integral matrix $D$.
It satisfies $\mathbf P\equiv\mathbf W\bmod p$.

Suppose $K\in\A_2(f)$ reduces modulo $p$ to a linear combination
of the columns of $\mathbf W$ and every proper face of $\CC^sK$
vanishes modulo $p^{s+1}$ for $s\ge0$. There is a unique column
$v(K)\in\Zp^t$ such that
\[
 \CC^sK\equiv\mathbf P D^s v(K)\pmod {p^{s+1}}\qquad(s\ge0).
\]
Let $V=v(\mathbf W)$, applying $v$ columnwise. Then $V$ is
invertible, and for $a(K)=V^{-1}v(K)$ one has
\[
 \CC^sK\equiv(\CC^s\mathbf W)a(K)\pmod {p^{s+1}}.
\]
In particular $a(K)\equiv(\ell(\CC^s\mathbf W))^{-1}
\ell(\CC^sK)\bmod p^{s+1}$.
\end{framelemma}

\begin{proof}
The reduction of any interior element $H$ of $\A_1(f)$ is
$\mathbf W\ell H$ modulo $p$, because the numerator of height
one has precisely the indicated monomials available. The same
conclusion applies whenever just the reduction has height one
and zero faces. In particular the hypothesis on $D_0$ is finite,
since $f^p\equiv f(x^p,y^p)\bmod p$ gives
\[
 (D_0)_{ij}\equiv[\mathbf x^{pv_i-v_j}]f^{p-1}\pmod p.
\]
Set $\mathbf P_0=\mathbf W$ and inductively put
\[
 D_n=\ell(\CC\mathbf P_n),\qquad
 \mathbf P_{n+1}=(\CC\mathbf P_n)D_n^{-1}.
\]
By \eqref{cart:bound} and compatibility with faces, each new row
is interior in $\A_1(f)$ and normalized by $\ell$. Hence it reduces
to $\mathbf W$ and every $D_n$ reduces to $D_0$. All inverses in
the recursion are integral.

For $n\ge1$ let $Z_n=(\mathbf P_n-\mathbf P_{n-1})/p^n$.
The first difference divided by $p$ is interior in $\A_3(f)$,
by using one more digit in $\A_1(f)$. If this holds for $Z_n$,
subtract the two equations defining consecutive rows to obtain
\[
 \mathbf P_{n+1}-\mathbf P_n
 =p^n\bigl(\CC Z_n-\mathbf P_n\ell(\CC Z_n)\bigr)D_n^{-1}.
\]
Since $\lceil 3/p\rceil=1$, \eqref{cart:bound} makes $\CC Z_n$
interior in $\A_1(f)$. The parenthesis is zero modulo $p$ by the
height-one description and $\mathbf P_n\equiv\mathbf W\bmod p$.
Dividing once more by $p$ gives $Z_{n+1}$ interior in $\A_3(f)$.
This proves convergence, and the defining conditions pass to the limit
at each finite precision. Every other normalized invariant row in
$\A_1(f)$ reduces to $\mathbf W$, so its difference from $\mathbf P_0$
is in $p\A_3(f)$. It is fixed by the recursion, since applying
$\ell$ to its invariance equation determines its matrix. The same
subtraction applied to the two iterations raises the divisibility
of their difference at each step, proving uniqueness.

Choose $v_0$ lifting the coordinates of $K$ modulo $p$ and put
$Y_s=(\CC^sK-\mathbf P D^s v_s)/p^{s+1}$. Initially
$Y_0\in\A_4(f)$. Given $Y_s\in\A_4(f)$, the face argument in
Lemma~\ref{cart:projection} shows that $\CC Y_s$ has zero faces
modulo $p$, and \eqref{cart:bound} gives height one there. Write
$w_s=\ell(\CC Y_s)$ and put $v_{s+1}=v_s+p^{s+1}D^{-s-1}w_s$.
Then $Y_{s+1}=(\CC Y_s-\mathbf P w_s)/p$ is integral.
In fact $\CC Y_s$ and $\mathbf P w_s$ are in $\A_1(f)$, so
$Y_{s+1}\in\A_3(f)\subseteq\A_4(f)$. Passing to the limit proves
the first congruence. Applying $\ell$ and using the invertibility
of $D$ proves uniqueness. Applying the congruence to each entry of
$\mathbf W$ gives the matrix $V=v(\mathbf W)$ of coordinate
columns. Its reduction is $I_t$, by the congruence with $s=0$.
Thus $V$ is invertible. Setting $a(K)=V^{-1}v(K)$ gives the second
congruence. Applying $\ell$ to $\CC^s\mathbf W$ gives $D^sV$ modulo
$p^{s+1}$, an invertible matrix, and proves the finite prescription.
For actual computation set $B_s=\ell(\CC^s\mathbf W)$.
From $B_s\equiv D^sV\bmod p^{s+1}$ we obtain
\[
 D\equiv B_{s+1}B_s^{-1}\pmod {p^{s+1}},\qquad
 V\equiv (B_{s+1}B_s^{-1})^{-s}B_s\pmod {p^{s+1}}.
\]
These formulas keep the order of the matrix factors.
\end{proof}

\emph{A change of basis already visible at the second digit.}
The normalization $\ell\mathbf P=I_t$ does not imply $V=I_t$.
Take $p=5$ and $f=g(x)(1+y+y^2)$ with
$g(x)=1+6x+x^2+x^3$. The rectangle has two interior exponents
$(1,1),(2,1)$, in this order. To compute $B_1,B_2$, write
$q=5^s=4u+1$, $s=1,2$. The expansions
\[
 g(x)^{-1}\equiv\frac{1-x}{1-x^4}
          -5x\frac{(1-x)^2}{(1-x^4)^2}\pmod{25},
 \qquad
 \frac{y}{1+y+y^2}=\frac{y(1-y)}{1-y^3}
\]
give the answer directly. The coefficients of $g^{-1}$ at degrees
$q-1,q-2,2q-1,2q-2$ are respectively $1,-5u,-1-5(2u+1),1$
modulo $25$. The coefficient at $y^q$ in the second series is
$(-1)^s$. In the second row of $\ell$ multiplication by $g$
adds six times the first row, as the sections vanish at $x=0$.
Consequently
\[
 B_1\equiv\begin{pmatrix}24&5\\10&4\end{pmatrix},
 \qquad B_2\equiv\begin{pmatrix}1&20\\15&21\end{pmatrix}
 \pmod{25}.
\]
In particular $D_0=B_1$ is invertible modulo $5$.
Thus $D\equiv B_2B_1^{-1}\equiv-I_2$ and
$V\equiv-B_1\not\equiv I_2\bmod25$. The example illustrates why
an identification of the two coordinate systems based only on
their reductions modulo $p$ could change the answer.

Whenever each $K_i$ meets the matrix lemma's hypotheses,
one has, with $T=V^{-1}DV$,
\[
 \sum_{i=0}^{r-1}p^i\CC^{r-1-i}K_i
 \equiv (\CC^{r-1}\mathbf W)\,\boldsymbol\alpha\pmod {p^r},
 \qquad
 \boldsymbol\alpha=\sum_{i\ge0}p^iT^{-i}a(K_i).
\]
Indeed $\CC^{r-1}\mathbf W\equiv\mathbf P D^{r-1}V\bmod p^r$
and $VT^{-i}=D^{-i}V$. The error for index $i$ is in $p^r$
after multiplication by $p^i$, and all omitted terms are in $p^r$
because $T^{-1}$ is integral. This gives a projection without
requiring diagonalization. The grid estimates and the face conditions
on the kernels still have to be proved for each model. We now return
to the four rows, for which the eigenvalue and estimates have already
been verified.

\begin{proof}[Proof of Theorem~\ref{cart:main}]
For $K$ as in Lemma~\ref{cart:projection}, $E=K-a(K)\Phi$ satisfies $\CC^j E\in p^{j+1}$ for every $j\ge0$. In \eqref{cart:boxpass} the passage from $G_{s-j}(\CC^j E)$ to $G_{s-j-1}(\CC^{j+1}E)$ therefore has error divisible by $p^{(s-j)+(j+1)}=p^{s+1}$. The last term $G_0(\CC^s E)$ has the same divisibility. This proves
\begin{equation}\label{cart:replace}
 G_s(K)\equiv a(K)G_s(\Phi)\pmod{p^{s+1}}.
\end{equation}
For $W$ itself the same statement holds with $a(W)=1$, by the rate of convergence in Lemma~\ref{cart:eigen}. In addition \eqref{cart:boxpass} applied to $\Phi$ gives $G_s(\Phi)\equiv\chi G_{s-1}(\Phi)\bmod p^s$. These two assertions give the edge congruence $\U_s\equiv\chi\U_{s-1}\bmod p^s$.

By Lemmas~\ref{cart:height}, \ref{cart:grid} and \ref{cart:collapse}, each $K_i$ satisfies the hypotheses of Lemma~\ref{cart:projection}. For $s=r-1-i$, equations \eqref{cart:replace} and the edge congruence give
\[
 p^iG_s(K_i)\equiv p^i a(K_i)\U_s
 \equiv p^i\chi^{-i}a(K_i)\U_{r-1}\pmod{p^r}.
\]
The very first step from height $s$ to $s+1$ is accurate to $s+1$ digits. The weight $p^i$ supplies exactly the other $i$ digits. Consequently the single scalar
\begin{equation}\label{cart:alphaformula}
 \alpha=\sum_{i\ge0}p^i\chi^{-i}a(K_i)
\end{equation}
converges, and substituting it in \eqref{cart:unred} proves \eqref{cart:mainformula}. The difference between the infinite series and its first $r$ terms is divisible by $p^r$. Applying the edge congruence once more gives the assertion for consecutive normalized defects. At $m=1$ and $T=0$ the edge at $s=0$ is $A(0)=1$, so the edge at $s=r-1$ reduces to $\chi^{r-1}\bmod p$. This proves \eqref{cart:calib} and uniqueness.
\end{proof}

\section{The arithmetic constants and cyclotomic intersections}\label{cart:eval}

We now evaluate the scalar in the factorization theorem at every
precision. For $d=3,4$, write $\chi_d=\chi_{-d}(p)$, so that
$\chi_d\in\{1,-1\}$ is the representative of $p\bmod d$ in this set.
Put
\[
 W_d(p^k)=
 \sum_{\substack{1\le j\le \lfloor p^k/d\rfloor\\p\nmid j}}\frac1{j^2},
 \qquad
 \mathcal W_d(p)=\lim_{k\to\infty}\chi_d^{\,k-1}W_d(p^k).
\]
The subscript distinguishes the harmonic sum $W_d$ from the rational
function $W=1/\Lambda$.

For later use, let $M=p^k$ and set
$S=\sum_{1\le j<M,\,p\nmid j} j^{-2}$. The permutation of units
$j\mapsto 2j$ gives $S\equiv S/4\bmod M$, so $S\equiv0\bmod M$
because $p\ge5$. Write $p=dt+\chi_d$. If $\chi_d=1$, then
$\lfloor pM/d\rfloor=tM+\lfloor M/d\rfloor$.
If $\chi_d=-1$, this endpoint is
$(t-1)M+M-1-\lfloor M/d\rfloor$. Complete blocks of length $M$
contribute zero modulo $M$. In the second case the omitted tail of the
last block contributes $W_d(M)$ by $j\mapsto M-j$. Thus
\[
 W_d(p^{k+1})\equiv\chi_d W_d(p^k)\pmod{p^k},
 \qquad
 \mathcal W_d(p)\equiv\chi_d^{\,k-1} W_d(p^k)\pmod {p^k}.
\]
This proves both existence and the stated precision of the limit.

\begin{theorem}[Evaluation at every precision]\label{cart:arith}
For each prime $p\ge5$ one has
\[
 {\quad
 (\alpha_{\rm B},\alpha_{\rm C},\alpha_{\rm F})=(3,1,10)\mathcal W_3(p),
 \qquad
 \alpha_{\rm E}=2\mathcal W_4(p).
 \quad}
\]
In \eqref{cart:mainformula} one can therefore use the corresponding integer
multiplier times $\chi^{r-1}W_d(p^r)$ in place of $\alpha$.
\end{theorem}

We first compute a local invariant of an intersection of two branches.
The same calculation is valid before any rank-one projection. Its
application to the four rows will use just one intersection per row.
The essential distinction is between a fixed source and a moving
test point. A section permutes the allowed poles. Following this
permutation is what permits a formula at every finite depth.
The proof works at finite $p$-adic precision throughout. In particular
we will never evaluate an individual power series for a dilogarithm
at a boundary point of its disc of convergence.

\subsection{The identity before constant-term extraction}

Recall $K_0=\CC(L^2)/2$ and
$K_i=\CC(Lp^{-2i}\CC^iL)$ for $i\ge1$. Define
\begin{equation}\label{cart:Sr}
 \begin{aligned}
 S_r&=\tfrac12\CC^r(L^2)
      +\sum_{i=1}^{r-1}\CC^{r-i}\bigl(L\,p^{-i}\CC^i L\bigr)\\
    &=\sum_{i=0}^{r-1}p^i\CC^{r-1-i}K_i
      \equiv \alpha\,\CC^{r-1}W\pmod {p^r}.
 \end{aligned}
\end{equation}
Indeed, \eqref{cart:P} replaces the term of index $i$ by
$p^i\chi^{r-1-i}a(K_i)\Phi$ with error in $p^{i+(r-i)}$.
The partial sum of the resulting scalar series agrees with
$\chi^{r-1}\alpha$ modulo $p^r$. Lemma~\ref{cart:eigen} replaces
$\chi^{r-1}\Phi$ by $\CC^{r-1}W$ at the same precision.
The congruence holds for rational reductions of the series, since
clearing the common denominator detects divisibility of every
numerator coefficient. This feature allows us to test
\eqref{cart:Sr} at poles away from the original vertex.

For an independent coefficient calculation the same kernel can be
recovered from the original logarithm $\Xi=\log\Theta$ by the exact
formal identity over $\Q_p$
\[
 S_r=\tfrac12\bigl(\CC^r(\Xi^2)-p^{-2}\CC^{r-1}(\Xi^2)\bigr)
                 -p^{-r}\Xi\,\CC^rL .
\]
Indeed, substituting $\Xi=L+p^{-1}\Xi^\sigma$ into the difference
of squares leaves $\CC^r(L^2)/2$ and
$p^{-1}\CC^{r-1}(\Xi\,\CC L)$. For $1\le i<r$, make the same
substitution in $p^{-i}\CC^{r-i}(\Xi\,\CC^i L)$. The first part
is the term of index $i$ in \eqref{cart:Sr}. The product rule for
the section gives $p^{-i-1}\CC^{r-i-1}(\Xi\,\CC^{i+1}L)$ for the
remainder. After the last expansion the remainder is the subtracted product,
also when $r=1$ and there is no further expansion. This calculation concerns coefficients only. Taking a
residue of either ordinary logarithm separately is unnecessary.

\subsection{Rational reductions, sections and residues}\label{cart:sec:resring}

Fix an integer $h$ prime to $p$ and take the ring of integers $\OO$ of
a finite unramified extension containing all $h$th roots of unity
$\mu_h$. We take $h=12$ for the four rows. Write $\varphi$ for
arithmetic Frobenius on $\OO$. Thus $\eta^\varphi=\eta^p$ for
$\eta\in\mu_h$. On rational functions of $x$ set
$a^\sigma=a^\varphi(x^p)$. A section $\CC_x$ selects the powers of $x$
divisible by $p$ and divides their exponents by $p$, leaving coefficients
unchanged. In particular, for any Laurent series to which these
operations apply,
\[
 \CC_x^i\bigl(G(x^{p^i})H(x)\bigr)=G(x)\CC_x^iH(x).
\]
There is no conjugation on $G$ in this formula. We distinguish this
operation from the action of $\sigma$ on rational functions.

Consider the rings
\[
 \mathcal B_h^+=\OO[x,(1-x/\eta)^{-1}\mid\eta\in\mu_h],
 \qquad
 \mathcal B_h=\mathcal B_h^+[x^{-1}].
\]
We use their $p$-adic completions, denoted by a hat. Concretely an
element is a compatible family of fractions modulo $p^k$ for all $k$.
The substitution $\sigma$ acts on these completions. This
qualification is essential because a lifted denominator can
have zeros outside the original finite list. Indeed, writing
$D=1-x/\eta$, one has
\[
 D^\sigma=D^p+pB,\qquad B\in\OO[x],\qquad
 (D^\sigma)^{-1}=D^{-p}\sum_{j\ge0}(-pB/D^p)^j .
\]
This expansion is finite at each prescribed precision. It
proves the assertion for both rings, since $x^{-1}$ maps to
$x^{-p}$. Also $c^p-c^\sigma$ belongs to $p\widehat{\mathcal B}_h$
whenever $c\in\mathcal B_h$, by reduction on the generators.
Division by $p$ here is performed using one further digit of
precision. The resulting compatible class is unique by the
faithfulness of Laurent expansion established below.
A fraction in $\mathcal B_h$ has an integral Laurent expansion at zero
with only finitely many negative powers. This last bound on the number
of powers may depend on the precision in the completion. Each expansion
modulo $p^k$ is faithful. Multiplication by the finitely many
denominators and a power of $x$ reduces the assertion to injectivity
for polynomials.

For $\xi\in\mu_h$ define
\[
 \operatorname{Res}^{\times}_{\xi}(H)=
 \operatorname{Res}_{x=\xi}\!\left(H(x)\frac{dx}{x}\right).
\]
At precision $p^k$ this means the coefficient of $(x-\xi)^{-1}$
in the Laurent expansion of $H(x)/x$ in $x-\xi$. Since distinct
members of $\mu_h$ have distinct reductions, $\xi$ and every
$\xi-\eta$ with $\xi\ne\eta$ are units. Expansion of all other
denominators is therefore integral. This proves that $\operatorname{Res}^{\times}_{\xi}$
commutes with reduction and defines an integral linear functional on
$\widehat{\mathcal B}_h$. In this convention a denominator whose
reduction is supported in the residue disc of $\xi$ is expanded at the
chosen lift $\xi$ at each precision. We do not need to split a cluster
of nearby poles over a ramified extension.

The section preserves the two completed rings. More precisely, a
possible nonzero pole $\eta$ moves to $\eta^p$. To check this,
apply the one-variable version of \eqref{cart:Cart} to each denominator
$1-x/\eta$, or group terms in a partial fraction expansion. For
example, for $m\ge1$ the Taylor coefficients of
$\CC_x(1-x/\eta)^{-m}$ are
\[
 \binom{pn+m-1}{m-1}(\eta^p)^{-n}\quad(n\ge0).
\]
The binomial factor is a polynomial of degree at most $m-1$ in $n$.
Its coefficients in the basis $\binom nj$ are integers, being iterated
forward differences at zero of integer values. Summation in that
basis gives a denominator dividing $(1-x/\eta^p)^m$. A Laurent
polynomial stays a Laurent polynomial. In particular, regularity in
the disc of $\eta$ implies regularity in the disc of $\eta^p$ after
section, because raising to $p$ is a permutation of $\mu_h$.

In fact the log differential residue itself is transported exactly
\[
 \operatorname{Res}^{\times}_{\eta^p}(\CC_x H)
       =\operatorname{Res}^{\times}_{\eta}(H)
       \qquad(H\in\widehat{\mathcal B}_h).
\]
To see this, split the fraction into a Laurent polynomial and
principal parts at each precision. All differences of distinct roots
are units, so this decomposition is integral. Laurent polynomials
make no contribution. For a principal term $(1-x/\eta)^{-m}$ the
section just computed is a linear combination of
$z^j/(1-z)^{j+1}$ with $z=x/\eta^p$. It vanishes at infinity and
has value one at zero. Its partial fractions therefore have no
polynomial part and their coefficients sum to one. Each power
$(1-z)^{-l}$, $l\ge1$, has residue $-1$ against $dz/z$ at $z=1$,
by expanding $-d(1-z)/z$ there. The sectioned and original terms
thus both give $-1$. Passing through the compatible reductions
proves the claim. No factor of $p$ occurs, since section divides
the retained exponents by $p$ and leaves their coefficients intact.

We next use a rational variable $y$. Suppose the possible poles in $y$
are branches $1-c(x)y=0$, where $c$ and $c^{-1}$ belong to
$\mathcal B_h$. We assume that for distinct branches the inverses of
their differences also belong to $\mathcal B_h$. All fractions under
consideration here are regular in $y$ at both zero and infinity.
At each precision they admit partial fractions with denominators
$(1-cy)^j$ and coefficients in $\mathcal B_h$ modulo that precision.
Indeed, the factors for distinct $c$ are comaximal after the indicated
inversions. Division by the leading coefficient of a linear factor is
allowed since $c$ is a unit of the localized ring. These observations
also give an elementary construction by expanding the other factors
at each $y=1/c$ and keeping the finite principal part.

Write
\[
 \rho_c H=\operatorname{Res}_{y=1/c(x)}
                 \left(H(x,y)\frac{dy}{y}\right).
\]
For $H=C+\sum_{j=1}^m h_j(1-cy)^{-j}$ with only this possible pole,
\[
 \rho_c H=-\sum_{j=1}^m h_j=H(x,\infty)-H(x,0).
\]
In fact, for $z=1-cy$ one has $dy/y=-dz/(1-z)$, so each summand
contributes $-h_j$. For several branches we use the principal part
at $c$ only. All these operations are integral at each precision.

\begin{lemma}[Transport of a branch residue]\label{cart:res:transportlemma}
For such rational reductions and $\CC=\CC_x\CC_y$ one has
\begin{equation}\label{cart:transport}
 \rho_{c^\varphi}(\CC H)=\CC_x(\rho_c H).
\end{equation}
For a single branch, expansion at $y=\infty$ commutes with applying
the section to the exponents in that expansion, just as at $y=0$.
\end{lemma}
\begin{proof}
It suffices to treat one summand $N/(1-cy)^m$ with
$\deg_y N\le m$. Take $b=\lceil m/p\rceil$ and set
\[
 Q_c=\frac{(1-cy)^p-(1-c^\sigma y^p)}p.
\]
The coefficients of $Q_c$ are integral in the completed
localization since $c^p\equiv c^\sigma\bmod p$. The expansion before section is
\[
 \sum_{j\ge0}p^j\binom{-b}{j}
 \frac{N(1-cy)^{pb-m}Q_c^j}{(1-c^\sigma y^p)^{b+j}}.
\]
Only finitely many terms are needed at a fixed precision. The numerator
has $y$-degree at most $p(b+j)$. Section sends the denominator
to $(1-c^\varphi y)^{b+j}$ and the numerator to its section,
by the product rule. This can be checked either at zero or at infinity,
since the denominator and its inverse have only powers divisible by $p$
in both variables in the respective expansions. The same resulting
rational fraction is obtained either way. Its $y$-degree in the
numerator is at most $b+j$. Thus both endpoint evaluations of the
section are the $x$-sections of the original evaluations, and the
unique possible branch is $c^\varphi$. Taking the difference proves
\eqref{cart:transport}. Other principal parts move to their own conjugate
branches and contribute zero to this residue. A constant in $y$ also
contributes zero.
\end{proof}

\subsection{Branches and the selected intersections}

In row F replace the old variable $x$ by $x^2$ and keep $y$ unchanged.
This substitution commutes with both sections because $p$ is odd.
After this change of variable the branch polynomials, normalized to
constant term one at $(0,0)$, are as follows. Here $\zeta$ is a
primitive cube root of unity, $\delta=\zeta-\zeta^2$, and $\iota^2=-1$.
\[
\begin{array}{c|l}
 \mathrm B& 1+\zeta^j x+\zeta^{-j}y\quad(j=0,1,2)\\
 \mathrm C& 1+x+xy,\quad 1+(1+x)y\\
 \mathrm E& 1+x+(1-x)y,\quad 1-x-(1+x)y\\
 \mathrm F& 1+x^2+y,\quad (1+x)^2-y,\quad (1-x)^2-y .
\end{array}
\]
The product in F follows by expanding
$((1+x)^2-y)((1-x)^2-y)=(1+x^2+y)^2-4(x^2+y+x^2y)$.
Write a factor as $f_c(x,y)=f_c(x,0)(1-c(x)y)$.
We choose two branches $a,b$ and put $R=b/a$. The parameters
$a,b$ here denote inverse roots in $y$, independently of the
recurrence parameters.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Row & $a$ & $b$ & $R$ & $\xi$\\\midrule
B & $-1/(1+x)$ & $-1/(\zeta+\zeta^2x)$ & $(1+x)/(\zeta+\zeta^2x)$ & $\zeta$\\
C & $-(1+x)$ & $-x/(1+x)$ & $x/(1+x)^2$ & $\zeta$\\
E & $(1+x)/(1-x)$ & $-(1-x)/(1+x)$ & $-(1-x)^2/(1+x)^2$ & $\iota$\\
F & $1/(1+x)^2$ & $-1/(1+x^2)$ & $-(1+x)^2/(1+x^2)$ & $\zeta$\\
\bottomrule
\end{tabular}
\end{center}
In each case $a(0)$ and $1-R(0)$ are units and $b$ is regular at
zero. The four expressions for $1-R$, in the displayed order, are
\[
 \frac{(\zeta-1)+(\zeta^2-1)x}{\zeta+\zeta^2x},\quad
 \frac{1+x+x^2}{(1+x)^2},\quad
 \frac{2(1+x^2)}{(1+x)^2},\quad
 \frac{2(1+x+x^2)}{1+x^2}.
\]
Each has a simple zero at the stated $\xi$ modulo $p$.
The denominators and the two inverse roots are units at $\xi$.
For B the three roots in $y$ are $-\zeta^j-\zeta^{-j}x$.
Each pair has a distinct collision point since their three pairwise
differences vanish at $1,\zeta,\zeta^2$ in some order.
For F the other two differences of roots in $y$ are, up to sign,
$4x$ and $2(1-x+x^2)$. Neither vanishes at $\zeta$.
Thus only the chosen two branches meet at $\xi$ in each row.
These checks also verify the localization assumptions above for
$h=12$, including possible poles at $x=0$.

Let $\beta_a$ be the coefficient of $(1-ay)^{-1}$ in $W$.
The partial fractions of Lemma~\ref{cart:eigen} give the following data.
\[
\begin{array}{c|c|c}
 & \beta_a & B_\xi=\operatorname{Res}^{\times}_{\xi}(\beta_a)\\\hline
 \mathrm B&
 \big((1-\zeta x)^{-1}-(1-\zeta^2x)^{-1}\big)/(3\delta)
 &1/(3\delta)\\
 \mathrm C&-x/(1+x+x^2)&-1/\delta\\
 \mathrm E&-x/(2(1+x^2))&-1/(4\iota)\\
 \mathrm F& x/(8(1+x+x^2))&1/(8\delta)
\end{array}
\]
In the first row the second fraction has residue $-1$ with respect
to $dx/x$ before the minus sign is applied. The next three entries
follow from $1+2\zeta=\delta$ and the derivative $2\iota$ of $1+x^2$
at $\iota$. In F the change of variable has already been made in $W$.
We apply the same functional to both sides of \eqref{cart:Sr} in this
new variable, so no change-of-variables factor occurs.

It is useful to let the tested intersection move with Frobenius.
Take any $r\ge1$, put $q=p^r$ and write $\xi_i=\xi^{p^i}$,
$c_i=c^{\varphi^i}$ for each branch $c$. In particular we test the
target pair $(a_r,\xi_r)$, keeping $(a,\xi)$ as source. The
transport rule for the coefficients in Lemma~\ref{cart:eigen} reads
$\CC_x\beta_c=\chi\beta_{c^\varphi}$. Iterating the preceding
one-variable residue identity therefore gives
\[
 \chi^r\operatorname{Res}^{\times}_{\xi_r}(\beta_{a_r})=B_\xi.
\]
On the right of \eqref{cart:Sr} there are only $r-1$ sections
of $W$, so the contributing branch of $W$ is $a_1$.
Equation~\eqref{cart:transport} yields
$\rho_{a_r}(\CC^{r-1}W)=-\CC_x^{r-1}\beta_{a_1}
=-\chi^{r-1}\beta_{a_r}$. The minus sign is the residue of
$(1-a_1y)^{-1}dy/y$. Since $\chi^{-1}=\chi$, we obtain
\begin{equation}\label{cart:target}
 \operatorname{Res}^{\times}_{\xi_r}(\rho_{a_r} S_r)\equiv
             -\alpha\chi B_\xi\pmod {p^r}.
\end{equation}
This normalization works also when the selected point is moved
to a different residue disc. The left side uses the target, while
the right side uses the source.

\subsection{Normalized branch logarithms and their moments}

For a branch $c$ and an integer $i\ge0$ put
\[
 c_i=c^{\varphi^i},\qquad
 L_c=\log(1-cy)-p^{-1}\log(1-c^\sigma y^p),\qquad
 U_{c,i}=p^{-i}\CC^i L_c.
\]
Here $L_c$ denotes the strict logarithm of the \emph{normalized}
linear factor $1-cy$. The corresponding logarithm of the polynomial
$f_c$ is $L_{f_c}=L_{f_c(x,0)}+L_c$. The first term depends only
on $x$. Frobenius permutes the factors, so the strict logarithm $L$ of
their product is the sum of these terms and the $L_c$ over all branches.

We record three details needed when using these fractions at a pole.

\begin{lemma}\label{cart:res:height}
For each branch of the four rows, $L_c$ has integral rational
reductions regular at $y=0,\infty$, with only the possible pole
$1-cy=0$. For $i\ge1$ the following assertions hold.
\begin{enumerate}
\item $U_{c,i}$ is divisible by $p^i$. The coefficient of $p^k$ in
a choice of successive rational approximants to $U_{c,i}/p^i$
has only the possible pole $1-c_i y=0$, of order at most $3+2k$.
\item $U_{c,i}(x,0)=U_{c,i}(x,\infty)=0$. Both vanishings can be
imposed separately on every approximant digit.
\item When written as polynomials in $(1-c_i y)^{-1}$ the coefficients
of these digits can be chosen in $\mathcal B_h^+$, with poles away
from the disc of $\xi^{p^i}$ for the selected pair. The same statement
about the coefficient ring holds for the reductions of $L_c$ at $i=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The strict logarithm is the convergent series in $p$ for
$p^{-1}\log((1-cy)^p/(1-c^\sigma y^p))$. The denominator
$1-c^\sigma y^p$ can be expanded about $(1-cy)^p$ since their
difference is divisible by $p$ and every correction is a fraction
of degree at most its denominator degree in $y$. Thus the indicated
regularity and pole assertions hold at every precision. An equivalent
description follows by subtracting the $y$-constant term from the
strict logarithm for $f_c$.

For the polynomial factors, Lemmas~\ref{cart:grid} and \ref{cart:height}
give divisibility of $\CC^i L_{f_c}$ by $p^{2i}$ and height at most
$3+2k$ for digit $k$ of the quotient. In row F one can see the
divisibility of the strict logarithm for $(1\pm x)^2-y$ by putting
$y=Y^2$ and factoring as
$(1\pm x+Y)(1\pm x-Y)$. The two linear factors satisfy the grid
estimate. Since the substitution is injective and commutes with
section for odd $p$, the estimate descends to $y$. The same argument
applies to $1+x^2+y$ by the indicated substitution for the
trinomial. Apply the height lemma to each polynomial in the present
variables $x,y$. Its $y$-degree is one, so a fraction of height $d$
has numerator of $y$-degree at most $d$. Subtracting its value
at $y=0$ leaves the same pole bound. This operation commutes with
taking the section, apart from the section in $x$ on the subtracted
function, and yields the required estimates for $U_{c,i}$.

For the evaluations at infinity, the leading coefficients of the
quotient inside the strict logarithm give
\[
 L_c(x,\infty)=p^{-1}\log(c^p/c^\sigma),\qquad L_c(x,0)=0 .
\]
Indeed the signs cancel because $p$ is odd. Every $c$ in the table
is a monomial times a root of unity times a product of integral
powers of $1-x/\eta$ for $\eta\in\mu_h$. The monomial and root of
unity cancel in $c^p/c^\sigma$. The strict logarithm of each binomial
is
\[
 -\sum_{\substack{j\ge1\\p\nmid j}}\frac{(x/\eta)^j}{j},
\]
annihilated by $\CC_x$. The endpoint assertion for $U_{c,i}$ now
follows from the proof of Lemma~\ref{cart:res:transportlemma}. To normalize
a digit $H$, apply the linear operation
\[
 H\longmapsto H-H(x,0)-
 \bigl(H(x,\infty)-H(x,0)\bigr)\bigl(1-(1-c_i y)^{-1}\bigr).
\]
It preserves the pole bound and does not change the sum of the
digits, since that sum already vanishes at both endpoints.

For the statement at $x=0$, write the numerator of a polynomial
factor approximant of height $d$ as $\sum_{j=0}^d N_j(x)y^j$.
To expand in $(1-c_i y)^{-1}$, replace $y^j$ by
$c_i^{-j}\bigl(1-(1-c_i y)\bigr)^j$ and divide by
$f_c^{\varphi^i}(x,0)^d(1-c_i y)^d$.
The constant term $f_c^{\varphi^i}(x,0)$ is a unit at $x=0$.
All $c_i$ are also units there except for the second branch of C.
In this case $f_b=1+x+xy$ and every exponent $(u,v)$ in
$d\Delta_{f_b}$ satisfies $u\ge v$. Thus $x^j$ divides $N_j(x)$
and cancels the possible pole of $b_i^{-j}$ at zero. This argument
also applies to $L_{f_c}$ itself. At each precision its reduction is
a sum of fractions with the corresponding Newton support, by
expanding $(f_c^\sigma)^{-1}$ about $f_c^{-p}$ in the strict logarithm.
The remaining denominators are products of powers of binomials
from the endpoints of the factors. These are units at the chosen
intersections and their Frobenius conjugates. The digit normalization
introduces no additional poles in $x$.
\end{proof}

For $n\ge1$ and $H$ regular at $y=0,\infty$ with a single possible
branch $c$, put
\[
 \mu_n(H)=\rho_c(y^n H).
\]
This equals $[y^{-n}]_\infty H$, the coefficient of $y^{-n}$ in
the expansion of $H$ at infinity. To verify this directly, a term
$(1-cy)^{-j}$ contributes
\[
 \mu_n\bigl((1-cy)^{-j}\bigr)
 =-c^{-n}[z^{j-1}](1-z)^{n-1}
 =c^{-n}(-1)^j\binom{n-1}{j-1}.
\]
The same coefficient follows by expanding
$(-cy)^{-j}(1-(cy)^{-1})^{-j}$ at infinity.
A constant in $y$ contributes zero. The Taylor coefficient at zero
is $c^n\binom{n+j-1}{j-1}$. In particular,
\begin{equation}\label{cart:res:mom}
 \begin{aligned}
 \mu_n(L_a)&=-\frac{a^{-n}-\mathbf 1_{p\mid n}(a^\sigma)^{-n/p}}{n},\\
 [y^n]L_b&=-\frac{b^n-\mathbf 1_{p\mid n}(b^\sigma)^{n/p}}{n}.
 \end{aligned}
\end{equation}
Terms with $p\nmid n$ omit the second entry of the numerator.
The first formula follows by factoring the quotient in $L_a$ at
infinity as
\[
 \frac{a^p}{a^\sigma}
 \frac{(1-a^{-1}y^{-1})^p}{1-(a^\sigma)^{-1}y^{-p}} .
\]
The constant logarithm has no coefficient of negative degree.
By the two endpoint expansions in Lemma~\ref{cart:res:transportlemma},
\begin{equation}\label{cart:res:highmom}
 \mu_n(U_{a,i})=p^{-i}\CC_x^i\mu_{p^in}(L_a),\qquad
 [y^n]U_{b,i}=p^{-i}\CC_x^i [y^{p^in}]L_b .
\end{equation}
Throughout, a moment of $U_{a,i}$ is taken at its own branch $a_i$.
In these identities the formula involving $y^nH$ uses only its
local residue at that branch. It is $H$ itself whose expansions
at zero and infinity are sectioned, so regularity at infinity
is not required of the product $y^nH$.

\subsection{Separating the two poles by a formal variable}

For two one-branch functions $H,J$ associated with $a,b$,
respectively, and with $J(x,0)=0$, introduce
\[
 \mathcal P(H,J;u)=
      \sum_{n\ge1}\mu_n(H)[y^n]J\,u^n .
\]
At finite precision this is the Taylor series of $\rho_a\bigl(H(x,y)J(x,uy)\bigr)$. Indeed one can
expand $J(x,uy)$ in $u$ before the finite principal part extraction
at $y=1/a$. Equivalently, in the local coordinate $z=1-ay$ each
denominator of the second factor is a power of
$1-uR+uRz$, so only finitely many coefficients of its expansion
in $z$ are needed. The only additional denominator in $u$ is a
power of $1-uR$. In particular the specialization $u=1$ is defined
in $\widehat{\mathcal B}_h$ for the selected pair, and
$\mathcal P(H,J;1)=\rho_a(HJ)$.
The value at one is taken on the rational reduction at each
precision. This convention avoids any convergence requirement for
the displayed power series at $u=1$.

For clarity we verify that rational specialization commutes with
section in $x$ in the present calculation. Suppose
$D(x,u)$ is a polynomial denominator after clearing the rational
coefficients in $x$, and $D(x,0)$, $D(x,1)$ are nonzero modulo $p$
as polynomials in $x$. Taking a common power of $D$ handles any
number of factors. To specify the order of expansion, work first in
$((\OO/p^k\OO)((x)))[[u]]$. A polynomial in $x$ nonzero
modulo $p$ is a unit in this Laurent series ring without $u$.
First invert its reduction over the residue field and then lift
the inverse by a finite geometric sum in the nilpotent ideal
generated by $p$. Hence $D(x,0)$ permits expansion in $u$ and
$D(x,1)$ permits evaluation of the rational fraction at one.
The negative Laurent bound in $x$ may depend on the degree in
$u$. We take the section coefficientwise in that degree.
Expand $D^{-m}$ by the same identity as
\eqref{cart:Cart}, using $D^\varphi(x^p,u^p)$ in place of $f^\sigma$
and sectioning in $x$ alone. The denominator after section is a
power of $D^\varphi(x,u^p)$. Its specializations at zero and one
still have nonzero reductions. The numerator operation is a section
of a polynomial in $x$ with coefficients in $\OO[u]$, hence it
commutes with evaluation at $u=1$. The same construction preserves
the expansion in $u$ at zero. It applies at each finite precision,
including after further sections. In our applications all denominators
at $u=1$ split into powers of the allowed linear factors in $x$ and
units. The fractions formed from the selected pair have integral
Taylor expansions in $x$ there by Lemma~\ref{cart:res:height} and the
unit conditions on $a(0)$ and $1-R(0)$.

At stage $i$ in \eqref{cart:Sr} the unique branch leading to $a_r$
after $r-i$ sections is $a_i$. The unique preimage of $\xi_r$
among the allowed poles at this stage is $\xi_i$.
By \eqref{cart:transport} a product with neither factor
on $a_i$ contributes zero. A product with a factor on $a_i$ can
have a pole in $x$ at $\xi^{p^i}$ only if the other factor has
a colliding branch there. Indeed, the coefficient functions for
a single branch are regular there, and the only new denominators in
a mixed product arise from the difference of the inverse roots.
For the $y$-constant parts one can check this directly. In
each row $f_c(x,0)$ is a product of binomials $1-x/\eta$
with $\eta\in\mu_{12}$, including the empty product, and
none of those factors vanishes on the chosen orbit of $\xi$.
Their strict logarithms are regular on that orbit at every
precision, and their first $x$-section vanishes by the binomial
formula in the proof of Lemma~\ref{cart:res:height}. Thus the
$y$-constant parts contribute no such pole. A pole supported elsewhere cannot move to
$\xi_r$ after section, by the pole transport in $x$ proved above.
The two occurrences of $L_aL_b$ in $L^2$ cancel its factor $1/2$.
Consequently if
\begin{align}
 F_r(u)={}&\CC_x^r\mathcal P(L_a,L_b;u)\notag\\
 &+\sum_{i=1}^{r-1}\CC_x^{r-i}
 \bigl(\mathcal P(U_{a,i},L_{b_i};u^{p^i})
       +\mathcal P(L_{a_i},U_{b,i};u^{p^i})\bigr),
 \label{cart:res:Fr}
\end{align}
then
\begin{equation}\label{cart:res:Frres}
 \operatorname{Res}^{\times}_{\xi_r}(\rho_{a_r} S_r)
       =\operatorname{Res}^{\times}_{\xi_r}\bigl(F_r(1)\bigr).
\end{equation}
The exponents $p^i$ on $u$ do not affect the specialization and
will synchronize the coefficient indices in the next step.

\subsection{An exact telescoping identity in the auxiliary variable}

The two terminal series we need are defined explicitly by
\[
 E_r(u)=-\sum_{n\ge1}
 \left(\mu_n(U_{a,r})\,b_r^n+
        a_r^{-n}[y^n]U_{b,r}\right)\frac{u^{qn}}{n}.
\]
In particular this definition does not involve taking a residue
of the logarithm of a vanishing linear factor.

\begin{lemma}\label{cart:res:tel}
As an identity of formal power series in $u$ in characteristic zero,
\begin{equation}\label{cart:polylog}
 F_r(u)+E_r(u)=
   \CC_x^r\operatorname{Li}_2(uR)-
   p^{-2}\CC_x^{r-1}\operatorname{Li}_2(u^p R^\varphi),
 \qquad
 \operatorname{Li}_2(z)=\sum_{N\ge1}\frac{z^N}{N^2}.
\end{equation}
\end{lemma}
\begin{proof}
Fix $N\ge1$. Define
\[
 A_i=a_i(x^{p^i})^{-N/p^i},\qquad
 B_i=b_i(x^{p^i})^{N/p^i}
\]
when $p^i\mid N$, and put $A_i=B_i=0$ otherwise.
The contribution of the first term of \eqref{cart:res:Fr} to $[u^N]$
is $\CC_x^r((A_0-A_1)(B_0-B_1))/N^2$ by \eqref{cart:res:mom}.
For $1\le i<r$ with $N=p^i n$, the two factors in the first
product of moments at stage $i$ are
\[
 -\frac{\CC_x^i(A_0-A_1)}{p^iN},\qquad
 -\frac{b_i^n-\mathbf 1_{p\mid n}(b_i^\sigma)^{n/p}}{n}.
\]
The denominator of their product is $p^i Nn=N^2$.
Moving the second numerator inside $\CC_x^i$ substitutes $x^{p^i}$
for $x$, giving $B_i-B_{i+1}$. The outer $\CC_x^{r-i}$ now
completes the section $\CC_x^r$. The second product works with
the roles of the two numerators interchanged. Thus the combined
numerator under $\CC_x^r/N^2$ is
\[
 (A_0-A_1)(B_i-B_{i+1})+(A_i-A_{i+1})(B_0-B_1).
\]
The rule also gives zero when $p^i\nmid N$. The two terminal
terms in $E_r$ contribute $(A_0-A_1)B_r+A_r(B_0-B_1)$ under
the same operator. Summing over $i$ now yields
\begin{align*}
 &(A_0-A_1)(B_0-B_1)
 +(A_0-A_1)B_1+A_1(B_0-B_1)\\
 &\hspace{25mm}=A_0B_0-A_1B_1.
\end{align*}
Here $A_0B_0=R^N$ and $A_1B_1$ is zero unless $p\mid N$,
when it equals $(R^\varphi(x^p))^{N/p}$. One section of that
expression removes the substitution by $x^p$. The denominator
$N^2=p^2(N/p)^2$ then gives the second coefficient on the right
of \eqref{cart:polylog}.
\end{proof}

\begin{lemma}[Integrality of the terminal correction]\label{cart:res:tail}
The series $E_r$ admits compatible rational reductions in $x,u$
with denominators in $u$ supported on $1-u^q b_r/a_r$.
Its specialization satisfies
\[
 E_r(1)\in p^r\widehat{\mathcal B}_h^+.
\]
In particular its residue with respect to $dx/x$ at $\xi_r$ is zero
modulo $p^r$.
\end{lemma}
\begin{proof}
The division by $n$ in $E_r$ requires an estimate uniform in $n$.
Take a normalized digit $H$ of either $U_{a,r}/p^r$ or $U_{b,r}/p^r$
at position $k\ge0$ as in Lemma~\ref{cart:res:height}. Its branch is
denoted by $c$, its pole order by $m\le3+2k$. Write
\[
 H=\sum_{j=1}^m h_j(1-cy)^{-j},
 \qquad \sum_{j=1}^m h_j=0 .
\]
The absence of a polynomial part follows from $H(x,\infty)=0$.
The sum of the coefficients vanishes by $H(x,0)=0$. For $n\ge1$
we get the two polynomials
\[
 \mu_n(H)c^n=\sum_{j=1}^m(-1)^j h_j\binom{n-1}{j-1},\qquad
 c^{-n}[y^n]H=\sum_{j=1}^m h_j\binom{n+j-1}{j-1}.
\]
Their values at $n=0$ as polynomials are respectively
$-\sum h_j$ and $\sum h_j$, both zero. Each polynomial has degree
at most $m-1$ and has coefficients in $\mathcal B_h^+$ in the
basis $\binom nl$. This follows by taking forward differences at
zero, using the integrality of the displayed binomial values even
at $n=0$. Only $l\ge1$ occurs. For every such basis term,
\[
 \frac1n\binom nl=\frac1l\binom{n-1}{l-1},\qquad
 \sum_{n\ge1}\binom{n-1}{l-1}z^n=\frac{z^l}{(1-z)^l}.
\]
Both terminal sums therefore have denominators in $u$ of the stated
form with $z=u^q b_r/a_r$. Their digit of position $k$ has valuation
at least
\[
 r+k-\lfloor\log_p(2+2k)\rfloor .
\]
Indeed the largest possible loss is the valuation of an integer
$l\le2+2k$. In fact $2+2k<p^{1+\lfloor k/2\rfloor}$ for
$p\ge5$. This holds at $k=0,1$, and increasing $k$ by two
multiplies the left side by at most three and the right side by $p$.
Thus the valuation is at least $r+\lceil k/2\rceil$ uniformly in
$n$. Modulo $p^{r+b}$, $b\ge1$, it suffices to retain $0\le k<2b$.
This proves convergence in the completed localization before
specialization. At $u=1$ the denominator is a power of
$1-b_r/a_r=(1-R)^{\varphi^r}$. Conjugation preserves the unit
constant term and permutes the allowed linear factors. Thus its
inverse has an integral expansion at $x=0$ and an integral Laurent
expansion at $\xi_r$ at every precision. A pole there is allowed.
The functional $\operatorname{Res}^{\times}_{\xi_r}$ preserves
the asserted divisibility.
\end{proof}

\subsection{Extracting the polar part by a finite twisted sum}

Write $\theta=x\,d/dx$ and $V=\theta R/R$. Put
\begin{equation}\label{cart:res:div}
 R=c x^{d_0}\prod_{\eta\in\mu_h}(1-x/\eta)^{d_\eta},\qquad
 1-R=c'\prod_{\lambda\in\mu_h}(1-x/\lambda)^{e_\lambda}.
\end{equation}
Negative multiplicities are allowed. The constants $c,c'$ are
units, and $d_0\ge0$. The explicit list of $R,1-R$ above verifies
these factorizations for $h=12$. The logarithmic derivative has
the expansion
\[
 V=d_0-\sum_{\eta\in\mu_h}d_\eta\sum_{j\ge1}(x/\eta)^j .
\]
It follows that $\CC_xV=V^\varphi$ exactly.

Differentiate \eqref{cart:polylog} using
$\theta\CC_x^r=p^{-r}\CC_x^r\theta$ and
$\theta\operatorname{Li}_2(uR)=-V\log(1-uR)$.
The second term after differentiation is
\[
 \frac1{pq}\CC_x^{r-1}
    \bigl(V^\varphi\log(1-u^p R^\varphi)\bigr)
 =\frac1{pq}\CC_x^r
    \bigl(V\log(1-u^p R^\sigma)\bigr)
\]
by the product rule for the first section. Hence
\begin{equation}\label{cart:res:der}
 q\,\theta(F_r+E_r)=
 -\CC_x^r\!\left(
   V\,\frac1p\log\left(\frac{(1-uR)^p}{1-u^p R^\sigma}\right)
          \right).
\end{equation}
This combined logarithm has an integral expansion in the $p$-adic
completion since its argument is congruent to one modulo $p$.
Reducing at each precision gives a rational function in $u$
regular as a rational function over the $x$-coefficient ring at
$u=0,1$ after the allowed inversions. In detail, $1-R^\sigma$
at $u=1$ reduces to $(1-R)^p$ modulo $p$. Thus it is invertible
in the completed localization, with nonzero value at $x=0$ modulo
$p$. The same assertion holds after each section by the denominator
calculation preceding \eqref{cart:res:Fr}. On the left this follows
from the construction of $F_r$ and Lemma~\ref{cart:res:tail}.
Equality in formal $u$ now gives equality of rational reductions
by clearing denominators, since the denominators have invertible
constant coefficient in $u$ in the localization. The resulting
identity may be specialized at $u=1$. This argument specializes
\eqref{cart:res:der} as a whole, without specializing the two formal
dilogarithm series separately.

Set $J_r=F_r(1)+E_r(1)\in\widehat{\mathcal B}_h^+$.
From the second product in \eqref{cart:res:div} the specialized strict
logarithm in \eqref{cart:res:der} is
\[
 c_0-\sum_{\lambda\in\mu_h}e_\lambda
       \sum_{\substack{j\ge1\\p\nmid j}}\frac{(x/\lambda)^j}{j},
 \qquad
 c_0=\frac1p\log\left(\frac{(c')^p}{(c')^\varphi}\right).
\]
For $n\ge1$ put $N=qn$. Extract the coefficient of $x^N$ in
the product before section. The term involving $d_0$ vanishes
because $p\mid N$. The term with $c_0$ uses the coefficient
$-\sum_\eta d_\eta\eta^{-N}$ of $V$. The remaining terms are
products of two positive-degree coefficients. Dividing by $qn$
in characteristic zero gives
\begin{equation}\label{cart:cn}
 [x^n]J_r=
 \frac{1}{N}\sum_\eta d_\eta\eta^{-N}
     \left(c_0-\sum_\lambda e_\lambda H_{\eta/\lambda}(N)\right),
 \qquad
 H_z(N)=\sum_{\substack{1\le j<N\\p\nmid j}}\frac{z^j}{j}.
\end{equation}

For $z\in\mu_h$, $z\ne1$, define $D_l(z)$ for $l=1,2$ by the
reductions
\begin{equation}\label{cart:dilog}
 D_l(z)\equiv
 \frac{\displaystyle\sum_{\substack{1\le j<p^k\\p\nmid j}}z^j/j^l}
      {1-z^{p^k}}
       \pmod{p^k}\qquad(k\ge1).
\end{equation}
Indeed the sequence with value $j^{-l}$ on units and zero elsewhere
is periodic modulo $p^k$ of period $p^k$. Its generating series is
the displayed rational expression with $z$ viewed as a variable.
Grouping $p$ blocks into a single block proves compatibility, and
$1-z^{p^k}$ is a unit at each of the specified roots.

\begin{lemma}\label{cart:res:twisted}
For $p\mid N$, writing $v=\vp(N)$, one has
\begin{equation}\label{cart:twist}
 H_z(N)\equiv (1-z^N)D_1(z)+Nz^N D_2(z)
                           \pmod{p^{2v}} .
\end{equation}
This includes $z=1$ with the computational convention
$D_1(1)=D_2(1)=0$.
\end{lemma}
\begin{proof}
Work first at a variable $t$ modulo $p^{2v}$. Let $G_l(t)$ be
the rational generating series of the indicated sequence with
period $p^{2v}$. Split off the summands of index less than $N$
in $G_1$. The term at $N$ vanishes. For the rest, $N+j$ is a unit
exactly when $j$ is a unit, and
\[
 (N+j)^{-1}\equiv j^{-1}-Nj^{-2}\pmod {p^{2v}}.
\]
Thus
\[
 G_1(t)\equiv H_t(N)+t^N(G_1(t)-NG_2(t))\pmod {p^{2v}}.
\]
Both sides have denominator dividing $1-t^{p^{2v}}$, so evaluation
at $t=z\ne1$ is legitimate. For $z=1$ reflect the units by
$j\mapsto N-j$. This gives
\[
 2H_1(N)=\sum_{j<N,\ p\nmid j}\frac{N}{j(N-j)}
      \equiv-N\sum_{j<N,\ p\nmid j} j^{-2}\equiv0\pmod{p^{2v}}.
\]
The last sum is zero modulo $p^v$ by complete blocks of length $p^v$.
\end{proof}

After substitution of \eqref{cart:twist} in \eqref{cart:cn}, the only term
with a remaining denominator $N$ has numerator
\[
 B(N)=\sum_\eta d_\eta\eta^{-N}
       \left(c_0-\sum_\lambda e_\lambda
         (1-(\eta/\lambda)^N)D_1(\eta/\lambda)\right).
\]
Replacing $N$ by $N+h$ leaves this numerator unchanged in $\OO$. It vanishes identically on the indices $N=qn$. In fact the
other terms in \eqref{cart:cn} after expansion are integral, including
the error whose valuation is at least $\vp(N)$. The coefficients
of $J_r$ are integral by construction, so $B(N)\in N\OO$. Keeping
$r$ fixed, replace $n$ by $np^{tj}$ for $j=1,2,\ldots$, where
$t$ is the order of $p$ modulo $h$. This leaves $B(N)$ unchanged
and makes the required divisibility arbitrarily large. We conclude
that $B(N)=0$. The remaining terms give
\begin{equation}\label{cart:finalcoeff}
 [x^n]J_r\equiv-\sum_\lambda e_\lambda\lambda^{-qn}
          \sum_\eta d_\eta D_2(\eta/\lambda)\pmod {p^r}
          \qquad(n\ge1),
\end{equation}
since $\eta^{-N}(\eta/\lambda)^N=\lambda^{-N}$ and $N=qn$.
The factor $\lambda^{-qn}$ records which disc contains the pole
after the $r$ sections.

By faithfulness in $\mathcal B_h^+$ this coefficient identity gives
the rational congruence
\[
 J_r(x)-J_r(0)\equiv
 -\sum_\lambda e_\lambda\frac{x}{\lambda^q-x}
            \sum_\eta d_\eta D_2(\eta/\lambda)\pmod{p^r}.
\]
The power map $\lambda\mapsto\lambda^q$ permutes $\mu_h$.
Only $\lambda=\xi$ reaches $\xi_r$ and
$\operatorname{Res}^{\times}_{\xi_r}(x/(\xi_r-x))=-1$.
This proves the local formula
\begin{equation}\label{cart:res:local}
 \operatorname{Res}^{\times}_{\xi_r}(F_r(1))
       \equiv e_\xi\sum_\eta d_\eta D_2(\eta/\xi)\pmod {p^r}.
\end{equation}
Here we used the integrality of the residue operator on
$E_r(1)/p^r$ from Lemma~\ref{cart:res:tail}.

\subsection{A local formula allowing several branches}\label{cart:res:several}

The derivation of \eqref{cart:res:local} used the branch estimates but
did not use the rank of the projection. We spell out the resulting
extension, which allows higher intersection multiplicity and more
than two branches through a point.

\begin{proposition}[Cyclotomic intersection formula]\label{cart:res:many}
Let $h$ be prime to $p$ and let $\varphi$ permute a finite set
$\mathcal I$ of distinct rational branches $c$ as in
Section~\ref{cart:sec:resring}. Let $m_c\in\OO$ be constant on
$\varphi$-orbits. Suppose the following hold.
\begin{enumerate}
\item The function $L$ is of the form $L_*(x)+\sum_{c\in\mathcal I}
m_c L_c$, with $L_*\in\widehat{\mathcal B}_h$. Use the first line of
\eqref{cart:Sr} to define $S_r$. Assume $p^{-i}\CC_x^iL_*$ is integral
for $i\ge1$ and regular in the discs of the conjugates of the
chosen $\xi\in\mu_h$, as is $L_*$ itself.
\item The one-branch estimates and coefficient-ring conclusions
of Lemma~\ref{cart:res:height} hold at $\xi$ and its conjugates, with
the branch conjugated at the corresponding stage. The branches
are regular and nonzero modulo $p$ at the selected point
and its conjugates.
\item Choose $a\in\mathcal I$ with $a(0)$ a unit. For each
$b\ne a$ with $b(\xi)=a(\xi)$ the ratio $R_b=b/a$ satisfies
\eqref{cart:res:div}, with $1-R_b(0)$ a unit. Whenever $b$ does
not meet $a$ at $\xi$, their difference at $\xi$ is a unit.
\end{enumerate}
For any $r\ge1$ set $\xi_r=\xi^{p^r}$ and $a_r=a^{\varphi^r}$.
Denote the multiplicities in \eqref{cart:res:div} for $R_b$ by
$d_{b,\eta}$ and $e_{b,\lambda}$. Then
\[
 \operatorname{Res}^{\times}_{\xi_r}(\rho_{a_r} S_r)
 \equiv
 m_a\!\!\sum_{\substack{b\ne a\\ b(\xi)=a(\xi)}}\!
   m_b e_{b,\xi}\sum_{\eta\in\mu_h}d_{b,\eta}D_2(\eta/\xi)
 \pmod{p^r}.
\]
\end{proposition}

\begin{proof}
The $y$-residue at $a_r$ after section comes from the branch $a_i$
at stage $i$. Terms containing just that branch and functions
of $x$ are regular at $\xi^{p^i}$ after taking its $y$-residue.
The same holds for each nonintersecting pair by the unit condition.
A nonintersecting pair cannot acquire a pole at the target under
further sections, since the maps on the branches and the allowed
points in $x$ are permutations.
Every remaining unordered pair $\{a,b\}$ yields \eqref{cart:res:Fr}
multiplied by $m_am_b$, since the weights are constant on the
orbits and the kernels in \eqref{cart:Sr} are quadratic in $L$.
The derivation of \eqref{cart:res:local} applies to each of these pairs
with its own $R_b$. The multiplicity $e_{b,\xi}$ appears from
the logarithm of $1-R_b$, even for a higher order zero. Addition
of the pairwise contributions proves the claim.
\end{proof}

Here is how to use the proposition with the matrix projection
following Lemma~\ref{cart:projection}. Suppose the projection
hypotheses hold and all entries $W_j$ of $\mathbf W$ admit the
rational reductions needed for branch transport. Choose $t$
admissible source pairs $(A_k,\lambda_k)$, and let $g_k$ be the
right side of the proposition before reduction at each source.
Write $g$ for this column. The congruences of the matrix projection
are understood in the common localization, as in \eqref{cart:Sr}.
Test them at $(A_k^{\varphi^r},\lambda_k^{p^r})$. There are
$r-1$ sections on $\mathbf W$, hence repeated application of both
residue transport rules gives the same matrix at every depth,
\[
 M_{kj}=
 \operatorname{Res}^{\times}_{\lambda_k^p}
       \bigl(\rho_{A_k^\varphi}W_j\bigr),\qquad
 M\boldsymbol\alpha\equiv g\pmod {p^r}.
\]
Taking all depths gives $M\boldsymbol\alpha=g$ in $\OO^t$.
A nonzero determinant suffices to determine $\boldsymbol\alpha$
over the fraction field. To track finite precision, suppose $M$
has Smith factors $p^{d_1},\ldots,p^{d_t}$ over $\OO$ up to units,
with $0\le d_1\le\cdots\le d_t$. Invertible row and column operations
preserve the lattice and its powers of $p$. After these operations
the $j$th congruence is scalar multiplication by $p^{d_j}$.
Thus $r+d_t$ digits of the right side suffice for $r$ digits
of every coordinate, and a unit determinant entails no loss.
If the rank is smaller, the selected tests over the fraction field
determine a coset of the kernel of $M$. The invertibility of the
interior Cartier matrix by itself says nothing about independence
of the selected residue tests.

\subsection{Evaluation in the four rows}

For the chosen intersections $e_\xi=1$. Combining
\eqref{cart:target}, \eqref{cart:res:Frres} and \eqref{cart:res:local} and letting
$r$ run through all positive integers gives the exact identity
\begin{equation}\label{cart:master}
 {\ -\alpha\chi B_\xi=\sum_\eta d_\eta D_2(\eta/\xi).\ }
\end{equation}
Both sides are independent of $r$ and their difference belongs to
$p^r\OO$ for every $r$. In particular each comparison at finite
precision already works at the requested depth, independently of
the length of the Frobenius orbit.

For $z\ne1$, reflection $j\mapsto p^k-j$ in \eqref{cart:dilog} gives
\[
 D_2(z^{-1})=-D_2(z).
\]
Indeed the numerator at $z^{-1}$ is $z^{-p^k}$ times the numerator
at $z$ modulo $p^k$, while the denominator is $-z^{-p^k}$ times
the original denominator. Separating the even powers in the
periodic rational series at each precision gives
\[
 D_2(z)+D_2(-z)=\tfrac12D_2(z^2)
\]
when all three evaluations are regular. The factor $1/2$ is the
product of $2$ from taking the even powers and $1/4$ from
$(2j)^{-2}$. Set $D=D_2(\zeta)$ and $I=D_2(\iota)$. It follows
that
\[
 D_2(\zeta^2)=-D,\qquad
 D_2(-\zeta)=-3D/2,\qquad
 D_2(-\zeta^2)=3D/2,\qquad D_2(-\iota)=-I .
\]
In B the nonzero zero and pole of $R$ are $-1$ and $-\zeta^2$.
In C the only nonzero point contributing is the double pole $-1$.
In E the double zero and pole are $1$ and $-1$. In F the double
zero is $-1$ and the two simple poles are $\iota,-\iota$.
Dividing each of these points by the appropriate $\xi$ gives
\[
\begin{array}{c|l|c}
 & \sum_\eta d_\eta D_2(\eta/\xi) & \alpha\text{ from \eqref{cart:master}}\\\hline
 \mathrm B & D_2(-\zeta^2)-D_2(-\zeta)=3D & -9\chi\delta D\\
 \mathrm C & -2D_2(-\zeta^2)=-3D & -3\chi\delta D\\
 \mathrm E & 2D_2(-\iota)-2D_2(\iota)=-4I & -16\chi\iota I\\
 \mathrm F & 2D_2(-\zeta^2)-D_2(\iota\zeta^2)-D_2(-\iota\zeta^2)
              =15D/4 & -30\chi\delta D
\end{array}
\]
In the last row the two pole terms before subtraction add to
$D_2(-\zeta)/2=-3D/4$.

\begin{proof}[Completion of the proof of Theorem~\ref{cart:arith}]
Now take $N=p^k$ with arbitrary $k\ge1$. For $d=3$ or $4$,
let $a\in\{1,-1\}$ be the representative of $N\bmod d$.
For a residue class $j\bmod d$ write
\[
 S_j=\sum_{\substack{1\le l<N,\ p\nmid l\\l\equiv j\bmod d}} l^{-2}.
\]
Reflection $l\mapsto N-l$ gives $S_j\equiv S_{a-j}\bmod N$.
The sum over all classes is zero modulo $N$ by the permutation
used at the start of the section. Also $S_0=W_d(N)/d^2$ by
substituting $l=dv$.

For $d=3$ these relations give
$S_a\equiv S_0$ and $S_{-a}\equiv-2S_0\bmod N$.
With $t=\zeta^a$ we obtain
\[
 D_2(\zeta)\equiv
 \frac{1+t-2t^{-1}}{1-t}S_0=(t-t^2)S_0
         =a\delta\,W_3(N)/9\pmod N ,
\]
where $1+t+t^2=0$ was used. For $d=4$ the relations give
$S_a\equiv S_0$ and $S_{-a}\equiv S_2\equiv-S_0\bmod N$.
Taking $t=\iota^a$ gives
\[
 D_2(\iota)\equiv
 \frac{1+t-t^{-1}-t^2}{1-t}S_0
    =2tS_0=a\iota\,W_4(N)/8\pmod N .
\]
Since $a=\chi_d^k$, $\delta^2=-3$ and $\iota^2=-1$, these yield
\[
 -3\chi_3\delta D_2(\zeta)\equiv\chi_3^{k-1}W_3(p^k),\qquad
 -16\chi_4\iota D_2(\iota)\equiv2\chi_4^{k-1}W_4(p^k)
 \pmod{p^k}.
\]
Combining the four evaluations and passing to the limit proves
all the identities in the theorem.
\end{proof}

\subsection{An independent diagonal evaluation in row C}\label{cart:sec:diagonal}
We give a second route to the conductor-three value in C. It assumes Theorem~\ref{cart:main} and does not use branch residues. Take $m=1$, replace $T$ by $Z-1$ and compare coefficients of $Z^2$. On the left the two deformed exponents are exactly $qZ$ and $PZ$. On the right we only need the value at $Z=0$ of the edge polynomial. Set
\[
 d_n=\tfrac12[x^ny^n](\log\Theta_{\rm C})^2,\qquad w_n=[x^ny^n]W.
\]
The signs are positive in C, hence
$\alpha_{\rm C}w_P\equiv d_q-p^{-2}d_P\bmod q$.
Substitute $y=z/x$ and take the constant coefficient in $x$. The identity
\[
 \Theta_{\rm C}(x,z/x)=(1+z)^2
 \left(1+\frac{x}{1+z}\right)
 \left(1+\frac{z}{x(1+z)}\right)
\]
is valid in the iterated expansion with $z$ small. The two nonconstant logarithms have strictly opposite powers of $x$. Their product contributes
$\sum_{j\ge1}(z/(1+z)^2)^j/j^2$, since equal powers are required on the two sides. For $W$ the geometric expansions instead give $z/(1+z)^2$ times $\sum_{j\ge0}(z/(1+z)^2)^j$. Therefore
\[
 \sum_{n\ge0}d_n z^n=2\log^2(1+z)+\operatorname{Li}_2(z/(1+z)^2),
 \qquad \sum_{n\ge0}w_nz^n=\frac z{1+z+z^2}.
\]
In particular $w_P=\chi^{r-1}$. The Euler derivative of the first expression equals
\[
 2\log(1+z)-\frac{1-z}{1+z}\big(\log(1-z^3)-\log(1-z)\big).
\]
To see the coefficient $2$ here, combine $4z/(1+z)$ from the squared logarithm with $2(1-z)/(1+z)$ from the dilogarithm. For odd $n$ prime to $3$, use $(1-z)/(1+z)=1+2\sum_{j\ge1}(-z)^j$ and obtain
\[
 d_n=\frac1{n^2}+\frac2n\sum_{1\le k<n}\frac{(-1)^k(1-3\,\mathbf1_{3\mid k})}{k}.
\]
Subtracting the two heights removes $1/n^2$ and every index divisible by $p$. Let $H_h$ denote the sum of $1/j$ over $1\le j\le h$ with $p\nmid j$, and write $M=\lfloor q/3\rfloor$, $B=\lfloor q/2\rfloor$. Separating even indices and multiples of three gives
\[
 d_q-p^{-2}d_P=\frac2q S,\qquad
 S=H_B+H_M-H_{\lfloor q/6\rfloor}-H_{q-1}.
\]
Indeed the alternating sum to $h$ is $H_{\lfloor h/2\rfloor}-H_h$ and the terms weighted by $3$ are the alternating sum to $M$. The map $j=q-2i$ sends $M<i\le B$ bijectively onto the positive odd $j\le M$, preserving the unit condition. This can be checked separately for $q=6v+1,6v-1$. Consequently
\[
 S=2\sum_{\substack{j\le M\\j\ {\rm odd}}}^{*}\left(\frac1j+\frac1{q-j}\right)-H_{q-1}
 \equiv-2q\sum_{\substack{j\le M\\j\ {\rm odd}}}^{*}j^{-2}\pmod {q^2},
\]
where a star omits multiples of $p$. The complete reciprocal sum vanishes modulo $q^2$ by reflection. The half sum of inverse squares vanishes modulo $q$ by the same reflection and the unit permutation argument. Applying the bijection to squares gives
$4\sum_{j\le M,\ j\ {\rm odd}}^{*}j^{-2}\equiv -W_3(q)\bmod q$.
We conclude that $2S/q\equiv W_3(q)\bmod q$. This recovers $\alpha_{\rm C}\equiv\chi^{r-1}W_3(q)\bmod q$ independently of \eqref{cart:master}.

\section{Interpolation and the normalization of special values}\label{cart:sec:interp}
It is useful to identify the constants in a convention which does not depend on how one names a $p$-depleted dilogarithm. We first prove the finite sum identity from the interpolation property of the Kubota--Leopoldt function. A second calculation relates the result directly to \eqref{cart:dilog}.

\subsection{A continuous sum of inverse powers}
For a positive integer $s$ define on nonnegative integers
\[
 F_s(n)=\sum_{\substack{0\le j<n\\p\nmid j}}j^{-s}.
\]
The summand at $j=0$ is defined to be zero. Its continuous extension to $\Zp$ can be obtained uniformly as follows. A complete block of length $p^k$ has sum divisible by $p^{k-1}$. For $k=1$ this is integrality. To pass from $k-1$ to $k$ group the lifts $j+l p^{k-1}$, $0\le l<p$, of each unit. Taylor expansion modulo $p^k$ gives $p j^{-s}$ after summation, since the linear term contains $\sum l=p(p-1)/2$ and $2(k-1)\ge k$. Translation does not change the residues in a complete block. This proves uniform continuity. In particular the bound still holds if $p-1\mid s$. For $s$ even,
\begin{equation}\label{cart:ar:reflect}
 F_s(1-x)=-F_s(x).
\end{equation}
Indeed $F_s(x+1)-F_s(x)$ is $x^{-s}$ on units and zero on $p\Zp$. The sum of the two sides before sign change has period one and value zero at zero. Density proves the identity.

For an odd primitive Dirichlet character $\psi$ of conductor $d$ prime to $p$, let $\omega_p$ be the Teichmüller character of $\Zp^\times$, and fix the embedding of the character values in $\overline{\Q}_p$. We use the usual interpolation convention of \cite{KL,pr:jeu}. Namely, for an even character $\eta$ and a positive integer $n$ with $\eta\omega_p^{-n}=\psi$ as a primitive character of conductor $d$, it reads
\begin{equation}\label{cart:ar:int}
 L_p(1-n,\eta)=-(1-\psi(p)p^{n-1})B_{n,\psi}/n,\qquad
 B_{n,\psi}=d^{n-1}\sum_{a=1}^d\psi(a) B_n(a/d).
\end{equation}
The Bernoulli convention is $B_1(x)=x-1/2$. All uses of the existence of $L_p$ here are external to the proofs of Theorems~\ref{cart:main} and~\ref{cart:arith}.

\begin{proposition}[Character transform]\label{cart:ar:transform}
For every even $s\ge2$,
\[
 L_p(s,\psi\omega_p^{1-s})
 =-d^{-s}\sum_{a=1}^{d}\psi(a)F_s(a/d).
\]
For $d=3,4$, let $\psi=\chi_{-d}$, $\chi_d=\psi(p)$. Then
\begin{equation}\label{cart:ar:KL}
 {\quad L_p(s,\chi_{-d}\omega_p^{1-s})
      =2\chi_d d^{-s}\mathcal W_{d,s}(p),\quad
 \mathcal W_{d,s}(p)=\lim_{k\to\infty}\chi_d^{k-1}
 \sum_{1\le j\le\lfloor p^k/d\rfloor}^{*}j^{-s}.\quad}
\end{equation}
\end{proposition}
\begin{proof}
Choose $n_v=(p-1)p^v+1-s$ for $v$ large. This is odd and greater than one, and $n_v\to1-s$ in $\Zp$. At nonnegative integer arguments, the Bernoulli difference identity gives
\[
 B_{n_v}(x)/n_v=\sum_{j=0}^{x-1}j^{n_v-1}
\]
because $B_{n_v}(0)=0$. The summands converge uniformly on $\Zp$ to the reciprocal power on units and zero elsewhere. Indeed for precision $p^k$ take $v\ge k$ and $n_v-1\ge k$, then use Euler's theorem for the units and direct divisibility for nonunits. The error in the sum is still a multiple of $p^k$ for every nonnegative integer $x$, regardless of the number of terms. By continuity and density this remains true on $\Zp$. This proves uniform convergence of the Bernoulli quotient to $F_s$ even if the integer $n_v$ is divisible by $p$. As $d^{n_v-1}\to d^{-s}$ and $p^{n_v-1}\to0$, \eqref{cart:ar:int} proves the first formula.

For $d=3,4$ there are only two unit classes, with opposite character values. By \eqref{cart:ar:reflect} the finite character sum is $2F_s(1/d)$. For $q=p^k$ write $x=1+\lfloor q/d\rfloor-q/d$. If $q\equiv1\bmod d$ this is $1-1/d$, and if $q\equiv-1\bmod d$ it is $1/d$. Thus $F_s(x)=-\chi_d^kF_s(1/d)$, while the truncated sum is $F_s(x+q/d)$. Passing to the limit gives $\mathcal W_{d,s}(p)=-\chi_dF_s(1/d)$. This proves \eqref{cart:ar:KL}.
\end{proof}

There is a finite precision refinement when the exponent is a
multiple of $p-1$. Put $q=p^r$, $r\ge1$, and write
\[
 C_{r,s}=\sum_{1\le j<q}^{*}j^{-s},\qquad
 W_{d,s}(q)=\sum_{1\le j\le\lfloor q/d\rfloor}^{*}j^{-s}.
\]
For every $x\in\Zp$ and $d$ prime to $p$,
\[
 F_s(x+q/d)-F_s(x)\equiv C_{r,s}/d\pmod q .
\]
Indeed, translating $x$ by one changes this difference by zero
modulo $q$, since the summand in the difference equation depends
only on the argument modulo $q$ at that precision. Continuity and
density make the difference constant modulo $q$. Adding it along
$d$ successive shifts gives $F_s(x+q)-F_s(x)$, itself constant
modulo $q$ and equal to $C_{r,s}$ there by taking $x=0$.
Moreover the lift calculation at the start of this section gives
$C_{r,s}\equiv pC_{r-1,s}\bmod p^r$ for $r\ge2$. Summing powers
over the cyclic group of units modulo $p$ at the first level gives
\[
 C_{r,s}\equiv
 \begin{cases}
 0 &\text{if }p-1\nmid s,\\
 -p^{r-1} &\text{if }p-1\mid s
 \end{cases}
 \pmod q .
\]
Taking the same $x$ as in the proof of \eqref{cart:ar:KL} now gives,
for $d=3,4$ and even $s\ge2$,
\[
 L_p(s,\chi_{-d}\omega_p^{1-s})\equiv
 2\chi_d^r d^{-s}\bigl(W_{d,s}(q)-C_{r,s}/d\bigr)\pmod q.
\]
At $s=2$ the complete block vanishes. At exceptional weights omitting
the correction retains only $r-1$ digits, since $2$ and $d$ are units.

\subsection{Fourier expression at a root of unity}
Take $\zeta$ primitive of order $d>1$ prime to $p$. Define $D_s$ by
the same periodic reductions as in \eqref{cart:dilog}, now at
weight $s$. The Fourier calculation also works at every $r$.
Put $z=\zeta^j$ with $1\le j<d$ and let $b(a)$ be the representative
in $\{1,\ldots,d\}$ of $a-q\bmod d$. The positive integers of class
$a$ up to and including $q$ are $a+dl$ for
$0\le l<(q+b(a)-a)/d$. Including $q$ changes no term of the unit
sum. Applying the difference equation at $a/d$ therefore gives
\[
 \sum_{1\le n<q}^{*}\frac{z^n}{n^s}
 =d^{-s}\sum_{a=1}^d z^a
 \left(F_s\bigl((q+b(a))/d\bigr)-F_s(a/d)\right).
\]
Replace the shifted value by $F_s(b(a)/d)+C_{r,s}/d$ modulo $q$.
The constant cancels since $\sum_a z^a=0$. The map $a\mapsto b(a)$
is a permutation and $z^a=z^q z^{b(a)}$. The right side reduces
to $d^{-s}(z^q-1)\sum_a z^aF_s(a/d)$. Dividing by the unit
$1-z^q$ gives the Fourier identity modulo $q$ for every $r$,
hence exactly
\[
 D_s(z)=-d^{-s}\sum_{a=1}^d z^aF_s(a/d).
\]
For even $s$ the zero Fourier coefficient vanishes by reflection. Orthogonality of powers of $\zeta$ yields
\[
 L_p(s,\psi\omega_p^{1-s})
 =\frac1d\sum_{j=1}^{d-1}
 \left(\sum_{a=1}^d\psi(a)\zeta^{-aj}\right)D_s(\zeta^j).
\]
In particular for the two small conductors $L_p(2,\chi_{-d}\omega_p^{-1})=2D_2(\zeta)/(\zeta-\zeta^{-1})$. This agrees with the depleted polylogarithm convention of \cite{Coleman,Asakura}. The argument explains which Euler factor has already been absorbed in omitting the indices divisible by $p$.

If $\mathcal L_d$ denotes $L_p(2,\chi_{-d}\omega_p^{-1})$, the factors for B, C, E and F respectively are
\[
 \frac{27}{2}\chi_3\mathcal L_3,\qquad
 \frac92\chi_3\mathcal L_3,\qquad
 16\chi_4\mathcal L_4,\qquad
 45\chi_3\mathcal L_3 .
\]


At $T=0$, Theorem~\ref{cart:main} gives precisely
\eqref{eq:alpha-old}. The evaluation of its constant follows from
Theorem~\ref{cart:arith} and Proposition~\ref{cart:ar:transform}.
This is the point at which the arithmetic of the row enters the
reconstruction. The height filters themselves make no use of the
chosen vertex.

\clearpage
\section*{Code and reproducibility}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{Comparing both columns.}
From the root, run \texttt{python}~\nolinkurl{revision/quadratic_columns.py}.
Starting with the recurrence and its formal derivative over the
rationals, the program compares both defects with reciprocal-square
sums for B, C, E and F. It uses $5\le p\le31$, $1\le r\le4$,
$1\le m\le p+1$ and $mp^r\le1000$, giving $832$ cases.
For a seed divisible by $p$ it retains the indicated extra
factor in the logarithmic comparison.

\paragraph{Cartier computation.}
The script \nolinkurl{revision/cartier_iv.py} separates coefficient
tests from local residues. It includes moving poles, matrix
products in the specified order, and finite weights. Its output
lists the row, prime, height, number of bidegrees and moving
cases. The examples check index shifts and signs. Passage to the
completed ring uses the uniform congruences of the appendices.
For the interpolation calculations run
\texttt{python reproduce.py} in \nolinkurl{software/IV/}.

In the accompanying software, \texttt{check\_height.py} computes
terms by integer recurrence and \texttt{check\_inverse.py} compares
interpolated jets with binomial moments. Two checks of the weight
zeros use different data. The first uses reciprocal weights and
the second evaluates positive power sums at the lifted exponents.
The driver \texttt{reproduce.py} compares the exact outputs with
the six archived transcripts.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical development, exposition,
programming and checks. This manuscript is available for review.
Independent human verification remains outstanding.

\clearpage
\section*{Guide to the results}
One observation problem uses heights, the other uses weights. For the four quadratic rows the bridge to the recurrence runs from the appendix on projection through the character transform to the two-seed argument.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{thm:height}, \ref{cor:zeta}\\[3pt]
Theorem B & \ref{prop:smith}, \ref{thm:weight}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
Height filters and their sharpness & \ref{lem:gauge}, \ref{thm:height}, \ref{thm:sharp}\\[3pt]
Transfer coefficients on arithmetic rays & \ref{cor:zeta}, \ref{cor:quadratic}, \ref{cor:eta}, \ref{prop:matrix}\\[3pt]
Measures, logarithms and the two halves & \ref{lem:measure}, \ref{thm:expansion}, \ref{thm:halves}, \ref{cor:seven}\\[3pt]
Integral jets and the first unit coefficient & \ref{prop:smith}, \ref{thm:weight}, \ref{cor:lambda}, \ref{cor:zero}\\[3pt]
Sampling and optimality & \ref{thm:consecutive}, \ref{thm:sparse}, \ref{cor:all}, \ref{prop:minimal}\\[3pt]
The quadratic congruence used in Section 4 & \ref{cart:main}\\[3pt]
Two deformations of the same recurrence & \ref{cart:id:lemma}, \ref{cart:id:columns}, \ref{cart:id:higher}\\[3pt]
The extraction box and kernel heights & \ref{cart:box}, \ref{cart:univ}, \ref{cart:height}\\[3pt]
Grid divisibility and Cartier projection & \ref{cart:grid}, \ref{cart:collapse}, \ref{cart:eigen}, \ref{cart:projection}\\[3pt]
Arithmetic value of the projection & \ref{cart:arith}\\[3pt]
Branch residues and twisted polar sums & \ref{cart:res:transportlemma}, \ref{cart:res:height}, \ref{cart:res:tel}, \ref{cart:res:tail}, \ref{cart:res:twisted}, \ref{cart:res:many}\\[3pt]
Conversion to the special value & \ref{cart:ar:transform}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\end{document}